\ifdefined\pdfminorversion
\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,includefoot,footskip=22.5pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype,booktabs,array,enumitem}
\usepackage[bookmarksnumbered,hidelinks,pdfauthor={Amos Beimel and Or Lasri},
 pdftitle={Multilinear Conditional Disclosure of Secrets: Information Ratio and Secret Length}]{hyperref}
\usepackage{bookmark}
\bookmarksetup{depth=3}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\nodes}{{n_{\rm ev}}}
\newcommand{\INDEX}{\mathsf{INDEX}}
\newcommand{\DIND}{\mathsf{DIND}}
\newcommand{\poly}[2]{\mathcal P_{#1}^{#2}}
\newcommand{\dn}{\operatorname{d}}
\newcommand{\D}{\Delta}
\newcommand{\Full}{\mathcal F}
\newcommand{\Noise}{\mathcal R}
\newcommand{\Pot}{\mathcal P}
\newcommand{\Var}{\mathcal V}
\newcommand{\rr}{\bar\rho}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\Enc}{\mathsf{Enc}}
\newcommand{\Jp}{\mathcal J_p}
\newcounter{protocol}
\newenvironment{cdsprotocol}[3]{%
  \par\addvspace{1.0\baselineskip}\noindent
  \begin{minipage}{\linewidth}
  \setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \hrule height .8pt\relax\vspace{5pt}
  \refstepcounter{protocol}\label{#1}%
  \bookmark[level=3,dest=protocol.\theprotocol]{Protocol \theprotocol. #3}%
  {\bfseries Protocol \theprotocol.\enspace #2\par}%
  \vspace{4pt}\hrule height .35pt\relax\vspace{2pt}%
  \small\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}%
  \setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}%
}{%
  \par\vspace{6pt}\hrule height .8pt\relax\end{minipage}\par
  \addvspace{.8\baselineskip}}
\newcommand{\sect}[1]{\paragraph{#1.}}
\newcommand{\panel}[1]{\par #1\par}
\newcommand{\bx}[1]{\par #1\par}
\let\result\panel
\let\subhead\sect
\let\sub\sect
\providecommand{\F}{\mathbb F}
\providecommand{\E}{\mathbb E}
\providecommand{\rk}{\operatorname{rank}}
\providecommand{\K}{\mathbb K}
\providecommand{\im}{\operatorname{im}}
\providecommand{\codim}{\operatorname{codim}}
\providecommand{\FF}{\mathbb F}
\providecommand{\eps}{\varepsilon}
\providecommand{\bin}{\operatorname{Bin}}
\providecommand{\PP}{\mathcal P}
\providecommand{\ev}{\operatorname{ev}}
\providecommand{\col}{\operatorname{col}}
\providecommand{\vis}{\operatorname{vis}}
\providecommand{\diag}{\operatorname{diag}}
\providecommand{\XX}{\mathsf X}
\providecommand{\WW}{\mathsf W}
\providecommand{\ZZ}{\mathsf Z}
\providecommand{\rev}{\operatorname{rev}}
\providecommand{\vu}{V_*}
\providecommand{\tr}{^{\mathsf T}}
\providecommand{\ind}{\mathcal I}
\providecommand{\HH}{\mathcal H}
\providecommand{\mask}{\mathcal M}
\providecommand{\rec}{\Lambda}
\providecommand{\dd}{\partial}
\providecommand{\co}{\mathsf{C}}
\providecommand{\cell}{\mathsf{L}}
\providecommand{\Tot}{\mathsf{B}}
\providecommand{\Aux}{\mathcal E}
\title{Multilinear Conditional Disclosure of Secrets:\\[3pt] \Large Information Ratio and Secret Length}
\author{%
\begin{tabular}[t]{@{}c@{\hspace{3.5em}}c@{}}
Amos Beimel & Or Lasri\\[-2pt]
\small\href{mailto:amos.beimel@gmail.com}{\texttt{amos.beimel@gmail.com}} &
\small\href{mailto:orshlomo@post.bgu.ac.il}{\texttt{orshlomo@post.bgu.ac.il}}\\[3pt]
\multicolumn{2}{c}{\small Faculty of Computer and Information Science,}\\[-2pt]
\multicolumn{2}{c}{\small Ben-Gurion University, Beer Sheva, Israel}
\end{tabular}}
\date{}
\ifdefined\pdfglyphtounicode
  \newcommand{\mapmathsizes}[2]{%
    \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
    \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
  \mapmathsizes{parenleft}{0028}    \mapmathsizes{parenright}{0029}
  \mapmathsizes{bracketleft}{005B}  \mapmathsizes{bracketright}{005D}
  \mapmathsizes{ceilingleft}{2308}  \mapmathsizes{ceilingright}{2309}
  \mapmathsizes{floorleft}{230A}    \mapmathsizes{floorright}{230B}
  \mapmathsizes{braceleft}{007B}    \mapmathsizes{braceright}{007D}
  \mapmathsizes{slash}{002F}        \mapmathsizes{radical}{221A}
  \pdfglyphtounicode{vextendsingle}{007C}
  \pdfglyphtounicode{parenlefttp}{239B}   \pdfglyphtounicode{parenrighttp}{239E}
  \pdfglyphtounicode{parenleftex}{239C}   \pdfglyphtounicode{parenrightex}{239F}
  \pdfglyphtounicode{parenleftbt}{239D}   \pdfglyphtounicode{parenrightbt}{23A0}
  \pdfglyphtounicode{bracketlefttp}{23A1} \pdfglyphtounicode{bracketrighttp}{23A4}
  \pdfglyphtounicode{bracketleftbt}{23A3} \pdfglyphtounicode{bracketrightbt}{23A6}
  \pdfglyphtounicode{summationtext}{2211} \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{producttext}{220F}   \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{integraldisplay}{222B}\pdfglyphtounicode{circleplustext}{2295}
  \pdfglyphtounicode{hatwide}{005E}       \pdfglyphtounicode{tildewider}{007E}
  \pdfglyphtounicode{bracehtipdownleft}{23DE}\pdfglyphtounicode{bracehtipdownright}{23DE}
  \pdfglyphtounicode{bracehtipupleft}{23DF}  \pdfglyphtounicode{bracehtipupright}{23DF}
\fi
\begin{document}
\maketitle
\begin{abstract}
In conditional disclosure of secrets (CDS), servers with separate inputs,
a common secret and shared randomness each send a message to a referee
who knows the inputs. The messages must reveal the secret if a given
predicate holds and give no information about it otherwise. We study the
information ratio of perfect multilinear CDS, namely the maximum message
length divided by the secret length. For two servers we determine the
limiting worst-case ratio when the field and secret length may vary. It is the real root $\alpha=1.543689012692\ldots$ of
$x^3-2x^2+2x-2$. For INDEX on $N$ bits the average of the two message
ratios is at least $\alpha-O(1/N)$ over every finite field. For every
finite $N$, a doubly exponential secret length $2^{2^{O(N)}}$ suffices
to achieve a maximum ratio of $\alpha-\Omega(2.852^{-N})$.

We use local decoding and polynomial interpolation to shorten the secret.
Affine and two-stage interpolation give ratios $1.6143524755\ldots+\eps$ and
$\alpha+\eps$ at lengths $N^{O_\eps(\log\log N)}$ and
$N^{O_\eps((\log\log N)^2)}$, respectively. For a ratio of at most three,
length $N^{(\beta+o(1))\log\log N}$ suffices over the binary field and
$N^{(\beta/2+o(1))\log\log N}$ over suitable fields of odd characteristic, where
$\beta=1/(2\log_2(69/44))=0.7703058\ldots$ and $\beta/2=0.3851529\ldots$.
At length $L\le N^C$ we obtain $O_C((\log N)^{1/(4C-2)})$ for $C>1/2$
over fields of varying odd characteristic and $O_C((\log N)^{1/(2C-2)})$
for $C>1$ over the binary field.

For each fixed $k\ge3$ and every predicate on $[n]^k$, we improve the
ratio $4-2/k$ of Applebaum and Arkis to
$\min\{(88k-83)/(28k),3-5/(2k)\}$. With $N=n^{k-1}$, a secret of
$2^{O_k(N)}$ bits suffices. Allowing any fixed additive slack
$\eps>0$ gives quasipolynomial length. We split the index among
the servers and reduce the dimension of the state shared by the two
ends of the protocol.
\end{abstract}
\pdfbookmark[1]{AI Disclosure}{ai}
\section*{AI Disclosure}
The research questions, suggested approaches, and research direction were
human-led. OpenAI's ChatGPT and Codex systems contributed substantially to the
development of the constructions, proofs, parameter optimization, and writing.
The authors reviewed the general LDC-to-CDS framework for two and multiple
servers, as well as the elementary packed Reed--Muller constructions achieving
information ratios of $3$ and $2+\eps$. The remaining results underwent
additional AI-assisted mathematical review and computational checks. The
manuscript has not undergone full independent human review or formal
verification.
\clearpage

\section{Introduction}
Suppose that two servers wish to disclose a secret to a referee if a
predicate of their inputs holds. The referee already knows the inputs.
If the predicate is false, even the two messages taken together should
reveal no information about the secret. The servers share a random tape
but cannot interact. Gertner, Ishai, Kushilevitz and Malkin~\cite[Section~3.2]{GIKM}
introduced this problem in their work on private information retrieval
(PIR).

How much should each server send to disclose a long secret? We could
repeat a protocol for one bit, but a long secret also permits coding
across its coordinates. We measure the cost by the \emph{information
ratio}, the length of the longest message divided by the secret length.
For a given ratio we ask how long the secret has to be. Even a small
ratio can give very long messages if the secret has to be longer than
the truth table of the predicate.

We study perfect multilinear protocols. For each local input, the
message is linear in the secret and common coins. The coefficients may
depend arbitrarily on the input. In secret-sharing constructions a share
can contain many such messages. Both the ratio and the secret length
then affect the size of a share.

\paragraph{Amortization.}
Applebaum, Arkis, Raykov and Vasudevan~\cite[Theorems~4 and~14]{AARV}
gave perfect linear CDS with total communication $O(t\ell)$ for two
$t$-bit inputs and sufficiently long $\ell$-bit secrets. For example,
at $\ell=2^{2^{2t}-1}$ their bound is $12t\ell$ bits.
Applebaum and Arkis~\cite[Theorem~1.6 and Corollary~3.10]{AA} obtained
a constant ratio, $4-2/k$, for every predicate on $[n]^k$, at length
$k2^{n^k-1}$. Their batch construction is also useful in secret sharing,
both for uniform hypergraphs~\cite[Theorem~4.5]{AA} and in the work of
Beimel and Farr\`as~\cite[Theorem~2.7 and Scheme~4]{BF20}.
In Section~\ref{sec:aa} we specialize the batch construction to obtain
the same ratio at length $k2^{n^{k-1}}$, even when one fixed server
holds a database of $n^{k-1}$ bits and the others hold its address.

\paragraph{One-bit protocols.}
For almost all predicates on $[n]^k$, a linear protocol for a single
bit requires maximum message size $\Omega(n^{(k-1)/2}/k)$
\cite[Corollary~6.13]{BFMP17}. For fixed $k>2$, Beimel and
Peter~\cite[Theorem~4.2]{BP18} achieved total size $O_k(n^{(k-1)/2})$
even with an arbitrary first input alphabet. Coding across many bits
changes this comparison substantially. A bound for one bit alone
does not rule out a constant number of bits sent per secret bit.

Another way to reduce communication is to allow nonlinear reconstruction.
Liu, Vaikuntanathan and Wee~\cite[Section~1.2, Theorem~4.2, Figure~5
and Remark~4.3]{LVW17} showed how to use the structure of a two-server
PIR scheme for INDEX. Their multiparty construction~\cite[Section~3,
Theorems~3.1, 5.1 and~6.1]{LVW18} splits the index and uses private
simultaneous messages (PSM) to compute an auxiliary function.
Alon, Beimel and Lasri~\cite[Definition~3.8, Protocol~7.1 and Theorem~7.2, April 2026
version]{ABL} give CDS from matching vectors of dimension $h$ modulo
$m=p_1p_2$ for distinct primes. With diagonal inner products $1$ and
off-diagonal nonunits, $O(h\log m)$ bits per message suffice for a
secret bit. The informal statement is Theorem~1.4 in that version.
For the October 2024 version see Theorem~1.2, Protocol~4.7 and
Theorem~4.8.

Recent bounds for perfect one-bit CDS include Ragavan's
$2^{O((\log\log N)^2)}$ communication for an $N$-bit database
\cite[Theorem~10.11 and Corollary~10.17]{Rag26}. For two $t$-bit
inputs, Ball, Podolskii and Prior~\cite[Corollary~32]{BPP26}
obtain $2^{O((\log t)^2)}$ communication and shared randomness via
PSM. Bogner and Verduyn Lunel~\cite[Theorems~1 and~2 and Corollary~3]{BVL}
obtain polynomial bounds on both resources. Here $t$ bounds the bit
length of \emph{each} input. In INDEX the database alone has $N$ bits.

\paragraph{Communication lower bounds.}
Gay, Kerenidis and Wee~\cite[Definitions~2--4 and Theorems~2 and~3]{GKW}
relate CDS to one-way communication. Let $R_{A\to B},R_{B\to A}$
be the public-coin costs with perfect acceptance on ones and error at
most $1/2$ on zeros. For a nontrivial binary vector secret, message
lengths $L_A,L_B$ in bits and binary linear reconstruction, they prove
\[
 L_A(L_A+L_B+1)\ge R_{A\to B},\qquad
 L_B(L_A+L_B+1)\ge R_{B\to A}.
\]
For unrestricted reconstruction and any nontrivial secret alphabet,
$L_A+L_B\ge\tfrac12\log(R_{A\to B}+R_{B\to A})$ when the argument
of the logarithm is positive. For INDEX, even with privacy error
$1/10$ and perfect correctness, an address message of at most
$\eta\log N+O(1)$ bits forces a database message of
$\Omega(N^{1-\eta})$ bits for fixed $0\le\eta<1$
\cite[Theorem~11 and Corollary~12]{AV19}.

For almost all predicates on two $t$-bit inputs, the lower bound on
total communication for perfect one-bit CDS improved from
$t-4-o(1)$~\cite[Theorem~5 and Corollary~2]{AHMS18} to
$2t-2\log t-O(1)$~\cite[Theorem~1]{Ball}. For inner product on $t$
bits, Bogner~\cite[Section~1.1 and Theorem~1]{Bogner} proves separate
$\Omega(\sqrt t)$ bounds on total communication and on the entropy
of the common randomness in the classical model, even with correctness
and simulation errors at most $1/10$. A bit lower bound can become
vacuous after division by a growing secret length.

\paragraph{Rates.}
Li and Sun measure the secret length per bit of \emph{total}
communication. For equal message lengths this is $1/(2\rho)$.
In their graph formulation qualified edges require recovery,
unqualified edges require privacy and missing edges impose no
condition. Assume there is a qualified edge and every vertex has an
unqualified neighbor. Then rate $1/2$ is attainable precisely when,
inside each qualified component, no qualified edge joins two vertices
of an unqualified path~\cite[Section~2, Definition~4 and Theorem~1]{LS1}.
Their Theorem~2 gives an example of linear capacity $2/5$.

For a qualified edge joining two vertices of an unqualified path,
consider a connected set of qualified edges containing this edge
and covering the path's vertices. Let $r$ be the minimum size over
all such choices. The linear rate is at most $(r-1)/(2r)$, interpreted
as $1/2$ if there is no such cover. This is tight when the qualified
edges in each component form a path or a cycle
\cite[Definition~3 and Theorems~1 and~2]{LS2}. We use Li and Sun's
example of linear capacity $7/18$~\cite[Figure~6 and Theorem~3]{LS2}
to prove an average-ratio bound of $9/7$ for INDEX already on four
bits (Section~\ref{sec:graph}). A different measure, noise capacity,
optimizes the number of secret symbols per symbol of common
randomness~\cite[Section~II, (6), and Theorem~1]{LQZFCC25}.
\paragraph{Local decoding.}
A linear local decoder recovers one symbol by taking a linear
combination of a few codeword symbols. The Reed--Muller line decoder
is a basic example~\cite[Section~2.2.1, Proposition~2.4]{Yek}.
We will use all the decoding seeds at once. This gives a direct way
to relate the two lengths of interest to the number of queries and
the size of the code. We will then change the information carried by
a seed, while retaining linearity in the secret and the coins.
\subsection{Our results}
We use one database problem throughout. One server has an $N$-bit
database, where $N=n^{k-1}$. Each other server knows one coordinate of
an address in $[n]^{k-1}$. The predicate is the bit at that address.
We call this problem \emph{distributed INDEX}. Its two-server version
is ordinary INDEX. Section~\ref{sec:pre} explains why a protocol for
this problem yields one for every $f:[n]^k\to\{0,1\}$, and when one
can balance the communication by changing the database holder.
\begin{table}[p]
\centering\small
\renewcommand{\arraystretch}{1.055}
\setlength{\belowcaptionskip}{6pt}
\caption{Two servers, $N=n$. All rows apply to predicates on $[n]^2$.
All but the first row also apply to $\INDEX_N$. Here $\lambda_N=\log\log N$, $\beta=1/(2\log(69/44))=0.7703058\ldots$,
and $\theta$ is $1$ in characteristic two and $1/2$ in odd characteristic.
The odd prime may vary. Lengths are log alphabet sizes.}
\label{tab:two}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Maximum ratio & Sufficient length & Source\\ \midrule
$3$ & $2^{N^2}$ & \cite[Cor.~3.10]{AA}\\
$3$ & $2\cdot 2^N$ & \S\ref{sec:aa} via \cite{AA}\\
$2$ (binary) & $2^{\lceil N/2\rceil}$ & \S\ref{par:cyclic} via \cite{Zys26}\\
\addlinespace[3pt]
$\alpha-\Omega(2.852^{-N})$ & $2^{2^{O(N)}}$ & Thm.~\ref{th:strict}\\
$\alpha+\eps$ & $N^{O_\eps(\lambda_N^2)}$ & Thm.~\ref{th:two}\\
$1.6143524755\ldots+\eps$ & $N^{O_\eps(\lambda_N)}$ & Thm.~\ref{th:affine}\\
$c>2$ & $N^{(\theta/\log(c-1)+o(1))\lambda_N}$ & Thm.~\ref{th:packed}\\
\addlinespace[3pt]
$3$ (binary) & $N^{(\beta+o(1))\lambda_N}$ & Thm.~\ref{th:poly}\\
$3$ (odd) & $N^{(\beta/2+o(1))\lambda_N}$ & Thm.~\ref{th:poly}\\
\addlinespace[3pt]
$O_C((\log N)^{1/(2C-2)})$ (binary)& $\le N^C$, $C>1$ & Thm.~\ref{th:poly}\\
$O_C((\log N)^{1/(4C-2)})$ (odd)& $\le N^C$, $C>1/2$ & Thm.~\ref{th:poly}\\
\bottomrule
\end{tabular*}
\par\bigskip
\caption{Arbitrary predicates on $[n]^k$. We rotate all $k$ roles to balance the
communication. In Tables~\ref{tab:many} and~\ref{tab:distributed}, $k\ge3$ is fixed,
$d=k-1$, $N=n^d$ and $\lambda_N=\log\log N$.}
\label{tab:many}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lp{9em}p{9em}p{7.6em}@{}}
\toprule
Servers & Maximum ratio & Sufficient length & Source\\ \midrule
$k\ge3$ & $4-2/k$ & $k2^{nN-1}$ & \cite[Cor.~3.10]{AA}\\
$k\ge3$ & $4-2/k$ & $k2^N$ & \S\ref{sec:aa} via \cite{AA}\\
\addlinespace[3pt]
$3$ & $181/84$ & $2^{O(N)}$ & Thm.~\ref{th:multi}\\
$3$ & $181/84+\eps$ & $N^{O_\eps(\lambda_N^2)}$ & Thm.~\ref{th:multi}\\
$3$ & $13/6+\eps$ & $N^{O_\eps(\lambda_N)}$ & Thm.~\ref{th:multi}\\
\addlinespace[3pt]
$k\ge4$ & $3-5/(2k)$ & $2^{O_k(N)}$ & Thm.~\ref{th:multi}\\
$k\ge4$ & $3-5/(2k)+\eps$ & $N^{O_{k,\eps}(\lambda_N)}$ & Thm.~\ref{th:multi}\\
\addlinespace[3pt]
$k\ge3$ & $(2-2/k)\rho_0$ & $kN^{1-1/d}L_0$ & Cor.~\ref{cor:poly}\\
\bottomrule
\end{tabular*}
\par\bigskip
\caption{Distributed INDEX. The database holder stays fixed. The first row
changes the order of the inputs in the batch construction. The remaining
rows rotate only the $d$ address roles.}
\label{tab:distributed}
\begin{tabular*}{.9\linewidth}{@{\extracolsep{\fill}}lp{9em}p{9em}p{7.6em}@{}}
\toprule
Servers & Maximum ratio & Sufficient length & Source\\ \midrule
$k\ge3$ & $4-2/k$ & $k2^N$ & \S\ref{sec:aa} via \cite{AA}\\
\addlinespace[3pt]
$3$ & $9/4$ & $2^{O(N)}$ & Thm.~\ref{th:multi}\\
$3$ & $137/56+\eps$ & $N^{O_\eps(\lambda_N^2)}$ & Thm.~\ref{th:multi}\\
$3$ & $5/2+\eps$ & $N^{O_\eps(\lambda_N)}$ & Thm.~\ref{th:multi}\\
\addlinespace[3pt]
$k\ge4$ & $3-3/(2d)$ & $2^{O_k(N)}$ & Thm.~\ref{th:multi}\\
$k\ge4$ & $3-1/d+\eps$ & $N^{O_{k,\eps}(\lambda_N)}$ & Thm.~\ref{th:multi}\\
\addlinespace[3pt]
$k\ge3$ & $(2-1/d)\rho_0$ & $dN^{1-1/d}L_0$ & Cor.~\ref{cor:poly}\\
\bottomrule
\end{tabular*}
\par\smallskip
\footnotesize In Tables~\ref{tab:many} and~\ref{tab:distributed}, $(\rho_0,L_0)$ may be either polynomial-length pair from Table~\ref{tab:two}.
\end{table}
\paragraph{Two servers.}
Let $\alpha$ be the real root of $x^3-2x^2+2x-2$. We prove an
$\alpha-O(1/N)$ lower bound for INDEX, even for the average of the
message ratios. We match it in the limit and give a strictly smaller
upper bound than $\alpha$ at every finite $N$ (Theorem~\ref{th:strict}). For
$N\ge4$ we also prove $\bar\rho\ge9/7$ by restricting INDEX to the
graph of Li and Sun (Section~\ref{sec:graph}). This last bound is
stronger for small $N$. The asymptotic bounds determine the limiting
worst-case ratio for predicates on equal domains (Theorem~\ref{th:opt}). Here
the distinction between the two input sizes matters. An INDEX matrix
on $m$ bits has $2^m$ rows. Embedding it in an $n$ by $n$ matrix gives
a lower bound with $m=\lfloor\log n\rfloor$, whereas our upper bounds
use a database of $n$ bits.
\paragraph{Length.}
Table~\ref{tab:two} gives several ways to trade communication for shorter
secrets. We can approach $\alpha$ with quasipolynomial
length. The slack $\eps>0$ is fixed in these comparisons.
For an explicit dependence on the slack see Theorem~\ref{th:two}. Increasing the ratio from $\alpha+\eps$ to $1.6143524755\ldots+\eps$ removes one $\log\log N$
factor from the exponent. At ratio three we can specify the leading constant
in the exponent of the sufficient length. Over the binary field we obtain
$N^{(0.770306+o(1))\log\log N}$ bits. We can halve this constant over
fields of suitable odd characteristic. For predicates on $[N]^2$,
both bounds are asymptotically smaller than the $2\cdot 2^N$ bits
in the specialization of Applebaum and Arkis in Section~\ref{sec:aa}.

What can we achieve if the length must be polynomial? At length
$L\le N^C$ our upper bound on the ratio is a power of $\log N$ whose
\emph{exponent} tends to zero as $C$ grows. For instance, at $C=2$
the exponents are $1/2$ in the binary case and $1/6$ in odd
characteristic. It remains open whether a constant ratio is possible
for any fixed $C$. For INDEX we also show that every fixed ratio requires $\Omega(\sqrt N)$
\emph{field symbols}, uniformly over the field. The average-ratio converse
gives an additional length bound near $\alpha$ (Proposition~\ref{prop:shortlb}).
\paragraph{Several servers.}
For three servers we obtain $181/84=2.1547619\ldots$ instead of $10/3$.
For four we obtain $19/8$ instead of $7/2$. As $k$ increases our bound
tends to three. This comparison concerns the constants for fixed
$k$. The length estimates need not be uniform for growing $k$.
Table~\ref{tab:many} gives the costs after balancing all
roles. For three servers, raising the bound from $181/84+\eps$ to
$13/6+\eps$, a difference of $1/84$, removes a factor of $\log\log N$
from the exponent of $N$. Table~\ref{tab:distributed} gives the bounds
for distributed INDEX, where the database holder is fixed and only the
address holders can exchange roles.

For example, the protocol giving $13/6$ for arbitrary predicates gives
$9/4$ for distributed INDEX at exponential length. The protocol giving
$181/84$ has a larger cost for distributed INDEX, since only address
holders can share the cost of an intermediate message. For each fixed
$k$ the two-server converse gives $\alpha-o(1)$, leaving a gap for
$k\ge3$. Each row of the tables gives simultaneous bounds on the maximum
ratio and the sufficient secret length.
\clearpage

\subsection{Technical overview}

\paragraph{From local decoding to disclosure.}
Suppose that a decoder recovers $D_i$ by taking a linear combination
of $q$ symbols of a codeword $c_D$. The referee already knows $D_i$.
We would like the same linear combination to give $D_i S(r)$, where
$r$ is the decoder's seed and $S(r)$ is a secret symbol. Alice knows
the codeword but does not know which symbols Bob will query. She
therefore sends a table for each query, multiplying each codeword
symbol by a mask and adding a fresh pad. Bob sends corrections that
let the referee replace all the multipliers in one decoding by the
same $S(r)$. He also sends the linear combination of the pads.

Why use a separate table for each query? We run the decoder on
\emph{all} seeds. If each query permutes the locations as the seed
varies, every table entry is used exactly once. This gives one secret
symbol per seed and lets us simulate all the corrections jointly.
Section~\ref{sec:decoder} gives the protocol and also treats decoders
with unequal query frequencies.

\paragraph{How many symbols can one line carry?}
In Section~\ref{sec:pack} the codeword consists of the evaluations
of a polynomial of degree $d$. On each line through the requested
point, $d+1$ evaluations suffice to recover the constant term. Now
suppose that the contributions from all the other database entries
vanish in the first $p$ coefficients. Instead of a single multiplier,
Bob uses a polynomial of degree below $p$ whose values at the first
$p$ nodes are secret symbols. Alice still sends masked products.
From $d+p$ corrected evaluations the referee can interpolate the
product and use its first $p$ coefficients to disclose all $p$ symbols.
The ratio drops to $1+d/p$. At a fixed ratio we can now afford a larger
degree, encode the database in fewer variables and shorten the secret.

\paragraph{Which coefficients should we use?}
The number of line directions grows exponentially in the number of
variables. Section~\ref{sec:short} first reduces this number by counting
interpolation conditions. In odd characteristic we can also use
multiplication and differentiation on one space to represent a pair
of variables. This halves the leading exponent in the length bound.
To make a further saving we replace each point by a linear space. We prescribe the action of a polynomial on
one space and forbid just the terms that could interfere on the others.
A multiplication by a monomial moves one exponent vector to another.
A matching between low and high weights determines how many independent
symbols can be transmitted. A single interval of weights gives the
polynomial-length protocols. Combining several cutoffs improves the length
at ratio three.

\paragraph{Trading exact interpolation for rank estimates.}
For ratios close to the optimum we use more freedom than is available
in the decoder identity. Each message symbol specifies a linear form
on the secret and coins. The difference between the dimension of their
span and the dimension after forgetting the secret coefficients counts
the independent secret equations revealed by the transcript. Suppose at
most $p$ equations are revealed on a zero and at least $q$ on a one.
We can use $p$ random pads in a common linear encoding and disclose
$q-p$ symbols perfectly. This lets us discard a small fraction of
dimensions in the analysis while retaining zero error and exact privacy.

\paragraph{Approaching the optimum.}
In Section~\ref{sec:ratio} one list of linear forms links several evaluation
points by interpolation. The other list acts separately at each point.
On a one we want many ways to cancel the masks and retain a signal.
On a zero we design the ideal lists so that every cancellation of
the masks also cancels the signal.
We first use affine polynomials and give two ways to assign the lists
to Alice and Bob. We then allow polynomial matrices of higher degree.
The number of equations required for privacy gives the cubic defining
$\alpha$. A change of basis depending on the index lets us implement the
affine construction with short secrets. The higher-degree construction
uses two successive changes. Finally we allow much longer secrets and
group evaluation points so that a single constraint serves many points.
We can omit some equations and still recover almost all the signals.
This gives the strict finite-$N$ improvement.

\paragraph{Why the same cubic is necessary.}
On a one the two message spaces must intersect substantially after
projection onto the coins. On a zero every common projected direction
lifts to a common direction in the full space. Combining these facts
is delicate because conditioning on $D_i$ introduces dependence.
In Section~\ref{sec:opt} we start with a random database of fixed weight
and fix successive bits. The two marginal laws are preserved on average.
We measure the change in the expected intersection with a test subspace
by charging for the dimension of the test. The two charges $r,\beta$
satisfy $\beta=r+1/(4r)$ and $r=1-1/(4\beta)$. Elimination gives
$2r=\alpha$. A quadratic term in the estimate makes the loss inversely
proportional to the number of available bits.

\paragraph{Splitting the index.}
In Section~\ref{sec:many} each address holder uses its coordinate to
shift an array. The referee adds differences of random arrays along
the resulting paths. Each path recovers one execution of a two-server
protocol. An intermediate server pays for the state needed by both ends.
Leaving some secret coordinates exclusively at one end reduces this
cost. This explains why the best two-server ratio alone does not
determine which protocol to use for several servers.

\section{Preliminaries}\label{sec:pre}

\subsection{Model and parameters}
All logarithms are to base two unless denoted by $\ln$. Write $[n]=\{1,\ldots,n\}$.
Unless specified, asymptotic length bounds are for sufficiently large $N$ with $k$ fixed. The local
input alphabets need not be the same. In particular, a server with
$n$ possible inputs holds only $\lceil\log n\rceil$ bits.
\begin{definition}
A perfect multilinear CDS protocol for $f:\prod_{j=1}^k X_j\to\{0,1\}$
over a finite field $K$ has a secret $s\in K^\ell$, $\ell\ge1$, and independent common
randomness $R$ uniform in $K^t$. All servers know $s$ and $R$. Server $j$ on input $x_j$ sends
$M_j(x_j)(s,R)$, where $M_j(x_j)$ is an arbitrary linear map with $a_j$
output coordinates. The referee knows $x=(x_1,\ldots,x_k)$. If $f(x)=1$,
the referee must recover $s$ for every $s,R$. If $f(x)=0$, the
\emph{joint} law of all messages must be identical for all $s$.
Set
\[
 \rho=\max_j a_j/\ell,\qquad \bar\rho=\frac{\sum_j a_j}{k\ell},
 \qquad L=\ell w,\quad w=\log |K|.
\]
\end{definition}

We use linear encoding as in Applebaum and Arkis~\cite[Definition~2.2
and subsequent discussion]{AA} and Beimel and Peter~\cite[paragraph
following Definition~2.15]{BP}. Fix the inputs and stack \emph{all}
messages as $As+BR$. The conditional law is uniform on
$As+\im B$, since every fiber of $B$ has size $|\ker B|$. Thus the
two tests for a perfect protocol are
\begin{align*}
 f(x)=0&:\quad \im A\subseteq\im B,\\
 f(x)=1&:\quad \rk[\,A\ B\,]-\rk B=\ell.
\end{align*}
Indeed, the second test says that the coset determines $s$ uniquely.
In this case the secret projection factors linearly through the message
map. Equivalently, the row span of the stacked map contains all secret
forms. On a zero it contains no nonzero secret form. These tests concern
the joint transcript, even when the marginal of each message is uniform.
The converse in Section~\ref{sec:opt} will also apply if linearity is
required only of reconstruction. This means that for each accepting
input tuple one fixed linear map must recover the secret for every
choice of the secret and common randomness.

We pad messages to their individual worst-case lengths. The average is over
servers, without averaging over inputs. We measure length by entropy in bits
for a uniform secret. An $a$-symbol vector can be represented by
$\lceil aw\rceil$ bits. In characteristic two, expansion in a binary basis
gives exactly $aw$ bits, binary linearity and uniform bit coins. In odd
characteristic we use field-linear messages and uniform field coins. Bit
packing costs at most one extra bit per vector and does not give binary
linearity or a uniform binary secret. Throughout, the stated ratios are
symbol ratios, equivalently ratios of log alphabet sizes.

\subsection{INDEX, distributed INDEX and arbitrary predicates}
Write $d=k-1$ and $N=n^d$. In $\DIND_{n,k}$ the first server has a database
$D:[n]^d\to\{0,1\}$ and the others have $i_1,\ldots,i_d$ separately.
The answer is $D(i_1,\ldots,i_d)$. We identify the tuples with $[N]$ in
lexicographic order. For two servers we call the database holder Alice and the index holder Bob.
The case $d=1$ is $\INDEX_N(D,i)=D_i$.
The split address appears in Liu, Vaikuntanathan and Wee~\cite[Section~3]{LVW18}.
Our $\DIND_{n,k}$ is the array problem of Beimel, Othman and
Peter~\cite[Definition~2.7 and Observation~2.8]{BOP21} and of
Alon, Beimel and Lasri~\cite[Definition~3.5 and Observation~3.6,
April 2026]{ABL}. An array of side $n$ has $N$ entries.
Write $\rho_{\rm ML}^*(N)$ for the infimum of $\rho$ for $\INDEX_N$
over all positive secret dimensions and finite fields.
Write $R_k(n)$ for the maximum over predicates on $[n]^k$ of the corresponding
infima. No restriction on local computation or public parameters is imposed.

For a general predicate every server can use its own input to construct
the appropriate restriction of the truth table, as in the two-server
reduction of Gay, Kerenidis and Wee~\cite[proof of Theorem~1]{GKW}. Thus the identity of
the database holder can change from block to block. In $\DIND_{n,k}$
only the first server knows $D$. The others can exchange their positions
in the address, with the first server permuting the axes of $D$ to match.
For general predicates we use the balancing argument of Applebaum
and Arkis~\cite[Corollary~3.10]{AA}. We include its variant for a
fixed database holder.

\begin{lemma}[Specialization and rotation]\label{lem:rotate}
A distributed protocol with costs $a_1,\ldots,a_k$ and length $L$ gives
every $f:[n]^k\to\{0,1\}$ the same costs and length, or maximum ratio
$\bar\rho$ at length $kL$. If only address roles are rotated, the database
cost per secret symbol stays unchanged and all other costs per symbol become
their mean, at length $dL$.
\end{lemma}
\begin{proof}
The first server tabulates $D(i_1,\ldots,i_d)=f(x_1,i_1,\ldots,i_d)$.
This local preprocessing preserves linearity. For full rotation split the
secret into $k$ equal blocks, cyclically order the arguments of $f$ in each
of the $k$ ways and apply the construction with independent coins. On a one
recover all blocks. On a zero the product of the transcript laws is
independent of all blocks. Each server pays each cost once. Address rotation
uses the same argument with the first server fixed. More explicitly,
if the address coordinates in a block are ordered by $\pi$, the table
in that block is $D^\pi(y_1,\ldots,y_d)=
D(y_{\pi^{-1}(1)},\ldots,y_{\pi^{-1}(d)})$. Each block tests the
same bit. The protocol does not require an address holder to construct
a database.
\end{proof}

\subsection{The length in the Applebaum--Arkis construction}\label{sec:aa}

We explain the three comparisons in Tables~\ref{tab:two}--\ref{tab:distributed}.
All references to Applebaum and Arkis~\cite{AA} in this discussion
are to the full version posted on February 25, 2019.

\paragraph{The restriction condition.}
Fix an order of the input sets $X_1,\ldots,X_k$. Let $\mathcal F_i$
be a binary vector space of Boolean functions on the first $i$ inputs,
containing the constant one. We use the following sufficient hypothesis
for the construction of~\cite[Lemma~3.6 and Theorem~3.8]{AA}. For
every $i<k$ and every $a\in X_{i+1}$, require restriction to be a
\emph{well-defined surjective linear map}
\[
       \pi_a:\mathcal F_{i+1}\longrightarrow\mathcal F_i,\qquad
       p\longmapsto p(\,\cdot\,,a).
\]
In particular, every restriction belongs to the preceding family.
By linearity each fiber is a coset of the kernel and has size
$r_i=|\mathcal F_{i+1}|/|\mathcal F_i|$. Numbering the members of
each fiber gives a bijection $T_a$ from $\mathcal F_{i+1}$ to
$\mathcal F_i\times[r_i]$ whose first coordinate is $\pi_a$.

The containment condition makes explicit a requirement of the count
in~\cite[Remark~3.3]{AA} and the indexing in its Lemma~3.6.
Counting the fibers over $g\in\mathcal F_i$ as in
\cite[Definition~3.2(3)]{AA} alone need not count every member of
$\mathcal F_{i+1}$. For instance, take $\mathcal F_1=\{0,1\}$ on
databases and $\mathcal F_2=\{0,1,f,1+f\}$ for $f(D,i)=D_i$.
Each constant has one preimage at every index, but the other two
restrictions are nonconstant.

\paragraph{Why the indexing suffices.}
In a batch, one bit $u_p$ is assigned to each function $p$ in the
current family. The joint transcript can be simulated given the inputs
and just the bits with $p(x)=1$. For one server, send exactly these
bits, half the family by complementation. To pass from level $i$ to
$i+1$, run $r_i$ independent batches on fresh uniform bits $v_{g,j}$
indexed by $(g,j)\in\mathcal F_i\times[r_i]$. The last server, with
input $a$, sends $u_p+v_{T_a(p)}$ for every $p$. The referee recovers
the pad exactly when needed. For simulation draw the pads with
$g(x_1,\ldots,x_i)=1$, simulate the earlier messages from these pads,
and use the given bits for the corresponding last messages. The
remaining last messages are independent uniform bits, since their
distinct pads are hidden jointly by the induction hypothesis. If the
last family has size $B$, the costs are $B/2$ for the first server
and $B$ for each other server, with $(k-1)B$ uniform bits.

For $f\in\mathcal F_k$ use one secret bit $s_{\{p,1+p\}}$ per
complementary pair. In two independently randomized batches put
a fresh uniform bit $r_p$ at $p$ in the first and
$r_p+s_{\{p,1+p\}}$ at $p+f+1$ in the second. The second assignment
is a permutation of the labels. On a one, both bits are recovered for
the satisfied member of each pair. On a zero, exactly one bit per
$p$ is available. These bits are jointly uniform since the $r_p$'s
are independent even for complementary labels. The batch simulators
give perfect joint privacy. All messages are binary linear. With
$m=B/2$ secret bits the costs are $2m,4m,\ldots,4m$ and the two
batches together with the $r_p$'s use $(2k-1)B$ common bits.

\paragraph{All functions and bounded degree.}
For all functions on the successive products, restriction lands in the
preceding space and every function extends by ignoring the new input.
For equal alphabets $[n]$ this gives $B=2^{n^k}$, hence after rotation
the published ratio $4-2/k$ at length $k2^{n^k-1}$
\cite[Corollary~3.10]{AA}. The same argument works for Boolean
functions represented by multilinear polynomials of degree at most $D$
in successive blocks of bits. Substitution preserves the degree bound
and ignoring a block gives an extension in every ordering. For $t$
bits overall, the squarefree monomials give
$B=2^{\sum_{j=0}^{\min(D,t)}\binom tj}$. Thus $B/2$ bits suffice at
ratio four as in~\cite[Corollary~3.11]{AA}, and rotation gives
$4-2/k$ at length $kB/2$. At fixed $D$ the length is
quasipolynomial in $2^t$. This uses the degree restriction and
measures the size of the entire input domain. In $\INDEX_N$ the
database alone contributes $N$ input bits.

\paragraph{A family for one predicate.}
For any ordering of $[n]^k$, take all functions through level $k-1$
and at the last level take
\[
 \mathcal F_k=\{g(x_1,\ldots,x_{k-1})+c f(x_1,\ldots,x_k):
                   g\in\mathcal F_{k-1},\ c\in\F_2\}.
\]
Every restriction lands in $\mathcal F_{k-1}$ and $c=0$ supplies
all extensions needed for surjectivity. Put $N=n^{k-1}$.
We have $B=2^{N+1}$ if $f$ depends on its last input, and $B=2^N$
otherwise. In the latter case run two independent copies on disjoint
blocks. Thus in every order we can use exactly $2^N$ secret bits.
With each server first once, the maximum ratio is
$(2+4(k-1))/k=4-2/k$ at length $k2^N$. This is a specialization
of the method of~\cite[Theorem~3.8]{AA}.

\paragraph{Keeping the database holder fixed.}\label{par:aaindex}
We can also attain $4-2/k$ at length $k2^N$ for $\DIND_{n,k}$.
The first position in the batch determines who sends the shorter
message. We give two types of families so each physical server can
occupy that position without changing its input.

When an address holder is first, order the $d$ address holders starting
with that holder and place the database last. Use all functions of the
successive address prefixes, then $g(x)+cD(x)$ for all Boolean $g$ on
the full address set and $c\in\F_2$. Here the axes are written in the
chosen order. As above, ignoring the last input gives surjectivity
and $B=2^{N+1}$.

When the database holder is first, identify the addresses with
$G=(\mathbb Z/n\mathbb Z)^d$. After $j$ address inputs, $0\le j\le d$,
let $x^{(j)}$ be their vector padded by zeros. Use the family
\[
 \mathcal F_{1+j}=
 \left\{c+\sum_{u\in G} b_uD(u+x^{(j)}):
                       c,b_u\in\F_2\right\}.
\]
The coefficients are unique by taking all address inputs zero and
varying $D$. Restricting the last address coordinate permutes the
$b_u$ by translation, giving a bijection onto the preceding family.
All levels have size $2^{N+1}$ and the last includes the desired
function by taking $b_0=1$ alone. Both types of families contain one.
Use independent tapes for the $k$ blocks of $2^N$ bits. Each server
again pays the smaller cost once, proving the claim, including
$\INDEX_N$ when $k=2$.
\subsection{Notation for messages and tables}
For a finite set $\Omega$, a table in $K^\Omega$ has $|\Omega|$
field symbols in a fixed public order. A uniform table has independent
uniform entries. We write $S$ for the secret $s$ displayed as a table
or a list of tables and $M$ for the common message dimension when the
two costs agree. In Protocols~\ref{prot:ldc}--\ref{prot:distributed},
$R_j$ denotes a multiplier table and $U_j$ an independent additive
pad. Alice sends products masked by $U_j$ in tables $A_j$. Bob sends
corrections $Z_j$ and a linear function $W$ of the pads. The referee
forms corrected answers $Y_j$. We specify which multipliers are secret
tables and which are sampled as shared randomness in each protocol.

\subsection{Choosing the field}\label{par:field}
Several constructions require a common choice of coefficients for all
inputs. A polynomial of total degree $b$ which is nonzero as a formal
polynomial vanishes on a uniform point of $K^t$ with probability at most
$b/|K|$. To see this, if the last variable has degree $j$, its leading
coefficient has degree at most $b-j$. Apply induction to that coefficient
and the univariate root bound when it is nonzero. Thus a finite list
of nonvanishing conditions can be imposed simultaneously by taking their
product. A witness over the algebraic closure suffices to show that a
minor is a nonzero polynomial. If the sum of the degrees is $B$, an
extension of $K$ with more than $B$ elements and bit size
$O(w+\log(2+B))$ suffices. We call a condition obtained by requiring
such nonvanishing \emph{generic}. The choice is public and made once.
A matrix of rank at least $r$ at some specialization contributes
one nonzero $r$-minor. Different minors may have different witnesses.
For rational entries we also exclude the zeros of the denominators.
After choosing the final field we take \emph{all} secret coordinates
and all independent uniform pads over that field. In particular,
we never mask an extension-field symbol by a random element restricted
to a proper subfield.

\section{From locally decodable codes to CDS for INDEX}\label{sec:decoder}

In this section Alice holds $D\in\{0,1\}^N$ and Bob holds $i\in[N]$.
Our starting point is an encoder for which Bob can specify a few
locations whose values determine $D_i$. We first describe the property
we need from the decoder. We then give the messages and prove privacy
for all secret coordinates simultaneously. Throughout
Sections~\ref{sec:decoder}--\ref{sec:ratio}, the protocols for $\INDEX_N$
also apply to every predicate on $[n]^2$ with $n=N$, by
Lemma~\ref{lem:rotate}.

\subsection{The decoding identity}

A locally decodable code (LDC) usually allows recovery with high
probability even if some codeword symbols are corrupted. We use only
the action of the decoder on genuine codewords, where we require
exact recovery for every seed. For background on smooth decoding see
Katz and Trevisan~\cite[Definition~2]{KT} and Goldreich et al.~\cite[Definitions~1.1
and~2.1]{GKST}.

\begin{definition}[Exact linear local decoder]\label{def:ldc}
Let $\Enc:K^N\to K^\Omega$ be an encoder, and write
$c_D(z)=\Enc(D)(z)$ for the symbol at location $z$. An exact linear
$q$-query decoder has a finite nonempty seed set $\mathcal R$. For
each $i\in[N]$ and $r\in\mathcal R$ it specifies, before reading any
answers, locations $\pi_{i,j}(r)\in\Omega$ and weights
$\lambda_{i,j}(r)\in K$, for $j\in[q]$, such that
\begin{equation}
 \sum_{j=1}^q\lambda_{i,j}(r)c_D\big(\pi_{i,j}(r)\big)=D_i
       \qquad\text{for all }D\in K^N. \tag{D}\label{eq:decode}
\end{equation}
It is \emph{perfectly smooth} if each $\pi_{i,j}$ takes a uniform
seed to a uniform location. It is a \emph{permutation decoder} if
$\mathcal R=\Omega$ and each $\pi_{i,j}$ permutes $\Omega$.
\end{definition}

It actually suffices to have~\eqref{eq:decode} for binary databases.
The weights and locations may depend arbitrarily on $(i,r)$. Linearity
is required in the answers. The encoder may be nonlinear in $D$. Perfect
smoothness concerns only query marginals. It cannot replace the
all-seed correctness condition in~\eqref{eq:decode}.

In the usual reduction from a smooth decoder to private information
retrieval one samples a seed and distributes the queries among servers
\cite[Lemma~6.2]{Yek}. Our reduction to CDS uses two servers for
every $q$. We use \emph{every} seed, assigning a secret symbol to
each one. In particular, the seeds are public labels. Neither server
spends shared randomness to choose a seed.
For comparison, the structured PIR reduction
of~\cite[Remark~4.3]{LVW17} masks a shifted query and uses the
particular answer algebra of the PIR scheme. Here the identity
\eqref{eq:decode} and the multiplicities of the query locations
suffice. The price of using all the seeds is paid in the secret length.

\subsection{One secret symbol per seed}\label{sec:oneperseed}

Consider a permutation decoder. We can assume that
$\pi_{i,1}(r)=r$. Indeed, for each $i$, use the first query as the new
seed, composing all queries and weights with $\pi_{i,1}^{-1}$. Write
$H=|\Omega|$. For a fixed seed $r$ abbreviate $z_j=\pi_{i,j}(r)$ and
$\lambda_j=\lambda_{i,j}(r)$. Two different $j$'s may give the same
$z_j$. Their table entries will be distinct since the table number
$j$ is part of the location.

We want to replace each $c_D(z_j)$ in~\eqref{eq:decode} by
$c_D(z_j)S(r)$, where $S$ is the secret table. At the first query
Alice knows that the multiplier at position $z$ should be $S(z)$.
At the other queries she uses random multipliers $R_j(z)$. Bob
knows the correspondence between $r$ and $z_j$, so he can send the
difference $S(r)-R_j(z_j)$. The referee knows $c_D(z_j)$ and can
therefore correct the product. To keep these products private, Alice
adds independent pads. Bob reveals just the combination of the pads
used by the decoder.

\begin{cdsprotocol}{prot:ldc}{Two-server $\INDEX_N$ from a permutation decoder}{Two-server INDEX from a permutation decoder}
\lead{Inputs and public data.}
Alice has $D\in\{0,1\}^N$. Bob has $i\in[N]$. The referee has both.
The field $K$, the encoder $\Enc$, the set $\Omega$ and the normalized
decoder $(\pi,\lambda)$ are public.
\lead{Secret.} Both servers know $S\in K^\Omega$.
\lead{Common randomness.} Sample $U_1,\ldots,U_q,R_2,\ldots,R_q$
independently and uniformly in $K^\Omega$. Set $R_1=S$.
\lead{Alice's message.} Compute $c_D=\Enc(D)$. Send the $q$ tables
$A=(A_1,\ldots,A_q)$ given by
\[
 A_j(z)=c_D(z)R_j(z)+U_j(z)\qquad (j\in[q],\ z\in\Omega).
\]
\lead{Bob's message.} For every $r\in\Omega$ compute
$z_j=\pi_{i,j}(r)$ and $\lambda_j=\lambda_{i,j}(r)$. Send
$(Z_2,\ldots,Z_q,W)$, where
\[
 Z_j(r)=S(r)-R_j(z_j)\quad (2\le j\le q),\qquad
 W(r)=\sum_{j=1}^q\lambda_j U_j(z_j).
\]
Use $Z_1(r)=0$ without sending it.
\lead{Reconstruction.} Return $\bot$ if $D_i=0$. Otherwise compute
$c_D=\Enc(D)$ and, for each $r\in\Omega$, the same $z_j,\lambda_j$
as Bob. Return the table $\widehat S$ given by
\[
 Y_j(r)=A_j(z_j)+c_D(z_j)Z_j(r),\qquad
 \widehat S(r)=\sum_{j=1}^q\lambda_jY_j(r)-W(r).
\]
\end{cdsprotocol}

\begin{proposition}\label{prop:perm}
Protocol~\ref{prot:ldc} is a perfect multilinear CDS for $\INDEX_N$.
Its secret has $H$ symbols, each message has $qH$ symbols and it uses
$(2q-1)H$ independent uniform field elements. In particular,
$\rho=q$ and $L=H\log|K|$.
\end{proposition}
\begin{proof}
\textbf{Correctness.}
For every $j$, including $j=1$ since $z_1=r$, the corrected answer is
\[
 Y_j(r)=c_D(z_j)S(r)+U_j(z_j).
\]
Consequently the expression for $\widehat S(r)$ equals
$S(r)\sum_j\lambda_jc_D(z_j)=D_iS(r)$ by~\eqref{eq:decode}.
This holds for every choice of coins.

\lead{Perfect joint privacy.}
Fix $D,i$ with $D_i=0$ and fix any $S$. A simulator draws all entries
of $A$ and $Z=(Z_2,\ldots,Z_q)$ independently and uniformly in $K$.
It computes the corrected answers $Y_j(r)$ as in the protocol and sets
\[
                  W(r)=\sum_{j=1}^q\lambda_jY_j(r).
\]
To check this distribution, observe that $R_j\mapsto Z_j$ is a
bijection of tables for each $j>1$, since $\pi_{i,j}$ is a permutation.
Given these multipliers and $S$, the fresh $U_j$'s make the whole
array $A$ uniform independently of $Z$. Finally the identity just
proved gives exactly the displayed value of $W$ on a zero. Thus the
simulator produces the joint law of both messages without using $S$.

\lead{Linearity and cost.}
For fixed inputs the codeword symbols and weights are constants and
the queries only reindex tables. All maps are linear in the secret
and coins. Alice sends $q$ tables. Bob sends $q-1$ corrections and
one table of pad sums. The $q$ additive pads and $q-1$ random
multipliers give the asserted randomness count. The referee knows the
inputs, so no locations, weights or codeword symbols need to be sent
separately.
\end{proof}

\paragraph{Example.}
For the binary Hadamard code take $\Omega=\F_2^N$ and
$c_D(z)=\langle D,z\rangle$. The two queries are $r$ and $r+e_i$,
where $e_i$ is the $i$th unit vector, and both weights are one.
Alice sends $c_D(z)S(z)+U_1(z)$ and $c_D(z)R_2(z)+U_2(z)$ at each $z$.
Bob sends $S(r)+R_2(r+e_i)$ and $U_1(r)+U_2(r+e_i)$ at each $r$.
The two corrected multipliers agree, and the two codeword symbols
sum to $D_i$. The ratio is two, but there are $2^N$ secret bits.
The size of the seed space is thus as important as the query count.

\paragraph{Two three-query examples.}
Efremenko's decoder~\cite[Algorithm~1, Lemma~3.5, Example~3.7 and
Theorem~3.8]{Efr12} for modulus $511$ translates a uniform group
element by three fixed offsets for each index. The weighted sum,
including its seed-dependent normalization, is exact. Each translation
is a permutation, giving ratio three with $9H$ secret bits over
$\F_{2^9}$, where $H\le\exp(\exp(O(\sqrt{\log N\log\log N})))$.

The binary decoder of Ball, Podolskii and Prior~\cite[Theorems~28
and~29]{BPP26} uses three blocks of size $H$ each. In their notation
the queries on seed $(r,h)$ are
$(\tau_2(x,r),h)$, $(r,h)$ and $(r,h+m(u))$, one in each block.
The first map permutes the seeds and the third translates $h$ for
each fixed $r$. The three answers sum to the requested bit on every
seed. We may use a different encoder table in each query position of
Protocol~\ref{prot:ldc}, replacing $c_D$ in both the product and the
correction by the corresponding block. The proof is unchanged, giving
ratio three at $L=H$ with $\log H\le 2^{O((\log\log N)^3)}$.
The packing below achieves a smaller sufficient length at this ratio.
The choice of decoder matters. The two reads of their Theorem~25(a)
are of large-alphabet symbols, and the binary success guarantee in
Theorem~25(c) alone does not imply~\eqref{eq:decode}.

\subsection{Perfectly smooth and uneven queries}\label{sec:uneven}

Let $H=|\mathcal R|$ and $m_0=|\Omega|$. For a perfectly smooth
decoder, each location has $b=H/m_0$ preimages under each
$\pi_{i,j}$. Replace $z$ by $b$ copies $(z,1),\ldots,(z,b)$, each
with encoder value $c_D(z)$. For every $i,j$ label the seeds in
each fiber bijectively by $[b]$. This lifts $\pi_{i,j}$ to a
bijection $\beta_{i,j}:\mathcal R\to\Omega\times[b]$. Use
$\beta_{i,j}\circ\beta_{i,1}^{-1}$ as the new queries and reindex
the weights by $\beta_{i,1}^{-1}$. This is precisely the normalized
case of Protocol~\ref{prot:ldc}. With $a$ uniform seed bits we get
$2^a$ secret symbols and $q2^a$ symbols per server.

For uneven queries we can share the copies between different query
numbers. The number of copies needed at a location is the largest
number of times any one index uses it, counting all seeds.
A bound on the probability of visiting a location need not bound
this count after division by the number of seeds. If a query is
repeated, we count every occurrence.

\begin{proposition}[Local decoding and the two lengths]\label{prop:ldc}
For any decoder in Definition~\ref{def:ldc} put
\[
 m_z=\max_{i\in[N]}\big|\{(j,r):\pi_{i,j}(r)=z\}\big|,\qquad
 M=\sum_{z\in\Omega}m_z .
\]
There is a perfect multilinear $\INDEX_N$ protocol with $H$ secret
symbols, $M$ symbols per message and $2M$ uniform coin symbols.
Thus $L=H\log|K|$ and $\rho=M/H$. In particular, if for every $i,z$
the expected number of visits to $z$ on a uniform seed is at most
$\lambda q/m_0$, then $\rho\le\lambda q$.
\end{proposition}
\begin{proof}
Give Alice a public set of slots $\mathcal B=\{(z,a):z\in\Omega,
\,a\in[m_z]\}$, with no slots when $m_z=0$. The encoder value at
$v=(z,a)$ is $c_D'(v)=c_D(z)$. For each $i$ assign the occurrences
$(j,r)$ injectively to slots $v_{j,r}$ bearing their queried location.
The assignment is public. The first slot for $r$ may depend on $i$. We therefore put a random
multiplier there and use it to mask $S(r)$ in Bob's message.

\lead{Secret and common randomness.}
For $S\in K^{\mathcal R}$ use independent uniform $R,U\in K^{\mathcal B}$.
\lead{Alice's message.} Send $A(v)=c_D'(v)R(v)+U(v)$ for all slots.
\lead{Bob's message.} Set $g(r)=R(v_{1,r})$ and send
\[
 Z(v_{j,r})=g(r)-R(v_{j,r})\quad(j>1),\qquad
 W(r)=\sum_j\lambda_{i,j}(r)U(v_{j,r})+g(r)-S(r).
\]
He also sends $Z(v)=-R(v)$ at unused slots. The $H$ omitted entries
$Z(v_{1,r})$ are zero. Thus $Z,W$ together have $M$ symbols.

\lead{Reconstruction.}
Put $Y(v)=A(v)+c_D'(v)Z(v)$. The referee obtains
\[
 \sum_j\lambda_{i,j}(r)Y(v_{j,r})-W(r)=S(r)+(D_i-1)g(r).
\]
On a one this gives $S$. On a zero the referee returns $\bot$.

\lead{Perfect joint privacy.}
The variables $A,Z,g$ are independent and uniform in their free
coordinates. Indeed these
three arrays are a bijective image of $(R,U)$, since $g,Z$ determine
$R$ and then $A$ determines $U$. To produce $W$ it suffices to add
an independent uniform table to the weighted sums of $Y$, since
$g-S$ is uniform independently of $(A,Z)$. This proves joint privacy.

\lead{Linearity and cost.}
All maps are linear at fixed inputs. The expected-visit bound gives
$m_z\le H\lambda q/m_0$ and hence the stated ratio.
\end{proof}

For example, reading position $i$ of the identity encoding on a
single seed gives $m_z=1$ for every $z$ and ratio $N$, even though
$q=1$. Reusing the same slots for different indices is essential.

\section{Reed--Muller CDS and basic packing}\label{sec:pack}

We next give an encoder for which the queries, the weights and the
corrections have simple algebraic descriptions. We first recover one
secret symbol by evaluating a polynomial on a line. We then change
the multipliers in the same protocol so as to recover several secret
symbols from the line.

\subsection{The encoder and the line decoder}\label{sec:plain}
Let $P=|K|$, $\Omega=K^m$ and $H=P^m$. Here $d$ denotes a degree bound. Assign to the $N$ indices distinct points
$x_1,\ldots,x_N\in K^m$ and choose public polynomials $F_a$ of total
degree at most $d$ such that
$F_a(x_i)=\mathbf1[a=i]$. For example, for $N\ge2$ take
$m=\lceil\log N\rceil$ and distinct binary strings as the $x_a$'s.
The selectors
\[
 F_a(X)=\prod_{b:x_{a,b}=1}X_b
        \prod_{b:x_{a,b}=0}(1-X_b)
\]
work with $d=m$. Alice's database polynomial and its Reed--Muller
encoding are
\begin{equation}
 P_D(X)=\sum_{a=1}^N D_a F_a(X),\qquad
 c_D=\Enc(D)=\big(P_D(z)\big)_{z\in\Omega}.
 \tag{RM}\label{eq:rmenc}
\end{equation}
In particular $P_D(x_i)=D_i$. The encoder is public and independent
of $i$. Only the coefficients $D_a$ in this sum depend on Alice's input.

For each seed $r\in\Omega$, Bob considers the line parametrized by
\[
 \ell_{i,r}(T)=x_i+T(r-x_i).
\]
Its value at zero is $x_i$ and its value at one is $r$. For $q=d+1$
choose distinct nonzero nodes $t_1=1,t_2,\ldots,t_q$ in $K$, which
is possible when $P>q$. The $j$th query and its interpolation weight are
\begin{equation}
 z_j=\pi_{i,j}(r)=\ell_{i,r}(t_j)=t_j r+(1-t_j)x_i,\qquad
 \lambda_j=\prod_{b\ne j}\frac{-t_b}{t_j-t_b}.
 \tag{L}\label{eq:linenodes}
\end{equation}
Since $P_D(\ell_{i,r}(T))$ has degree at most $d$, interpolation
at zero gives $\sum_j\lambda_jc_D(z_j)=D_i$. This is the usual
Reed--Muller line decoder~\cite[Section~2.2.1, Proposition~2.4]{Yek}.
For each $j$, scaling by $t_j\ne0$ followed by translation is
a permutation of $\Omega$, and $z_1=r$. We include $r=x_i$. The
restriction is then constant, and the queries use the same location
in different tables. The distinct \emph{nodes} still allow interpolation.

\subsection{One secret symbol per line}\label{sec:rmplain}
To see exactly what will change under packing, we write out
Protocol~\ref{prot:ldc} for this encoder. The seed $r$ labels a
parametrized line. Distinct seeds can describe the same geometric line.

\begin{cdsprotocol}{prot:rm}{Reed--Muller CDS for $\INDEX_N$}{Reed-Muller CDS for INDEX}
\lead{Inputs and public data.}
Alice holds $D\in\{0,1\}^N$ and Bob holds $i\in[N]$. The referee knows
both. Use the encoder~\eqref{eq:rmenc}, $q=d+1$ and the nodes
and weights in~\eqref{eq:linenodes}.
\lead{Secret.} Both servers know $S\in K^\Omega$, where $\Omega=K^m$.
\lead{Common randomness.} Sample $U_1,\ldots,U_q,R_2,\ldots,R_q$
independently and uniformly in $K^\Omega$. Set $R_1=S$.
\lead{Alice's message.} Compute $c_D=\Enc(D)$ with $c_D(z)=P_D(z)=\sum_a D_a F_a(z)$.
Send $A_1,\ldots,A_q$, where, for every $z\in\Omega$,
\[
 A_1(z)=c_D(z)S(z)+U_1(z),\qquad
 A_j(z)=c_D(z)R_j(z)+U_j(z)\quad (2\le j\le q).
\]
\lead{Bob's message.}
For each $r\in\Omega$ put $z_j=x_i+t_j(r-x_i)$. Send $(Z_2,\ldots,Z_q,W)$
given by
\[
 Z_j(r)=S(r)-R_j(z_j)\quad (2\le j\le q),\qquad
 W(r)=\sum_{j=1}^q\lambda_j U_j(z_j).
\]
Set $Z_1=0$ publicly.
\lead{Reconstruction.}
Return $\bot$ if $D_i=0$. Otherwise recompute $c_D$ and the $z_j$'s
for each $r$. Return the table $\widehat S$ given by
\[
 Y_j(r)=A_j(z_j)+c_D(z_j)Z_j(r),\qquad
 \widehat S(r)=\sum_{j=1}^q\lambda_jY_j(r)-W(r).
\]
\end{cdsprotocol}

\paragraph{Correctness and perfect joint privacy.}
The corrected answers are $P_D(\ell_{i,r}(t_j))S(r)+U_j(z_j)$.
Subtracting $W(r)$ after interpolation at zero leaves
$P_D(x_i)S(r)=D_iS(r)$. On a zero the simulator of
Proposition~\ref{prop:perm} draws $A,Z$ uniformly and computes
$W(r)=\sum_j\lambda_jY_j(r)$. The permutations in~\eqref{eq:linenodes}
ensure that this produces the joint distribution even across
intersecting lines. All products in the messages have one factor
fixed by the local input.

\paragraph{Parameters.}
There are $H=P^m$ secret symbols, $(2d+1)H$ common random symbols
and $(d+1)H$ symbols in each message. Thus
\[
                 \rho=d+1,\qquad L=P^m\log P.
\]
With the binary labels above and the least power of two $P\ge m+2$,
we obtain $\rho=\lceil\log N\rceil+1$ and $L=N^{\log\log N+O(1)}$.
Alternatively, choose $m$ least with $\binom m2\ge N$, use incidence
vectors of two-element subsets of $[m]$ and take
$F_{\{a,b\}}(X)=X_aX_b$. Over $\F_4$ this gives ratio three and
$L=2\cdot4^m$ bits. Here $m=\Theta(\sqrt N)$. We would like to keep
ratio three while using only $O(\log N)$ variables.

\subsection{Packing several secret symbols on a line}\label{sec:basicpack}

Protocol~\ref{prot:rm} uses just the constant term of the restriction.
Its higher coefficients can depend on other entries of $D$. We first
arrange that the first $p$ coefficients depend only on $D_i$. Then
we replace the constant multiplier $S(r)$ by a polynomial $G_r(T)$
of degree below $p$. Its product with the restriction has degree at
most $d+p-1$, so we need only $d+p$ nodes to carry $p$ symbols.

\paragraph{What property of the encoder suffices?}
Fix an integer $p\ge1$. We require $F_i(x_i)=1$ and, for each $a\ne i$,
every monomial of $F_a(x_i+X)$ to have total degree at least $p$.
Substituting $X=T(r-x_i)$ makes each such monomial divisible by $T^p$.
Consequently
\begin{equation}
 P_D(\ell_{i,r}(T))\equiv D_i B_{i,r}(T)\pmod{T^p},\qquad
 B_{i,r}(T)=F_i(\ell_{i,r}(T)),\quad B_{i,r}(0)=1.
 \tag{P1}\label{eq:congruence}
\end{equation}
In $K[T]/(T^p)$ the polynomial $B_{i,r}$ is a unit. For example, its
inverse is $\sum_{a=0}^{p-1}(1-B_{i,r})^a$ modulo $T^p$.
The referee can compute this inverse from the public selectors and $i,r$.
Only the constant term of $B_{i,r}$ is prescribed. The higher terms
below degree $p$ may be nonzero, so division is essential.

\paragraph{What is interpolated?}
Take $q=d+p<P$ and again fix distinct nonzero $t_1=1,\ldots,t_q$.
Use the same query maps $z_j=\ell_{i,r}(t_j)$ as before. For
$y=(y_1,\ldots,y_q)$ let
\begin{equation}
 \Jp(y)=\left[\sum_{j=1}^q y_j
                 \prod_{b\ne j}\frac{T-t_b}{t_j-t_b}\right]\bmod T^p .
 \tag{P2}\label{eq:Jp}
\end{equation}
Thus we interpolate at degree below $q$ \emph{before} retaining
the first $p$ coefficients. We always represent a residue by its unique
polynomial of degree below $p$. Sending $\Jp(y)$ costs $p$ field
symbols. For $p=1$ this map is the weighted sum in Protocol~\ref{prot:rm}.

\paragraph{Where are the secret symbols?}
Alice uses $S_1,\ldots,S_p$ as the first $p$ multiplier tables.
Bob chooses the \emph{values} of $G_r$ at $t_1,\ldots,t_p$ to be
$S_1(z_1),\ldots,S_p(z_p)$, respectively. This determines its coefficients
and saves all $p$ corrections at these nodes. For example, if $p\ge2$,
$S_2(z)$ belongs to the unique seed $r=x_i+t_2^{-1}(z-x_i)$.

\paragraph{Example with two symbols.}
Over $\F_5$ take $x_1=(0,0)$, $x_2=(1,1)$,
$F_1=(1-X_1)(1-X_2)$ and $F_2=X_1X_2$. Use $p=d=2$ and nodes
$1,2,3,4$. Consider $i=1$ and $r=(1,2)$. The first two queries are
$(1,2)$ and $(2,4)$. Put $u=S_1(1,2)$ and $v=S_2(2,4)$. Bob interpolates $G_r$ from $G_r(1)=u$ and $G_r(2)=v$. We have
\[
 G_r(T)=(2u-v)+(v-u)T,\quad
 P_D(\ell_{1,r}(T))=D_1(1-T)(1-2T)+2D_2T^2 .
\]
The other queries are $(3,1)$ and $(4,3)$. To change their multipliers
to $G_r(3)$ and $G_r(4)$, Bob sends the two corrections
\[
   (2v-u)-R_3(3,1),\qquad (3v-2u)-R_4(4,3).
\]
After removing the pads, the referee has the first two coefficients
of the product. These depend on the database only through
$D_1$. Multiplying by $1+3T$ modulo $T^2$ cancels
$(1-T)(1-2T)$ and gives $D_1G_r$. For $i=2$, both factors of $F_1$
vanish at $x_2$, so the same order-two condition holds there.

\begin{cdsprotocol}{prot:packed}{Packed Reed--Muller CDS for $\INDEX_N$}{Packed Reed-Muller CDS for INDEX}
\lead{Inputs and public data.}
Alice has $D\in\{0,1\}^N$ and Bob has $i\in[N]$. The referee has both.
Use $\Omega=K^m$, the encoder~\eqref{eq:rmenc} satisfying
\eqref{eq:congruence}, $q=d+p$ nonzero distinct nodes with $t_1=1$,
and $\Jp$ from~\eqref{eq:Jp}.
\lead{Secret.} Both servers know $S=(S_1,\ldots,S_p)\in(K^\Omega)^p$.
\lead{Common randomness.} Sample $U_1,\ldots,U_q,R_{p+1},\ldots,R_q$
independently and uniformly in $K^\Omega$. Set $R_j=S_j$ for $j\le p$.
\lead{Alice's message.} Compute $c_D=\Enc(D)$ with $c_D(z)=P_D(z)=\sum_aD_a F_a(z)$.
Send $A_1,\ldots,A_q$, where, for every $z\in\Omega$,
\[
 A_j(z)=\begin{cases}
 c_D(z)S_j(z)+U_j(z)&1\le j\le p,\\
 c_D(z)R_j(z)+U_j(z)&p<j\le q .
 \end{cases}
\]
\lead{Bob's message.}
For each $r\in\Omega$ put $z_j=x_i+t_j(r-x_i)$ and interpolate
the unique $G_r$ of degree below $p$ with
\[
                   G_r(t_j)=S_j(z_j)\qquad (1\le j\le p).
\]
Send $(Z_{p+1},\ldots,Z_q,W)$ given by
\[
 Z_j(r)=G_r(t_j)-R_j(z_j)\quad(p<j\le q),\qquad
 W(r)=\Jp\big((U_j(z_j))_{j=1}^q\big).
\]
Set $Z_j=0$ publicly for $j\le p$. Send $W(r)$ as $p$ coefficients.
\lead{Reconstruction.} Return $\bot$ if $D_i=0$. Otherwise recompute
$c_D$, the $z_j$'s and $B_{i,r}$ for every $r$. Compute
\[
 \begin{aligned}
 Y_j(r)&=A_j(z_j)+c_D(z_j)Z_j(r) \qquad(j\in[q]),\\
 \widehat G_r&=B_{i,r}^{-1}
            \left(\Jp\big((Y_j(r))_{j=1}^q\big)-W(r)\right)\bmod T^p .
 \end{aligned}
\]
Evaluate the representative of degree below $p$ and set
$\widehat S_j(z_j)=\widehat G_r(t_j)$ for $j\le p$. Return the $p$ tables.
\end{cdsprotocol}

\begin{proposition}[Packing on a line]\label{prop:line}
Under the selector hypothesis above, if $\deg F_a\le d$ for all $a$
and $P>d+p$, Protocol~\ref{prot:packed} is a perfect multilinear
CDS for $\INDEX_N$ with
\[
 \ell=pP^m,\qquad M=(d+p)P^m,\qquad
 \rho=1+d/p,\qquad L=pP^m\log P .
\]
Each message has $M$ symbols and the common randomness has $2M-\ell$
independent uniform symbols.
\end{proposition}
\begin{proof}
\textbf{Correctness.}
For $j\le p$ the multiplier is already $G_r(t_j)$. For $j>p$
Bob's correction makes it $G_r(t_j)$. Thus for every $j$,
\[
 Y_j(r)=P_D(\ell_{i,r}(t_j))G_r(t_j)+U_j(z_j).
\]
By linearity of $\Jp$, subtracting $W(r)$ removes the additive pads.
The product has degree at most $d+p-1=q-1$, so interpolation at the
$q$ nodes recovers the product exactly. We obtain
\[
 \Jp\big((Y_j(r))_j\big)-W(r)
   \equiv P_D(\ell_{i,r}(T))G_r(T)
   \equiv D_i B_{i,r}(T)G_r(T) \pmod{T^p}.
\]
On a one the representative of degree below $p$ after division is exactly
$G_r$. Evaluating it at $t_1,\ldots,t_p$ gives $S_j(z_j)$ for $j\le p$.
This order matters. At a nonzero $t_j$, two representatives of the
same residue class modulo $T^p$ can have different values. We evaluate
only after taking the unique representative of degree below $p$.
Each $\pi_{i,j}$ is a permutation, so the assignments fill every
entry of every secret table exactly once.

\lead{Perfect joint privacy.}
On a zero the last display gives
$W(r)=\Jp((Y_j(r))_j)$ for every seed. The simulator samples $A$ and
the transmitted $Z$ tables independently and uniformly, forms $Y$
and uses this formula for $W$. Indeed, for any fixed secret all
$G_r$'s are fixed. For every $j>p$ the table $Z_j$ is a translate of
a permuted, negated uniform table $R_j$. These are independent over
$j$, even when different lines use the same point in different tables.
Conditional on the multipliers, all of $A$ is independently uniform
by the $U_j$'s. This proves the asserted joint law, including the
dependence of $W$ on the rest of the transcript.

\lead{Linearity and cost.}
Interpolation, reduction modulo $T^p$, evaluation and multiplication
by a fixed codeword symbol or a fixed inverse are linear operations.
In particular Alice's multiplier $R_j(z)$ is multiplied by
$c_D(z)$, a constant once $D$ is fixed. The following counts are in field symbols per
seed, with $H=P^m$ seeds in all.
\[
\begin{array}{lcc}
\toprule
 &\text{Protocol~\ref{prot:rm}} &\text{Protocol~\ref{prot:packed}}\\
\midrule
 \text{Secret} &1&p\\
 \text{Common randomness} & 2(d+1)-1 &2(d+p)-p\\
 \text{Alice} & d+1 & d+p\\
 \text{Bob's corrections} & d & d \\
 \text{Bob's pad information} & 1 & p \\
 \text{Bob's total} & d+1 & d+p \\
\bottomrule
\end{array}
\]
In the last column Bob sends $q-p=d$ corrections and $p$ coefficients.
Multiplication by $H$ gives the claimed dimensions.
\end{proof}

\paragraph{Cost in the example.} Over the 25 seeds the protocol carries 50 secret symbols and each
server sends 100 symbols, using 150 independent common symbols. Two separate uses of
Protocol~\ref{prot:rm} would require 150 symbols per server.

\paragraph{Where the length saving occurs.}
With $p=1$ the two protocols agree, including their common randomness.
For fixed $m,P$, packing increases the secret dimension by a factor
of $p$ and replaces $p(d+1)$ transmitted symbols per seed by $d+p$.
At a fixed ratio we can therefore afford a larger degree $d$. The
saving in length comes from the much smaller number of variables
needed to represent the same database.

\subsection{A logarithmic number of variables}\label{sec:distance}
We can enforce multiplicity using an error-correcting code. The
distance between two words will count the number of factors in one
selector that vanish at the point of the other word.

To arrange~\eqref{eq:congruence}, choose $N$ words of length $b$ on $A$
letters with pairwise Hamming distance at least $p$. Represent each letter
by $0$ or one of the $A-1$ unit vectors. The indicator polynomials are
the coordinates and one minus their sum. For word $j$, multiply its $b$
letter indicators to obtain $F_j$. Every disagreement with word $i$
gives one factor with zero constant term at $x_i$. This proves the
multiplicity requirement with $m=(A-1)b$ and $d=b$.

For fixed $0<\delta<1-1/A$, take $p=\lceil\delta b\rceil$ and
$b=O_{A,\delta}(\log N)$. Indeed the probability that two uniform words
have distance below $p$ is at most
$[e^{t\delta}(1/A+(1-1/A)e^{-t})]^b$ for any $t>0$, by applying
Markov's inequality to the negative exponential of the distance.
The base is below one for small $t>0$, so a union bound suffices.

With $A=4$, even $b$ and $p=b/2$ the ratio is three. The least power
of two $P>b+p$ gives
\[
          L=(b/2)P^{3b}\log P=N^{O(\log\log N)} .
\]
Thus we have replaced the $\Theta(\sqrt N)$ variables in the degree-two
example by $O(\log N)$ variables. For any fixed $c>2$ we may choose $A$
and $\delta$ with $1/(c-1)<\delta<1-1/A$. With the least power
of two $P>b+p$ we have $1+b/p\le c$ and $L=N^{O_c(\log\log N)}$.
The next section reduces the exponent by choosing the interpolation
conditions directly.

\section{Improved packing and shorter secrets}\label{sec:short}

\subsection{From tables to linear maps}\label{sec:extract}

In Protocol~\ref{prot:packed}, Alice multiplies the entries of $R$
by the corresponding encoder symbols and adds $U$. Bob supplies a
correction $Z$ so that the multipliers $R+Z$ form valid evaluations
of polynomials. Finally the referee applies a linear map to recover
the secret. To replace scalar evaluations by operators, we isolate
these three maps.

Write $M$ for the number of symbols in each message and $h$ for the
secret dimension. Let $T_1,\ldots,T_N$ be operators on $K^M$, and
put $T_D=\sum_{a=1}^N D_a T_a$. For each $i$ let $V_i:K^h\to K^M$
and $E_i:K^M\to K^h$ be linear maps such that
\begin{equation}
              E_iT_aV_i=\mathbf1[i=a] I_h . \tag{E}\label{eq:extract}
\end{equation}
In particular $V_i$ is injective and $E_iT_DV_i=D_i I_h$.
We call $V_i$ the encoding of the multipliers and $E_i$ the extraction
map. There is no requirement that $T_D$ be diagonal.

\begin{lemma}[Disclosure by extraction]\label{lem:extract}
Equation~\eqref{eq:extract} gives a perfect multilinear $\INDEX_N$
protocol over $K$ with secret dimension $h$, two messages of $M$ symbols
each and $2M$ uniform coin symbols. Only Bob needs the secret in forming
the messages. If all $V_i$ have a common left inverse, a variant uses
$2M-h$ coin symbols. In either case $\rho=M/h$ and $L=h\log|K|$.
\end{lemma}
\begin{proof}
Choose a public left inverse $\Pi_i$ of $V_i$. First suppose the
servers use independent uniform $R,U\in K^M$ and a secret $S\in K^h$.
As in the uneven-query construction, Bob uses $g=\Pi_i R$ in place of
the secret in the corrections and masks the secret separately. They send
\begin{equation}
 \underbrace{A=T_D R+U}_{\text{Alice}},\qquad
 \underbrace{Z=V_i g-R,\qquad W=E_i U+g-S}_{\text{Bob}} .
 \tag{M}\label{eq:messages}
\end{equation}
Since $\Pi_i Z=0$, Bob sends only the $M-h$ coordinates of $Z$ in a
public basis of $\ker\Pi_i$, followed by $h$ coordinates of $W$.
The referee recovers $Z$ and computes
\[
             E_i(A+T_D Z)-W=S+(D_i-1)g .
\]
This gives $S$ on a one. The triple $(A,Z,g)$ is uniform on
$K^M\times\ker\Pi_i\times K^h$, since the inverse is
$R=V_i g-Z$, $U=A-T_D R$. On a zero, conditional on $A,Z$, the
message $W=E_i(A+T_D Z)+g-S$ is therefore uniform for every $S$.
This proves perfect privacy.

If $\Pi_i=\Pi$ for all $i$, Alice as well as Bob can arrange $g=S$.
Fix a public right inverse $J$ of $\Pi$. Sample $R=JS+R_0$ using
$M-h$ independent uniform coordinates for $R_0$ in $\ker\Pi$, and
sample $U$ as before. Use~\eqref{eq:messages} with $g=S$, so that
$W=E_i U$. The same inverse now shows that $(A,Z)$ is uniform on
$K^M\times\ker\Pi$ for each $S$. On a zero $W=E_i(A+T_D Z)$.
Both versions are linear in the secret and the independent coins.
\end{proof}

\paragraph{A commutator example.}\label{par:cyclic}
There is a useful link with the coefficient identity in
Zyskind~\cite[Section~3.1 and Lemma~3.2]{Zys26}. On $\F_p^p$, for
a prime $p$, use $Me_a=e_{a+1\bmod p}$ and
$\partial e_a=a e_{a-1}$, with $\partial e_0=0$. Then
$[\partial,M]=\partial M-M\partial=I$, also at $a=p-1$ since
$-(p-1)=1$ in $\F_p$. Zyskind uses commutators on tensor factors
to read coefficients. We record the following CDS consequence.

Take $\lceil N/2\rceil$ factors, with $h=p^{\lceil N/2\rceil}$.
On each factor use two pairs $(P_i,C_i)$, namely $(\partial,M)$ and
$(-M,\partial)$, acting by the identity on all other factors. Discard
the last pair if necessary. We have $[P_i,C_j]=\mathbf1[i=j]I_h$.
Consequently
\[
 T_j=\diag(C_j,C_j),\qquad V_i=\binom{I_h}{P_i},\qquad
 E_i=(P_i,\,-I_h)
\]
satisfy~\eqref{eq:extract}. Projection to the first half is a common
left inverse. Lemma~\ref{lem:extract} gives ratio two, length
$h\log p$ and $3h$ common symbols. At $p=2$ this halves the exponent
in the Hadamard example, but the length is still exponential.
Section~\ref{sec:weyl} will use a nilpotent shift and interpolation
to reduce the number of tensor factors.

\paragraph{Recovering the packed protocol.}
Index the $M=qH$ coordinates by $(j,z)$, and let $\Pi$ retain the
first $p$ tables. In Protocol~\ref{prot:packed}, $T_D$ is diagonal
with entry $c_D(z)$ at $(j,z)$. Place $G_r(t_j)$ at $(j,z_j)$ in
$V_iS$. Then $\Pi V_iS=S$. To define $E_i$, read the $q$ entries
of each seed, apply $\Jp$, divide by $B_{i,r}$ modulo $T^p$, and
evaluate the resulting representative at the first $p$ nodes, placing
each value back at $(j,z_j)$. The proof of Proposition~\ref{prop:line}
gives~\eqref{eq:extract} by taking $D$ to be each unit vector in turn.
The correction entries are merely reordered. Bob's $E_iU$ is an
invertible change of coordinates of the $p$ coefficients per seed
sent in that protocol. In the next constructions we change the
operators while keeping the same disclosure calculation.

\subsection{Economizing on the number of directions}\label{sec:direct}
In Section~\ref{sec:distance} we used a separate group of variables
for every letter. For our purposes it suffices to make certain Taylor
coefficients zero. We may choose all the variables together. In odd
characteristic we can make a second saving by replacing scalar
evaluations with operators.
\begin{theorem}\label{th:packed}
For every fixed $c>2$, every $f:[n]^2\to\{0,1\}$ and $\INDEX_N$ admit
perfect multilinear protocols of ratio at most $c$ with
\[
 \log L\le\frac{\theta\log N}{\log(c-1)}
  \left(\log\log N+\log\log\log N+O_c(1)\right).
\]
Here $\theta=1$ for a binary protocol and $\theta=1/2$ over odd prime
fields. Theorem~\ref{th:poly} improves both leading constants at $c=3$.
\end{theorem}
\paragraph{Counting conditions.}
The coefficient of $X^\nu$ in $F(x+X)$ is the Hasse derivative of
order $\nu$ at $x$~\cite[Section~2]{DKSS13}. This is the notion of multiplicity used in
multiplicity codes~\cite[Definitions~5, 6 and~8]{KSY}. Here the vanishing
conditions are used to design the selectors. Alice still supplies only
one symbol per evaluation position. Vanishing to order $p$ imposes at
most $\binom{m+p-1}{m}$ linear conditions, one for each monomial of
degree below $p$.

Over a field of size $P>2d$, the required $N$ points and degree-$d$
selectors exist whenever
\[
           \binom{m+d}{m}>2N\binom{m+p-1}{m}. \tag{P}\label{eq:P}
\]
Draw $2N$ independent uniform points. For each point, first expose all
the others. By~\eqref{eq:P} one can choose a nonzero polynomial of degree at most
$d$ vanishing to order $p$ at the exposed points. Its probability of
vanishing at the remaining point is at most $d/P<1/2$. Hence the
expected number of successes exceeds $N$. In any realization with at
least $N$ successes they are distinct. Keep $N$ of them and normalize
each polynomial at its own point. Proposition~\ref{prop:line} applies
when $d\ge p$, as will be the case below.

\paragraph{Interpolating vectors.}
In the proof of Proposition~\ref{prop:line} we interpolated the product
of a scalar polynomial and an unknown polynomial separately for each
direction. Stack all the directions in one column. The proof only needs
an invertible constant term at the requested index and vanishing low
coefficients everywhere else. This allows the directions to mix.

\begin{lemma}[Operator interpolation]\label{lem:operator}
Let $s\ge1$ and fix $q=d+s$ distinct nonzero nodes $t$. At each node
let $C_{j,t}$ be a matrix on $K^{M_0}$ for each $j$, and let $S_{i,t}$
be invertible for each $i$. Suppose
\[
 S_{i,t}^{-1} C_{j,t} S_{i,t}=R_{ij}(t),\qquad
 \deg R_{ij}\le d,\quad R_{ij}\equiv0\bmod T^s\ (j\ne i),
 \qquad R_{ii}(0)\ \text{invertible}.
\]
Then~\eqref{eq:extract} holds with $M=(d+s)M_0$ and $h=sM_0$.
\end{lemma}
\begin{proof}
Set $T_j=\diag_t C_{j,t}$. Identify the input of $V_i$ with the $s$
coefficients of a column $G(T)$ of degree below $s$. Send it to the
array $(S_{i,t}G(t))_t$. For $E_i$, first undo $S_{i,t}$ at each
node. On $T_jV_iG$ this leaves the values of $R_{ij}(T)G(T)$, of
degree at most $d+s-1=q-1$. Interpolate this column at degree below
$q$ and call the result $H$. Solve $R_{ii}Y=H\bmod T^s$, returning
the first $s$ coefficients of $Y$. Explicitly, if
$R_{ii}(T)=\sum_b R_bT^b$ with $R_b=0$ above degree $d$, then
\[
 Y_a=R_0^{-1}\left(H_a-\sum_{b=1}^a R_bY_{a-b}\right)
                           \qquad(0\le a<s).
\]
This is a linear map. The inverse acts on the left throughout, and
no two matrices need commute. Uniqueness gives $Y=G$ for $i=j$ and
$Y=0$ otherwise.
\end{proof}
For the line decoder, $C_{j,t}$ is diagonal with entries $F_j(y)$,
and $S_{i,t}$ maps the basis vector at $r$ to the one at
$\ell_{i,r}(t)=x_i+t(r-x_i)$. Thus $R_{ij}$ has diagonal entries
$F_j(\ell_{i,r}(T))$. We have $s=p$
and $M_0=P^m$. Our next choice gives $s=p-1$ and $M_0=P^{m/2}$.

\subsection{Two variables on one space in odd characteristic}\label{sec:weyl}
Consider the $P$-dimensional space of univariate polynomials modulo
$Z^P$, where $P$ is an odd prime. Multiplication by $Z$ and differentiation
are both well defined, since $(Z^P)'=0$. Differentiating after multiplying by $Z$ gives the original
polynomial plus $Z$ times its derivative.
This Weyl relation lets a single change of basis translate both operators.
The translation has a correction term. We will see that only one low
coefficient must be given up to accommodate it.

Assume $p\ge2$ and $P>2d\ge2p$. Put $K=\F_P$, $m=2a$ and
$V=(K[Z]/Z^P)^{\otimes a}$, of dimension $M_0=P^a$. On factor $j$ let
$X_j$ multiply by $Z$ and $Y_j$ differentiate. We have $[Y_j,X_j]=I$
and different factors commute. Here $X_j^P=0$, whereas the cyclic
shift in the commutator example satisfies $M^P=I$. Order the operators as
$A=(X_1,Y_1,\ldots,X_a,Y_a)$. Given $x=x_i=(u_1,v_1,\ldots,u_a,v_a)$ put
\[
 H=\sum_j(v_jX_j-u_jY_j),\quad B=H^{P-1}/(P-1)!,\quad
 S(z)=\sum_{l=0}^{P-1}z^lH^l/l!.
\]
Since $[A_j,H]=x_j I$, $H^P$ commutes with every $A_j$. Such an operator
is scalar, as it preserves the common kernel of all derivatives, which is
spanned by $1$, and commutes with all multiplications. As $H^P$ reverses
degree parity, it is zero. Thus $B^2=0$, $S(z)^{-1}=S(-z)$ and the
commutator formula gives
\[
 [A_j,S(z)]=x_j z(S(z)-z^{P-1}B),\qquad
 S(z)^{-1}A_j S(z)= A_j+zx_j(I-B)
 \quad(z\in\F_P).
\]
Indeed $S(-z)B=B$ by $H^P=0$. The omitted top term in the commutator
contributes $-x_jz^P B$, and $z^P=z$ for $z$ in the prime field.
This last equality is used only at the chosen nodes. For any word
$W$ of length $e<P-1$ in the operators, $BWB=0$. Moving the right
$H^{P-1}$ through $W$ uses scalar commutators and loses at most one
power per letter, leaving at least $2P-2-e\ge P$ powers together.

For a monomial, replace its variables in order by the indicated
operators and multiply in that order. Extend this rule linearly.
Use $C_{j,t}=F_j(tA)$ in this sense and $S_{i,t}=S(t^{-1})$.
Conjugation of the ordered product at a node gives the value of the
formal polynomial obtained by substituting $TA+x_i(I-B)$ in the
same order. To see the low coefficients, first expand the commutative
polynomial $F_j(x_i+X)$ and substitute $TA_b-x_{i,b}B$ for $X_b$.
The two expansions agree because only the scalar shifts have been
moved past other factors. We use no multiplicativity of the ordering
map on arbitrary polynomials.

In a product of $e\le d$ displaced factors, two consecutive
occurrences of $B$ enclose a word of length at most $d-2<P-1$,
so such a term vanishes. At most one factor can therefore lose its
$T$, and for $e\ge1$ the product is divisible by $T^{e-1}$. Off
target $e\ge p$, so $s=p-1$ suffices. On target only the constant
and linear terms can contribute at zero. They give $I+\lambda B$
for some scalar $\lambda$, with inverse $I-\lambda B$. This verifies
the hypotheses of Lemma~\ref{lem:operator} with $s=p-1$. In the binary case use
the scalar evaluation version of that lemma with $s=p$.

\paragraph{Parameters.}
Put $r=c-1$, $a_0=\log N$, $u=\lceil\log a_0\rceil$. Take $m$ the least
even integer at least $(a_0+4)/(\log r-20/u)$, $p=mu$ and
$d=\lfloor(r-1/u)p\rfloor$. For large $N$ take a prime or power of two
$2d<P\le4d$ (Bertrand's postulate or rounding). The ratio of the binomials
in~\eqref{eq:P} is at least
$((d+1)/(p+m))^m\ge 2^{m(\log r-5/u)}>2N$, using
$-\log(1-z)\le3z$ for $z\le1/2$, $z\ge0$.
In both cases $1+d/s\le c-1/(2u)$ eventually. Now
$L=sP^{\theta m}\log P$, $m=a_0/\log r+O_c(a_0/u)$ and
$\log P=\log a_0+\log\log a_0+O_c(1)$, proving Theorem~\ref{th:packed}.
For bounded sizes we can pad the database to the first sufficient size.

\subsection{Interpolation on linear spaces}\label{sec:window}

For the line construction to attain ratio three we take $d$ about $2p$.
Condition~\eqref{eq:P} then calls for about $\log N$ variables, and the field
must supply all $d+p$ evaluation points. To reduce the length further
we separate the number of usable coefficients from the number of
points on a line. We work with monomials in several variables, each
exponent bounded separately. The following are the two parameter
choices we will obtain from this approach.
\begin{theorem}\label{th:poly}
Let $\theta=1$ in characteristic two and $\theta=1/2$ in odd characteristic.
For every fixed $C>\theta$ and all sufficiently large $N$, every
$f:[n]^2\to\{0,1\}$ with $n=N$, and $\INDEX_N$, have perfect
multilinear protocols with
\[
        L\le N^C,\qquad \rho=O_C((\log N)^{\theta/(2(C-\theta))}).
\]
Alternatively, $\rho\le3$ is attainable with
\[
        \log L\le \bigg(\frac{\theta}{2\log(69/44)}+o(1)\bigg)
                         \log N\log\log N .
\]
These are existence statements over finite fields of the indicated
characteristics, allowing the odd prime to vary. The binary extension
versions expand to binary protocols. The first assertion includes the
field size in $L$.
\end{theorem}

For clarity, the exponents at ratio three are
$\beta=0.7703058339\ldots$ in the binary case and
$\beta/2=0.3851529169\ldots$ in odd characteristic, with
$\beta=1/(2\log(69/44))$. In particular the sufficient lengths are at most
$N^{(0.770306+o(1))\log\log N}$ and
$N^{(0.385153+o(1))\log\log N}$, respectively.

\paragraph{From a coefficient to an edge.}
Use two groups of variables $X,Y$. Index $i$ will specify a linear
space $Y=Z_i X$. We shall use some monomials $X^x$ as inputs and
others $X^y$ as outputs. Multiplication by $X^{y-x}$ takes one to
the other if $x\le y$ coordinatewise. For example, multiplying
$X_1X_2$ by $X_1^2$ reaches $X_1^3X_2$, a gain of two in total degree.
No term of $X$-degree below two can make this move. If all output
weights exceed all input weights by at least $g$, the same observation
rules out \emph{every} such move by terms of $X$-degree below $g$.

Thus the interpolation problem is to prescribe a monomial on the target
space and to forbid large $X$-degrees in the expansions at the other
spaces. This costs fewer constraints than prescribing all these expansions.
We first show that the constraints leave enough freedom, then show how
to realize many edges simultaneously without losing rank.

\subsubsection{A restriction lemma for truncated polynomials}
Here $P$ denotes a truncation parameter. We will be free to extend the
field while keeping $P$ fixed.

\begin{lemma}[Restriction to a generic graph]\label{lem:restriction}
Let $P$ be a power of the characteristic. Use $l$ variables $X$ and $r$ variables $Y$, with every
$P$th power of an individual variable set to zero. Let $R_d$ be the homogeneous degree-$d$ part,
$U\le R_d$ any subspace, and let $D_j(d)=[z^d](1+\cdots+z^{P-1})^j$. If $r>l$, then
\[
 \codim_{R_d}U< D_{r-l}(d)/\binom{r}{l}
 \quad\Longrightarrow\quad
 \{F(X,ZX):F\in U\}=(K[X]/(X_j^P)_j)_d
 \tag{W1}\label{eq:W1}
\]
for a generic $r\times l$ matrix $Z$ over the algebraic closure, extending scalars throughout. The
right side means the degree-$d$ part of the truncated ring.
\end{lemma}

\begin{proof}
The idea is to pass to leading monomials. If a prescribed monomial
is missing after restriction, the symmetry of a generic change of
variables forces many other monomials to be missing before restriction.

Work over the algebraic closure and order variables with $X$ first.
After a generic invertible linear substitution take
the span $I$ of the lexicographic leading monomials of the transformed space. Substitution respects
the ideal by Frobenius. The pivot set is constant on a nonempty open set by the minor test for
ranks applied to all initial segments of the column order. In detail,
a column is a pivot exactly when it increases the prefix rank. The
nonzero minors certifying these maximal ranks can all be kept nonzero
at once. This monomial space is stable under adding an earlier variable to a later one. Indeed scale
the variables by $t^{-c_j}$ with $c_j=P^{r+l-j}$, giving a diagonal substitution $D(t)$. Row
reduction followed by this scaling and pivot normalization has limit $I$ at zero. For a shear $S$
sending a later variable to itself plus an earlier one, $D(t)^{-1}SD(t)$ tends to the identity. The
perturbed substitution still has the same pivots and regular normalized
rows at zero. Indeed, if $g$ is the initial substitution, then
\[
 S D(t)gU=D(t)\big(D(t)^{-1}S D(t)\big)gU.
\]
For the shear from variable $j$ to itself plus variable $i$, $i<j$,
the new off-diagonal coefficient in parentheses is $t^{c_i-c_j}$.
The left side limits to $SI$ and the right side to $I$, proving stability.

For clarity, the limit here is algebraic. With generic substitution entries treated as independent
indeterminates, the nonzero pivot minors are units at $t=0$. Minors identically zero remain zero
under the perturbation. All nonpivot terms in each normalized row have strictly smaller weight than
its pivot, so after rescaling they vanish at zero.
If a pure $X$ monomial $X^\nu$ of degree $d$ were missing from $I$, take any list of $r-l$ exponents
below $P$ with sum $d$. Cut its consecutive units at the partial sums of $\nu$, splitting entries
only when a cut falls inside one. A zero entry remains a separate part with its own start, even at a
cut. Repeated cuts add no parts. At most $l-1$ splits occur. Pad with
trailing zeros to obtain $r$ exponents. The corresponding pure $Y$ monomial must be absent from $I$.
Otherwise send each entire exponent to its assigned $X$ variable by shears, obtaining $X^\nu$ with
coefficient one. There are at most $\binom{r}{l}$ original lists per output, since marking the $r-l$
starting positions of the original entries recovers the list. Sum from
each mark up to the next mark, or to the end for the last one. Trailing
padding does not affect the last sum. The missing monomials thus number
at least $D_{r-l}(d)/\binom rl$, contradicting the codimension bound. Thus all pure $X$ monomials are pivots, so restriction to a
generic $l$-plane is onto. Indeed, setting the transformed $Y$ to zero
retains the triangular submatrix on the pure $X$ columns. Such a plane is a graph over $X$ up to an invertible change of its
coordinates. This proves \eqref{eq:W1}.
\end{proof}

\sect{A degree window}
Take independent generic $r\times l$ matrices $Z_i$, one per address. Fix a target address $j$. For
integers $d\ge g>0$, require that every monomial of $F(X,Y+Z_iX)$ have $X$-degree $<g$ at all $i\ne
j$. Per address these homogeneous linear conditions number at most
\[
 B_{d,g}=\binom{d+l}{l}\binom{r+d-g}{r}.
\]
Indeed the forbidden terms have $Y$-degree at most $d-g$. Whenever
\[
                  N B_{d,g}\binom rl<D_{r-l}(d),\tag{W2}\label{eq:W2}
\]
\eqref{eq:W1} lets us prescribe $F(X,Z_j X)$ arbitrarily in the truncated degree-$d$ space. For this argument
fix all other matrices first. The target is still generic. More precisely, over the rational
function field of the other
matrices the unknown target matrix is generic. The constraints and the
matrix obtained by adjoining the target rows both attain their generic
ranks on nonempty open sets. The latter rank exceeds the former by
the dimension of the prescribed space. Taking products of the witnessing
minors gives all requirements simultaneously. At such a choice
the rank difference is the rank of the target map on the kernel of
the other constraints. Thus we can solve separately for each desired
monomial after fixing one common collection of planes.

\subsubsection{Realizing translation by a change of basis}
In the odd-characteristic construction on a line we paid for a
correction term because the shifts were field elements. Here the
shifts are linear forms in truncated variables. Their $P$th powers
vanish, so the Weyl operators implement the shifts exactly.

The $X$ variables always act by multiplication on their truncated ring. In the binary case take $P$
a power of two and use multiplication by $Y$ on a second truncated ring. Substitution $Y\mapsto
Y+Z_iX$ is an invertible change of basis. The space has dimension $P^{l+r}$.

In odd characteristic take $P$ an odd prime and $r$ even. Realize each pair of $Y$ variables as
multiplication by $z$ and differentiation $\partial_z$ on $K[z]/z^P$, using separate variables for
the pairs. The dimension is $P^{l+r/2}$. Evaluate monomials in this fixed order. This defines a linear map
on the monomial basis. The paired operators need not commute, so we
only use substitutions that preserve the ordering of the pairs. For $u,v$ the two corresponding
entries of $Z_iX$, translation $f(z)\mapsto f(z-u)$ followed by multiplication by
$\sum_{a<P}(vz)^a/a!$ gives an invertible $S$ with
\[
 S^{-1}zS=z+u,\qquad S^{-1}\partial_z S=\partial_z+v .
\]
Indeed $u^P=v^P=0$, so translation respects the quotient and the derivative of the displayed unit is
$v$ times itself. Thus conjugation implements the required substitution exactly.

\subsection{Turning matched monomials into full rank}\label{sec:grid}
A polynomial that realizes one edge usually acts on many other inputs
as well. We must make sure that these additional entries do not cancel
the determinant of the desired submatrix. We introduce a second copy of
the exponent grid. It lets us distinguish the edges in the determinant
without assigning an independent variable to every matrix entry.

Write $\theta=1/2$ in odd characteristic and $\theta=1$ in characteristic two. Let $\mathcal
G=\{0,\ldots,P-1\}^l$, with weight $|x|=\sum x_j$. Use $J$ copies (tags) of the operator space just
constructed, and a further register indexed by $\mathcal G$ with addition modulo $P$. This gives
\[
                         M=J P^{\theta r+2l}.
\]
Choose input and output subsets of the tagged grid. For input tag $a$ and output tag $b$ suppose
every selected output weight exceeds every selected input weight by at least $g_{ab}>0$. Allow edges
from $(a,x)$ to $(b,y)$ when $y\ge x$ coordinatewise and $d=|y|-|x|$ belongs to a specified set of
degrees satisfying \eqref{eq:W2} for $g=g_{ab}$.

\begin{lemma}[Matching]\label{lem:match}
A matching of $m>0$ edges gives~\eqref{eq:extract} with
$h=mP^{\theta r+l}$. The protocol~\eqref{eq:messages} has
$\rho=JP^l/m$ and $L=mP^{\theta r+l}\log|K|$.
\end{lemma}

\begin{proof}
Retain only the matched inputs and outputs. For target $j$ and each tag pair and permitted increment
$w=y-x$, choose the homogeneous polynomial from the degree window with prescribed restriction $X^w$
and degree $d=|w|$. Use its operator in the corresponding block, tensoring with
\[
 |z\rangle\longmapsto c_{ab,w,z}|z+w\rangle
\]
on the extra register. Sum these operators with a scalar factor $t^d$ per term to obtain $T_j$. Use
separate coefficient variables for distinct tag, increment and register choices.
Write $S_i$ for the simultaneous change of basis implementing $Y\mapsto Y+Z_iX$,
so the transformed operator is $S_i^{-1}T_j S_i$. At address $i$ work
in the basis implementing $Z_i$. Include the matched input coordinates and project to the matched
outputs, with all other registers free. If $i\ne j$ the forbidden-degree constraints make this
rectangle zero.

For $i=j$ an entry from $x$ to $y$ is divisible by $t^{|y|-|x|}$ because a term of degree $d$ raises
weight by at most $d$. In its coefficient at that power only the prescribed pure $X$ term
contributes. A pure term $X^w$ survives exactly when
$y=x+w$ without truncation, with the specified tags. This gives a matrix
supported on allowed edges, with the identity on the $P^{\theta r}$-dimensional register. The lowest
possible determinant power is the sum of output weights minus the sum of input weights, counted with
multiplicities. Its coefficient is the determinant of this leading matrix.

At that power the difference $z-x$ is conserved modulo $P$. Within each such component the edge
variables are distinct, since $z$ determines $x$ and $w$ then determines $y$. Fix the value of $z-x$ and one basis index of the identity
factor. Each matched grid edge occurs once in this component, and
the product of the corresponding distinct variables occurs once in
its determinant, with coefficient $\pm1$. Components may reuse
variables. Their determinants multiply in a polynomial ring over a
field, so the product is still nonzero, including in characteristic
two. Specialize for full rank. More explicitly, let $I$ include the
matched input coordinates and let $\Pi$ project onto the matched outputs
(in each case keeping both free factors). Then
\[
 A_i=\Pi S_i^{-1}T_iS_i I,\qquad
 V_i=S_i I,\qquad E_i=A_i^{-1}\Pi S_i^{-1}.
\]
The matrix $A_i$ is invertible and the off-target rectangles vanish.
This proves~\eqref{eq:extract}.

\textbf{Field cost.} The off-target coefficient matrices have entries of degree at most $d$ in the
plane parameters. Preserve generic ranks of both the constraints and their augmentation by the
target map by keeping one maximal minor each. Sizes are at most $P^{r+l}$. The determinant test
above has degree at most $M(1+\max d)$ for fixed planes. First
specialize the plane minors and solve the resulting linear systems,
then specialize the determinant variables, including $t$. In both
steps the degree budget includes a product over all addresses and
all windows. The two successive choices
give $\log|K|=O(\log N+\log M+\log(2+\max d))$ by a finite extension and the polynomial root bound,
since $J$ is bounded and we have at most $1+\max d$ degrees per pair. In particular $P^{r+l}\le M^2$ in both representations.
\end{proof}

\subsection{Polynomial length from one weight interval}\label{sec:single}
The first application of Lemma~\ref{lem:match} allows the matched
fraction to be a negative power of $\log N$. We take inputs in a narrow
band below the mean weight and outputs in its reflection above the mean.
This keeps $d-g$ small, which is exactly the parameter that makes the
off-target conditions in \eqref{eq:W2} inexpensive.

Fix $C>\theta$. Write $\nu=\log N$, $\lambda=\theta/(2(C-\theta))$. Choose constants $K_0$
sufficiently large depending on $C,\theta$, then $B_0$ sufficiently large depending also on $K_0$.
Only after these choices do we take $N$ sufficiently large. We will
track which error constants are independent of the later choices. Set
\[
 r=2\left\lceil\frac{\nu}{2(\lambda\log \nu+B_0)}\right\rceil,\qquad
 l=\left\lceil\frac r{\log \nu}\right\rceil,\qquad
 b=2^{\nu/r},\qquad
 K_0 b r/\sqrt l\le P\le 2K_0 b r/\sqrt l.
\]
The choice of $P$ is possible by Bertrand's postulate or binary rounding. Here
$b=(1+o(1))2^{B_0}\nu^\lambda$. For a uniform grid point the weight has mean $\mu=l(P-1)/2$ and
standard deviation $\sigma=\sqrt{l(P^2-1)/12}=\Theta(K_0 b r)$.

\sect{The matching}
Use one tag. A constant fraction of the grid has $\mu-|x|\in[\sigma/2,\sigma]$ by the central limit
theorem for bounded independent summands after division by $P$. To justify this use with varying
$P$, a single
centered coordinate divided by its standard deviation is uniformly bounded.
Its characteristic function at $t/\sqrt l$ is
$1-t^2/(2l)+O_t(l^{-3/2})$. Taking the $l$th power gives the standard
normal limit. Convergence of distribution functions is uniform by
monotonicity and continuity of the limit, using a finite grid of quantiles.
Partition $[\sigma/2,\sigma]$ into $\lceil\sigma/r\rceil$ equal
intervals, assigning boundary points only once. Their width is at
most $r/2$ and their number is $\Theta(K_0 b)$. Some interval
therefore contains the deficits of an $\Omega_C(1/b)$ fraction of
the grid. Use those points as inputs and reflect their ranks about
$\mu$ to obtain the output ranks. If $g$ is the least difference
between an output and an input rank, all differences lie in $[g,g+r]$
and $g=\Theta(K_0 b r)$.

A product of finite chains has a partition into saturated chains with endpoint weights summing to
$2\mu$. To see this inductively, multiply each previous chain by one more chain. In the resulting
rectangle take the bottom row followed by the right column, then repeat on the remaining rectangle
whose extreme rank sum is unchanged. Pair each input with the opposite rank on its chain. This
matches all inputs, so the matching construction gives $\rho=O_C(b)$.

\sect{Checking the dimensions}
Uniformly for $g\le d\le g+r$, with $s=r-l$, we have
\[
 D_s(d)\ge(c_0 d/s)^{s-1}
\]
for an absolute $c_0>0$. For the first $s-1$ parts keep the running sum within $d/(4s)$ of its
proportional value. Each step gives at least $c_0d/s$ integer choices, and the last part is then
valid since $P/(d/s)\to\infty$. The lower bound on $d/s$ is an absolute
constant times $K_0 b$. Taking logarithms loses $O(l\log b+\log b)=O_C(r)$
from replacing $r-l-1$ by $r$ in the main term. Hence $\log D_s(d)\ge \nu+r\log K_0-O_C(r)$. Meanwhile
$\log(B_{d,g}\binom rl)=O_C(r)$ using $d-g\le r$ and $l\log(e(1+d/l))=O_C(r)$. For fixed $K_0,B_0$ we have
$\log(K_0b)/\log\nu\to\lambda$. Thus the constants multiplying $r$
in these two error bounds can be chosen independently of $K_0,B_0$,
allowing the threshold for $N$ to depend on both. Choose $K_0$ so
that the term $r\log K_0$ dominates both errors, proving~\eqref{eq:W2}.

Finally $r/\sqrt l=\Theta_C(\sqrt\nu)$ gives
$\log P=\nu/r+\frac12\log\nu+O_{C,K_0}(1)$. Since $M=P^{\theta r+2l}$
and $\log\log|K|=O_C(\log\nu)$, we get
\[
 \log L\le\log(M\log|K|)
 \le\theta\nu+\tfrac12\theta r\log\nu+O_{C,K_0}(r).
\]
To see why the length cap is literal, use $r=\nu/(\lambda\log\nu+B_0)+O(1)$.
The difference between $C\nu$ and the first two terms on the right is
$(C-\theta)B_0r+O_C(\log\nu)$ for large $\nu$. The error constant
in the display can be chosen independently of $B_0$, since
$l\log P=O_C(r)$ eventually. Choosing $B_0$ last gives $L\le N^C$,
even with room for any prescribed fixed multiplier. In particular
one may reserve one bit for rounding $L$ up to an integral storage
length. The choice of the even $r$ changes $\nu/r$ by
$O_C((\log\nu)^2/\nu)=o(1)$, and rounding $l$ up costs only
$O_C(\log\nu)$ in $\log M$. The exponent
$\lambda$ in the ratio equals $1/(4C-2)$ or $1/(2C-2)$.
\subsection{Ratio three from eight weight cutoffs}\label{sec:cutoffs}
For ratio three we must match at least a third of the grid. A narrow band
can no longer serve this purpose. We give different copies of the grid
different minimum distances from the mean. When a pair of copies has a
large minimum separation $g$, condition \eqref{eq:W2} allows correspondingly
larger increments $d$. The useful parameter is the upper bound $t$ on
$d/g$. The choice below keeps $t$ small enough to improve the length
while leaving a strict margin above one third in the matching.

Set $t=69/25$ and $\nu=\log N$. For sufficiently large $N$ choose
\[
 r=2\left\lceil\frac{(1+1/\sqrt{\log\nu})\nu}
                         {2\log(t/(t-1))}\right\rceil,\qquad
 l=\lceil r/\log r\rceil .
\]
We verify the slack in this choice of $r$ below. Take $P$ a prime or
a power of two between $\sqrt r(\log r)^2$ and twice that value. Use the
following cutoff values and numbers of copies, with $J=99999$.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}\toprule
$a$&.225&.295&.365&.435&.505&.575&.645&.715\\
copies&42468&9018&8322&7559&6748&5909&5062&14913\\ \bottomrule
\end{tabular}
\end{center}
As in Section~\ref{sec:single}, put $\mu=l(P-1)/2$ and
$\sigma^2=l(P^2-1)/12$. For inputs of tag $a$ let $z=(\mu-|x|)/\sigma$ and require $z\ge a$.
For outputs of tag $b$ use $z'=(|y|-\mu)/\sigma\ge b$. Match comparable grid points whenever $z+z'\le t(a+b)$. Take $g=\lceil(a+b)\sigma\rceil$ and all
degrees from $g$ to $\lfloor t(a+b)\sigma\rfloor$.

\sect{Why more than one third can be matched}
First disregard coordinatewise comparability. Replace each weight
level in a copy by as many vertices as there are points of that weight.
We later lift the resulting matching to one in the grid.
At the level of tags and ranks, the compatibility condition is $(z-ta)+(z'-tb)\le0$. Both sides have
identical distributions by reflection. The minimum vertex cover size, divided by $JP^l$, is bounded
below in the limit by $\inf_{v\ge0}(F(v)+F(-v))$, where
\[
 F(v)=\sum_a\frac{J_a}{J}\big[\Phi(ta+v)-\Phi(a)\big]_+ .
\]
Here $\Phi$ is the standard normal CDF and $J_a$ the multiplicity. Indeed the smallest uncovered
left value forces all compatible right values into the cover, and all smaller left values are
covered. The case of an entirely covered side follows by taking a limit.
The uniform normal approximation from Section~\ref{sec:single} applies
again. In particular, the largest atom tends to zero, so strict and
weak inequalities give the same limit. If the first uncovered
left value is $w$, these estimates bound the cover fraction below by
$F(w)+F(-w)-o(1)$ uniformly in $w$. Symmetry of this sum allows us
to take $v=|w|$.

The sum is concave between breakpoints $v=(t-1)a$ since each active normal CDF argument is positive,
and increasing after the last. At zero its value exceeds $.3631$. At all eight breakpoints it
exceeds $.33337>1/3$. These checks use only rational operations. In the sum replace $\Phi(u)-1/2$ by
$(2\pi)^{-1/2}\sum_{j=0}^m(-1)^j u^{2j+1}/(2^j j!(2j+1))$, using $m=35$ for positive terms and $36$
for subtracted terms by Taylor's remainder for $e^{-x}$. Multiply the resulting positive sum by
$.39894228$ as a lower estimate for the common factor. For example
$\pi=16\arctan(1/5)-4\arctan(1/239)$ by the addition formula. The
alternating series ending at powers 25 and 7, respectively, certify this
lower estimate. The resulting lower bounds rounded down to nine decimals
are
{\small
\[
\begin{array}{c|rrrr}
v&0&.396&.5192&.6424\\ \hline
 &.363170546&.333372639&.333372887&.333373152\\
\end{array}
\qquad
\begin{array}{c|rrr}
v&.7656&.8888&1.012\\ \hline
 &.333373244&.333373374&.333373505
\end{array}
\]}
and $.333373455,.333373425$ at $1.1352,1.2584$, respectively.

The rank matching lifts to comparable points. We use the normalized
matching property of the grid due to Anderson and Harper
(see~\cite[Section~2.2, Lemma~2.5 and the ensuing equivalences]{FRT26}).
We need its coupling formulation. Uniform measures on successive grid ranks
admit a coordinatewise increasing coupling. Here is a short proof
for our grid. Induct on the number of factors. The counts $c_i$ for the old
grid are log-concave by convolution of interval indicators (their Toeplitz matrices have nonnegative
order-two minors, preserved by Cauchy--Binet). At total rank $j$, the old rank has weights $c_i$ on
$[j-P+1,j]$. Increasing $j$ shifts this distribution right, by at most one in quantile order since
$c_{i+1}/c_i$ decreases. Indeed for the upper comparison subtract one
from the new rank. The weights are then $c_{i+1}$ on the old interval,
so their ratio to the old weights decreases, with any new endpoint
mass on the left. This puts the shifted law stochastically below the old
law. The lower comparison just removes mass on the left and adds it on
the right. Couple by quantiles. If the old rank stays fixed, increase
the last digit by one. If the old rank increases by one, keep the last
digit fixed and use induction on the other digits. Composition gives
a coupling of the uniform measures on any two ordered ranks.

For each matched pair of rank vertices distribute one unit of mass
according to this coupling, using the indicated copies of the grid.
A tagged rank with $n_0$ points occurring in $m_0$ matched pairs
contributes exactly $m_0/n_0\le1$ incident mass at each of its points.
Thus all point capacities hold and all edges used are comparable.
The resulting fractional matching has the size of the rank matching.

For completeness, the same alternating-path argument gives the
matching bound from the vertex cover on ranks and gives integrality
on points. In a maximum matching start alternating paths from
unmatched left vertices. No unmatched right vertex is reached. The unreached
left vertices together with the reached right vertices form a cover of
size equal to the matching, one per matched edge. This also bounds every
fractional matching and proves the assertion after lifting.

\sect{Length}
Here $d=\Theta(r(\log r)^{3/2})$. Put $s=r-l$. Among all $\binom{d+s-1}{s-1}$ weak compositions,
those with an entry at least $P$ have relative size at most
$s\binom{d-P+s-1}{s-1}/\binom{d+s-1}{s-1}
\le r\exp(-P(s-1)/(d+r))=o(1)$.
Since $d/r$ tends to infinity,
\[
 \log D_s(d)=r\log(e d/r)+o(r),\qquad
 \log\binom{r+d-g}{r}\le r\log(e(1-1/t)d/r)+o(r).
\]
Indeed the first formula follows from Stirling's formula with error
$O(r^2/d+\log d+l\log(1+d/r))=o(r)$, and the second follows by
replacing $d-g$ by $(1-1/t)d$ and rounding up. Including the other
two binomials costs $O(l\log(1+d/l))$ bits. Uniformly over the fixed
set of tag pairs and all permitted degrees we therefore have
\[
 \log\frac{D_{r-l}(d)}{B_{d,g}\binom rl}
 \ge r\log\frac{t}{t-1}
       -O\!\left(\frac{r\log\log r}{\log r}\right).
\]
The first term is at least $\nu+\nu/\sqrt{\log\nu}$ and the error
is $o(\nu/\sqrt{\log\nu})$. This proves the strict inequality
in~\eqref{eq:W2}. Now $\log P=(1/2+o(1))\log\log N$ and the matching construction gives
$\log L\le(\theta/(2\log(69/44))+o(1))\log N\log\log N$.
In fact for some fixed $\delta>0$ the integer matching has
$m\ge(1/3+\delta)JP^l$ for all sufficiently large $N$. Hence
$\rho<3$. The additional $\log J+2l\log P+\log\log|K|$ in
$\log L$ beyond $\theta r\log P$ is $o(\nu\log\nu)$.
The eight cutoffs certify this bound. We do not assert that they
minimize the length exponent.
This completes the proof of Theorem~\ref{th:poly}.

\section{Towards the optimal information ratio}\label{sec:ratio}

In the first version of Lemma~\ref{lem:extract}, Bob reserves $h$
coordinates of~\eqref{eq:messages} for a masked copy of the secret. We now allow both messages to involve all
signal and mask coordinates. We ask which combinations of the two
messages eliminate the masks. This makes it possible to work directly
with the dimensions of two spaces of linear forms.

There are two parts to each construction. First we design two arrangements
of the forms, one for each value of the requested bit. Then we have to
produce the appropriate arrangement using only the local inputs.
The first part determines the information ratio. The second accounts
for most of the secret length. We start with affine interpolation, where
adding a scalar to a variable will suffice. Subsequently we will need to
multiply by a matrix chosen from a list. The last construction in this
section uses a longer secret to allow a small saving in the ratio.

\subsection{Counting the equations seen by the referee}\label{sec:visibility}

A referee who sees $r+s_1$ and $r+s_2$ for a uniform mask $r$ learns
one equation, $s_1-s_2$. What matters is the difference between the
number of independent forms and the number of independent masks in
these forms. Here is the general version of this observation.
For a fixed input, write a stacked transcript as $A R+B z$, where $z$ is a
vector of signal symbols which will encode the secret. Define
\[
 \vis(A,B)=\rk[A\ B]-\rk A.
\]
Eliminate the mask columns by taking a basis $H$ of the left kernel of $A$
as rows. The resulting observation is $HBz$ of rank $\vis(A,B)$.
Conditioned on $z$ the transcript is uniform on $Bz+\im A$, so these equations
describe \emph{all} information. In particular, with $z=s$ rejection requires
rank zero and reconstruction requires rank $\ell$, even for an arbitrary
decoder.

\paragraph{The cost of changing a list.}
Let $U$ be the row space of $[A\ B]$ and let $S$ be the space of
forms involving only the signals. Then $\vis(A,B)=\dim(U\cap S)$.
If two stacked matrices differ by a matrix of rank at most $e$, the
same linear combinations of their rows agree on a space of coefficients
of codimension at most $e$. The common rows obtained in this way span
a subspace of codimension at most $e$ in each row space. Intersecting
with $S$ shows that the visible ranks differ by at most $e$.
In particular, an invertible recombination of the rows or an invertible
map of forms preserving $S$ leaves visibility unchanged. Visible ranks
add over disjoint blocks before the signals are encoded. After encoding,
the signals in different blocks may be correlated. It is important to
perform the rank calculation first.

\begin{lemma}[Common encoding]\label{lem:outer}
Fix the local lists on a common signal space of dimension $b$.
Suppose the visible rank is at most $p$ on zeros and at least $q$ on
ones, for integers $0\le p<q$. There is a single public encoding over
a finite extension, for all input tuples, with $q-p$ secret symbols
and $p$ additional random symbols, keeping all message dimensions.
\end{lemma}
\begin{proof}
Let $C=[\,C_0\ C_1\,]$ be a $b\times q$ matrix with $p$ columns
in $C_0$. Set $z=C_0t+C_1s$ for a pad $t$ of length $p$ and a
secret $s$ of length $q-p$. For each input tuple form $D=HB$ as
above, so $\ker H=\im A$. On a zero with $d=\rk D\le p$, require
one $d$-minor of $DC_0$ to be nonzero. On a one require a nonzero
$q$-minor of $DC$. Such minors exist as polynomials in the entries
of $C$, by lifting independent image vectors separately at each
tuple. Use the empty minor $1$ when $d=0$. The product of the chosen
minors over $U$ tuples is nonzero of degree at most $Uq$. By
Section~\ref{par:field} we can fix one $C$ over an extension of bit
size $O(w+\log(2+Uq))$.

On a zero $\im DC_0=\im D$. Since $\ker H=\im A$, this gives
\[
 \im BC_1\subseteq\im A+\im BC_0,\qquad
 \im[\,A\ BC_0\ BC_1\,]=\im[\,A\ BC_0\,].
\]
The old masks and the pad are independent uniform vectors over the
final field. Thus the joint transcript is uniform on the same space
for every secret. On a one, applying $H$ eliminates the old masks
and gives $DC\binom ts$. A left inverse of $DC$ recovers both $t$
and $s$ for every tape. This includes $p=0$.
\end{proof}

The thresholds have a parallel in universal secure network coding.
For $q\le b$, take block length $b$, $p$ observations, $b-q$ rank
erasures and no errors in Silva and Kschischang~\cite[Theorem~11]{SK11}.
Nested maximum-rank-distance codes protect $q-p$ packets against
all such base-field transfers at extension degree at least $b$.
Our tests form a finite list, which is why the logarithmic dependence
on their number in Lemma~\ref{lem:outer} suffices.
\paragraph{Our convention for lists.}
We often write the linear forms making up each message as \emph{columns},
so a list $C$ denotes the message
$C^{\mathsf T}\left(\begin{smallmatrix}R\\z\end{smallmatrix}\right)$.
Taking a basis of an indicated parameter space specifies one column per
basis element. Right multiplication by an invertible matrix merely
recombines a message. A simultaneous invertible change on the coefficient
rows preserving the pure signal subspace preserves visibility. We make
such changes only to analyze the protocol. The referee, knowing both
inputs, may always decode by elimination as in Lemma~\ref{lem:outer}. Thus a
rank loss is charged once for the joint list, even when a perturbation
changes both the mask and the signal coefficients.

\subsection{Selecting an entry by a change of basis}\label{sec:reg}

We will use a table of matrices supplied by Alice and an invertible
linear map supplied by Bob. The map depends on $i$ and on a public
scalar $\sigma$. When the referee compares the messages in the same
basis, the effect is to add $\sigma$ times the $i$th table entry,
up to a controlled loss of rank. We call the extra coordinate indexing
the copies of the matrix an \emph{address}. No address is transmitted.

The construction uses the line argument of Section~\ref{sec:pack}
in a different way. There the selected term was the only one to survive
at low degree. Here we make the selected term the only one of high
degree. We can then change it while keeping all low-degree terms fixed
on a large part of the space.

\begin{lemma}[Additive change]\label{lem:add}
Fix $0<\delta<1$. Given a table $v=(v_1,\ldots,v_M)$ of $a\times b$
matrices over a binary extension and a nonzero public scalar $\gamma$,
there is a block diagonal operator $\gamma H(v)$ with $V$ blocks of
size $a\times b$. For each $i$ and scalar $\sigma$ there is an invertible
address change $U$, independent of the table, such that
\[
 \rk\big((I_a\otimes U)\gamma H(v)(I_b\otimes U^{-1})
             -\gamma H(v)-\sigma v_i\otimes I_V\big)\le\delta bV,
 \qquad \log V=O_\delta(\log M\log\log M).
\]
Here and below we work in a common finite extension containing the grid
used in the proof. The table operator is independent of $i,\sigma$.
\end{lemma}
\begin{proof}
Pad to $M\ge4$. Put $s=\lceil2\log M\rceil$, $t=Cs$, $D=Bt$,
where $C,B\ge4/\delta$ are integers. Here $D$ denotes a degree bound.
Choose $M$ words of length $t$ on $6C$ letters with pairwise agreement
at most $s$. A random pair violates the bound with probability at most
$\binom{t}{s+1}(6C)^{-s-1}<2^{-s-1}$, so the union bound suffices.
Write $e_l$ for the zero-one array with a one at the letter of word $l$
in each row, and let
\[
          g_l(z)=\prod_{r=1}^t z_{r,l(r)} .
\]
Take a binary field $H$ with $D<|H|\le2(D+1)$. An address consists of
$z\in H^{t\times6C}$ and $\tau$ in a fixed set of $D+1$ distinct
elements of $H$. The corresponding block of $H(v)$ is $\sum_l g_l(z)v_l$.
Thus $V=|H|^{6Ct}(D+1)$ has the claimed size.

For index $i$, group the addresses by $z^0=z-\tau e_i$. In each group
identify the $D+1$ coordinates with polynomials of degree at most $D$
evaluated at $T=\tau$. Now $Y=g_i(z^0+Te_i)$ is monic of degree $t$,
whereas $g_l(z^0+Te_i)$ has degree at most $s$ for $l\ne i$.
Consequently multiplication by the table is multiplication by
$Yv_i+E(T)$ at the evaluation points, where $\deg E\le s$.

Use the basis
\[
           T^\nu Y^j,\qquad 0\le\nu<t,\quad \nu+tj\le D.
\]
The leading degrees run through $0,\ldots,D$ once each. Let $U$ replace
$Y$ by $Y+\sigma/\gamma$ in this basis. This is an invertible triangular
map. It acts on the displayed representation of polynomials, so we must
check when it commutes with multiplication by $E(T)$. Keep the basis
vectors with $\nu<t-s$ and $\nu+tj\le D-t-s$. The inverse change preserves
their span. Multiplication by $E$ now keeps the exponent of $T$ below
$t$, and the product with the whole table stays within degree $D$.
No reduction using the polynomial relation defining $Y$ occurs in
these products. Thus the change leaves $E$ fixed and replaces
$\gamma Y v_i$ by $\gamma Y v_i+\sigma v_i$ on this subspace.
The fraction omitted is at most $s/t+(t+s)/(D+1)\le\delta$.
Indeed the number of allowed $j$'s decreases with $\nu$ and there is
one basis vector per degree. This proves the rank estimate. For a
rectangular block the exceptional space occurs in each of the $b$
domain copies, which accounts for the factor $b$.
\end{proof}

\paragraph{How the change is used.}
Suppose Alice uses the columns of a table operator and Bob uses a
fixed list of forms on the same coordinate space. Bob applies $U^{-1}$
to the address part of his coefficients. For analysis, apply $U$ to
the address rows of both lists and $U^{-1}$ to Alice's generators on
the right. Bob's original list is restored and Alice's operator is
conjugated. The address change never mixes masks with signals. By
Section~\ref{sec:visibility}, the sum of the rank errors bounds the
loss of visible equations. Lemma~\ref{lem:outer} will absorb this loss.

\subsection{Two orientations of affine interpolation}\label{sec:affine}
A matrix used at every evaluation point preserves any linear relation
among the evaluations. An affine matrix can shift the degree by one.
We make this one-degree difference determine whether cancellation of
the masks also cancels the secret. The two messages have unequal lengths,
so we need a way to interchange the lengths without interchanging the inputs.

\begin{theorem}\label{th:affine}
Put $\rho_{\rm aff}=\min_{0<x<1}\tfrac12(1/x+1/(1-x^2))=1.6143524755\ldots$.
For every fixed $\eps>0$ every predicate on $[n]^2$ and $\INDEX_N$ admit
binary multilinear CDS with $\rho\le\rho_{\rm aff}+\eps$ and
$L=N^{O_\eps(\log\log N)}$.
\end{theorem}
We first specify the two lists and prove what their joint span reveals.
We then construct the affine matrix they require. The first orientation
uses Lemma~\ref{lem:add}. To reverse the orientation we will differentiate
in the polynomial basis of that lemma.

In this construction $\K$ is a sufficiently large binary extension. Fix integers $\kappa \ge2$ and
$s\ge1$. Write $\PP_j$ for the polynomials in
$s$ variables of total degree at most $j$, and put
\[
 D_j=\binom{s+j}{j},\qquad b=D_{\kappa-2},\quad d=D_{\kappa-1},
       \quad h=D_\kappa,\quad m=h-b .
\]
Fix points $p_1,\ldots,p_h\in\K^s$ on which evaluation is bijective
from $\PP_\kappa $ to $\K^h$. They exist over a sufficiently large field
since the evaluations span the dual, by the polynomial root bound.
Write $W_j=\ev(\PP_j)$ for these evaluations. Define
\[
  \mask=W_{\kappa-2}^{\perp},\qquad \HH=W_{\kappa-1}^{\perp}\subseteq\mask,
                 \qquad\dim\mask=m .
\]
A superscript on a subspace denotes a direct sum over the indicated
number of coordinates, written in cell order.

\subhead{A fixed affine matrix}
The space of $d$ polynomials of degree at most $\kappa-2$ and the space
of $b$ polynomials of degree at most $\kappa-1$ have the same dimension
$bd$. We want an affine matrix whose transpose identifies them.
Below we construct a $d\times b$ matrix $A(Y)=A_0+\sum_{a=1}^sY_a A_a$ with
\[
  A(Y)\tr:\PP_{\kappa-2}^d\longrightarrow\PP_{\kappa-1}^b
                  \quad\text{bijective}.                    \tag{B1}\label{eq:B1}
\]
The same map from $\PP_{\kappa-1}^d$ to $\PP_\kappa^b$ is surjective. Each
monomial of degree $\kappa $ is a variable times a monomial of degree $\kappa-1$,
so multiply its earlier preimage by that variable. Translating $Y$ by
any constant tuple preserves \eqref{eq:B1} since translation preserves the spaces. More precisely,
conjugating multiplication by $A(Y)\tr$ with the input and output
translations gives multiplication by $A(Y+c)\tr$.

Put $P=\diag_j(A(p_j)-A_0)$. For $f\in\HH^b$, if $Pf\in\HH^d$, then
also $\diag_j(A(p_j))f\in\HH^d$. The higher-degree surjectivity gives
$\diag_j(A(p_j))\tr W_{\kappa-1}^d=W_\kappa^b=(\K^h)^b$, so $f=0$ by
orthogonality. Thus the following linear map is well defined.
\[
   \rec(Pf+y)=f\qquad(f\in\HH^b,\ y\in\HH^d).
\]
Extend it by zero on a chosen complement, with range in $\HH^b$.

\subhead{Dimensions with a common extra factor}
Let $V$ be a finite-dimensional coordinate space, $v=\dim V$. The masks
have $hdv$ entries and the signals have $hbv$ entries. We tensor the
spaces and maps above with $V$ or $I_V$, leaving that factor implicit
when clear. We will use two lists of columns, of lengths
\[
     \Tot=hbv\qquad\text{and}\qquad mdv,
              \quad\text{with target visible dimension }mbv .
\]
One orientation assigns the $hbv$ symbols to Alice. The other assigns
them to Bob, still on the same input domains.

\subsubsection{An ideal calculation for both orientations}
For a bit $c=1-D_i$ and endomorphisms $J_1,\ldots,J_s$ of $V$ that
are upper triangular in one common basis, set
\[
   X_j=A_0\otimes I_V+\sum_{a=1}^s A_a\otimes
            (J_a+c\,p_{j,a}I_V),\qquad X=\diag_j X_j .
\]
Write $X=J+cP$ with the tensor factor $I_V$ on $P$ understood.
The part $J$ acts by the same matrix at every cell. Consider the lists
of coefficient columns obtained by taking bases of the indicated domains.
\[
 \begin{aligned}
 \cell(X)&:\quad (Xf,f) && f\in(\K^h)^b\otimes V,\\
 \co&:\quad (u,\rec u) && u\in\mask^d\otimes V .
 \end{aligned}                                              \tag{B2}\label{eq:B2}
\]
These lists describe an intermediate calculation. Below we give
the actual local messages. The individual senders never need $D_i$.

\subhead{Rejection gives no visible signal}
Suppose $c=1$. A combination canceling the masks has $u=Xf$, using
characteristic two. We claim
\[
      X\tr(W_{\kappa-2}^d\otimes V)=W_{\kappa-1}^b\otimes V .           \tag{B3}\label{eq:B3}
\]
Here we identify the dual of the coordinate factor with its coordinate
space. Each entry raises polynomial degree by at most one. In a common
triangular basis for the transposes $J_a\tr$, the map in \eqref{eq:B3} is block
triangular with diagonal maps given by \eqref{eq:B1} translated by the tuples of
diagonal entries. Every such diagonal block is bijective. This proves
\eqref{eq:B3} without requiring the $J_a$ to commute.

Since $Xf=u\in\mask^d\otimes V$, \eqref{eq:B3} forces $f\in\HH^b\otimes V$.
Consequently $Jf\in\HH^d\otimes V$, and $\rec Xf=f$ by the definition
of $\rec$. The signal coefficient $f+\rec Xf$ vanishes.

\subhead{Acceptance gives many independent equations}
If $c=0$, take any $f\in\mask^b\otimes V$. Then $u=Jf$ belongs
to $\mask^d\otimes V$. The resulting signal coefficient is
$(I+\rec J)f$. Since $\rec$ takes values in $\HH^b\otimes V$ and
annihilates $\HH^d\otimes V$, one has $(\rec J)^2=0$.
Thus $I+\rec J$ is invertible, and these coefficients span $mbv$ dimensions.

\result{\lead{Consequence.}If the two actual lists, after the allowable
changes of Section~\ref{sec:reg}, differ from \eqref{eq:B2} by rank at most $\eta\Tot$ in total,
then $\vis\le\eta\Tot$ on rejection and $\vis\ge mbv-\eta\Tot$ on
acceptance.}

\subsubsection{A bijection over binary extension fields}
The map in \eqref{eq:B1} must increase the polynomial degree by one while
decreasing the number of components. Indexing the components by
monomials lets us move a single unit of degree from the component
index to the polynomial. We weight the possible moves to prevent
cancellation in characteristic two.
Homogenize polynomials of degree at most $j$ to degree $j$ using a variable
$Y_0$. Write $\ind_j$ for the multi-indices of length $s+1$ and weight $j$.
Choose $\theta\in\K^\times$ of order greater than $2(\kappa-1)$.
For $\alpha\in\ind_{\kappa-1}$ define a $b\times d$ matrix $L$ by its columns
\[
  L(Y_0,Y)\mathbf e_\alpha
   =\sum_{i:\alpha_i>0}\theta^{2\sum_{p<i}\alpha_p}
                   Y_i\,\mathbf e_{\alpha-e_i},                \tag{B4}\label{eq:B4}
\]
where $e_i$ is a unit multi-index, $\mathbf e_\alpha$ a basis vector,
and $0\le i\le s$. Set $A(Y)\tr=L(1,Y)$. It suffices to show injectivity
on homogeneous inputs of degree $\kappa-2$, as both dimensions are $bd$.

\subhead{Reduction to a finite box of exponents}
On $\mathbf e_\alpha (Y_0,Y)^\beta$, each term preserves
$\gamma=\alpha+\beta$. Fix this $\gamma$ and put $G=|\gamma|=2\kappa-3$.
Use a basis $f_\alpha$ for all $0\le\alpha\le\gamma$ coordinatewise,
with level $|\alpha|$. The lowering operator $U$ acts by the rule in \eqref{eq:B4}
without the factor $Y_i$. On level $\kappa-1$ it is the required block,
with $\beta=\gamma-\alpha$. Complementing $\alpha$ in the box
exchanges levels $\kappa-1$ and $\kappa-2$, so the block is square.
Different boxes involve disjoint basis elements at both ends.

Put $z_i=2\alpha_i-\gamma_i$, $p_i=\sum_{j<i}z_j$,
$q_i=\sum_{j>i}z_j$ and $\eta_i=\theta^{\sum_{j<i}\gamma_j}$.
The lowering weight is $\eta_i\theta^{p_i}$. Define a raising operator by
\[
 \begin{aligned}
   g_i(l)&=\sum_{a=0}^{l-1}(\theta^{2a-\gamma_i}-\theta^{\gamma_i-2a}),\\
   V f_\alpha&=\sum_{i:\alpha_i<\gamma_i}
        \eta_i^{-1}\theta^{-q_i}g_i(\alpha_i+1)f_{\alpha+e_i}.
 \end{aligned}
\]
Then $g_i(0)=g_i(\gamma_i+1)=0$. On level $l$,
\[
     UV-VU=(\theta^{2l-G}-\theta^{G-2l})I.        \tag{B5}\label{eq:B5}
\]
For different coordinates, raising $j$ and lowering $i$ introduce the
same extra factor $\theta^2$ in either order if $j<i$, and $1$ otherwise.
The mixed terms cancel. The diagonal coefficient telescopes to
\[
  \sum_i\theta^{p_i-q_i}(g_i(\alpha_i+1)-g_i(\alpha_i))
  =\sum_i\theta^{p_i-q_i}(\theta^{z_i}-\theta^{-z_i})
  =\theta^{\sum_i z_i}-\theta^{-\sum_i z_i}.
\]

\subhead{Why the kernel is zero}
If $Uf=0$ on level $\kappa-1$, commuting $U$ past $V^l$ using \eqref{eq:B5} gives
\[
 UV^l f=\left(\sum_{a=0}^{l-1}(\theta^{1+2a}-\theta^{-1-2a})\right)V^{l-1}f
       =\frac{(\theta^l-\theta^{-l})^2}{\theta-\theta^{-1}} V^{l-1}f.
\]
For $1\le l\le \kappa-1$ the multiplier is nonzero by the order of $\theta$.
Since $V^{\kappa-1}f$ would have level $2\kappa-2>G$, it is zero.
Descending induction gives $f=0$, proving \eqref{eq:B1}.

\subsubsection{The first orientation}
Use one scalar additive register of Lemma~\ref{lem:add} for each variable
$a\in[s]$, with $M=N$ and $\gamma=1$. Denote its diagonal operator by
$F_a=\sum_l(1-D_l)g_l(z_a)$. In the polynomial basis for index $i$ this
is multiplication on the retained vectors by
$cY_a+E_a(T_a)$ with $Y_a=g_i(z_a)$ and $\deg E_a$ at most the agreement
bound. Write $V_0$ for the product of the registers. With $V=V_0$, Alice
uses $\cell(A_0+\sum A_a\otimes F_a)$ with the same matrix in every cell
(identity factors understood). Bob uses $\co$ with the inverse of the
address change of shifts $p_{j,a}$ applied in cell $j$ to both masks and
signals. Applying the change to both lists and undoing it on Alice's
generators gives \eqref{eq:B2} with $J_a=F_a$ up to rank at most the sum of the
register error fractions times $\Tot$. The $F_a$ are diagonal in the
original basis. Here the variable count $s$ is local to the affine
construction. Each register uses its own agreement parameter as in
Lemma~\ref{lem:add}.

\subsubsection{A binary auxiliary space}
How can Bob now provide the cell list, even though he knows only $i$?
In his basis, differentiating the multiplier $cY_a+E_a(T_a)$ with
respect to $Y_a$ extracts $c$. The product rule will let Alice
implement a shift of Bob's derivative by conjugation. For this to work
linearly in characteristic two we use several commuting square-zero
factors.
In the second orientation, a derivative will produce the selected bit
times an operator $Z$. We need this operator to be invertible up to a
small rank loss. A single square-zero operator loses at least half the
rank. A sum with matrix coefficients can lose an arbitrarily small fraction.

\subhead{Two subset coordinates}
Fix an even integer $g\ge2$. Let $\Aux$ be the tensor product of two
spaces with bases indexed by subsets of $[g]$, so $\dim\Aux=4^g$.
On the first factor let $Z_l$ adjoin $l$ to the basis subset $S$ if it
is absent and give zero otherwise. Thus $Z_l^2=0$ and the $Z_l$ commute.
On the second factor let
\[
      \Gamma_l\mathbf e_B=w_{l,B}\mathbf e_{B\triangle\{l\}},
         \qquad
       Z=\sum_{l=1}^g Z_l\otimes \Gamma_l .           \tag{B6}\label{eq:B6}
\]
The weights $w_{l,B}$ will be fixed field elements. When tensor factors
are implicit, $\Gamma_l$ commutes with each $Z_u$, but the $\Gamma_l$ need not
commute with each other.

\subhead{Computing the rank}
Each nonzero term maps $(S,B)$ to $(S\cup\{l\},B\triangle\{l\})$,
preserving $J=S\triangle B$. At fixed $J$ the basis is indexed by $S$
alone, with $B=J\triangle S$. The map from level $a$ to level $a+1$
uses the edges from $a$-subsets to their immediate supersets.
Every edge in this fixed component has its own indeterminate $w_{l,B}$.

There is a matching covering the smaller level. For $a<g/2$ every
left vertex has degree $g-a$ and every right vertex has degree $a+1$.
Counting edges out of any set on the left gives Hall's condition.
For $a\ge g/2$ use the same argument on the right. The matching
contributes a unique monomial to a minor of size
$\min\{\binom ga,\binom g{a+1}\}$. The product of these minors over
all $J,a$ is nonzero, even though weights recur in different components.
Choose weights making the product nonzero in a sufficiently large field.

Summing ranks over levels omits exactly the largest binomial coefficient
in each component. There are $2^g$ components. Consequently
\[
  \frac{\dim\ker Z}{\dim\Aux}=\delta_g=
               2^{-g}\binom{g}{g/2}\ \longrightarrow\ 0.      \tag{B7}\label{eq:B7}
\]
For instance $\delta_{2u}=\prod_{j=1}^{u}(1-1/(2j))\le1/\sqrt{u+1}$
by taking natural logarithms.

\result{Extend the action of $Z$ on a complement of its kernel to an
invertible map $\bar Z$ on $\Aux$. Then $\rk(Z-\bar Z)=\delta_g4^g$.
Only the rank analysis uses $\bar Z$. The senders use $Z$ itself, which
commutes with all first-factor operators $Z_l$.}

\subsubsection{Reversing the two senders}
Use independent additive registers for the $sg$ variables $Y_{a,l}$, $a\in[s]$, $l\in[g]$, and write
$F_{a,l}$ for their respective diagonal operators with $\gamma=1$ and table entries
$(1-D_i)_{i=1}^N$ (one copy of the whole table per register). Write $V_0'$ for the tensor product of
their address spaces and take $V=V_0'\otimes\Aux$. Extend operators by identities on
unused factors. Define $\dd_{a,l}$ by formal differentiation in $Y_{a,l}$
in Bob's basis, independently in each block. Explicitly on one
register it sends $T^\nu Y^j$ to $jT^\nu Y^{j-1}$, with zero for
$j=0$. This differentiates the formal $Y$ in the chosen representation.
It does not differentiate the polynomial $g_i(z^0+Te_i)$ in $T$.
The basis depends on $i$ and the public grid only.

\subhead{The actual messages}
\lead{Bob.}Put $T_a=\sum_{l=1}^g \Gamma_l\dd_{a,l}$. In each cell $j$ send
the forms with the following mask and signal coefficients, for a basis
of $f\in\K^b\otimes V$.
\[
 \left(\left(A_0\otimes Z+\sum_{a=1}^s A_a\otimes T_a\right)f,
                                      (I_b\otimes Z)f\right). \tag{B8}\label{eq:B8}
\]
\lead{Alice.}Send $U^{-1}\co$ on both coordinate types, where $U=\diag_j U_j$ and
\[
    U_j=\prod_{l=1}^g\left(I+Z_l\sum_{a=1}^s p_{j,a}F_{a,l}\right).
                                                                  \tag{B9}\label{eq:B9}
\]
The factors commute and square to the identity. Each $U_j$ commutes
with all $\Gamma_l$ and with $Z$. Alice uses only $D$, and Bob only $i$.

\subhead{What the derivative extracts}
Use the tensor product of the retained basis sets in the $sg$ registers. Choose their individual
error parameter so that the relative codimension $\delta_0$ is at most $\eta/3$. On these vectors
$U_j$ acts by formal multiplication by
\[
    B_j=\prod_l\left(I+Z_l\sum_a p_{j,a}
                            (cY_{a,l}+E_{a,l}(T_{a,l}))\right).
\]
Each term uses each register at most once and adds at most the agreement bound to its $T$-degree and
one to its $Y$-degree. This also holds after differentiating the input. Thus all the
products used in the following rule stay in the prescribed basis
range, including the product with the differentiated input. The
operators $\Gamma_l$ act on the other subset coordinate and commute
with $B_j$.
In the formal polynomial ring,
$\dd_{a,l}B_j=c\,p_{j,a}Z_l B_j$, since $Z_l^2=0$.
The product rule gives $T_aU_j f=U_jT_af+c\,p_{j,a} ZU_j f$ on
the common subspace. Multiply by $U_j=U_j^{-1}$ on the left to obtain
\[
    U_j T_a U_j^{-1}f=(T_a+c\,p_{j,a}Z)f .       \tag{B10}\label{eq:B10}
\]

\subhead{Comparison with the ideal calculation}
Apply $U$ to both lists and substitute $(I_b\otimes U_j^{-1})f$ for
$f$ in \eqref{eq:B8}. This fixes the $Z$ entries and conjugates the $T_a$.
Using \eqref{eq:B10} on the common subspace costs rank at most $\delta_0\Tot$
across all cells, giving the comparison columns
\[
 \left(\left(A(c p_j)\otimes Z+\sum_a A_a\otimes T_a\right) f,
                      (I_b\otimes Z) f\right).
\]
Only now replace $Z$ by $\bar Z$. This costs at most $\delta_g\Tot$,
since the changes in both parts factor through $I_b\otimes(Z-\bar Z)$
in each cell. Reparametrize by $I_b\otimes\bar Z^{-1}$ on the right.
This is \eqref{eq:B2} with $J_a=T_a\bar Z^{-1}$. These operators strictly lower
total $Y$-degree, hence are simultaneously triangular. No commutation
between $\bar Z$ and $U_j$ was used. In particular the repair
is made after conjugation. Neither sender uses the repair in its message.

\subsubsection{Combining the two orientations}
We run both protocols on the same $(D,i)$. Their unequal costs cancel
after equalizing the two address dimensions. One common encoding then
pays for the rank errors of both orientations.
Let $\eta>0$ be a fixed rational with $2\eta<m/h$. Choose $g=2\lceil9/\eta^2\rceil$, so
$\delta_g\le\eta/3$. Fix each register error at most $\eta/(3sg)$ in both orientations.

\subhead{Equalizing the block dimensions}
Let $v_1,v_2$ be the dimensions of the two coordinate spaces $V$ in the two orientations. Take $v$
equal to $v_1v_2$ times a denominator of $\eta$.
Use $v/v_1$ copies of the first orientation and $v/v_2$ copies of the
second. Give them separate masks and formal signals.
Now $\Tot=hbv$ for either collection, and $\eta\Tot$ is integral.
\begin{center}
\renewcommand{\arraystretch}{1.23}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Collection & Alice & Bob & Reject $\vis$ & Accept $\vis$\\
\midrule
First  & $hbv$ & $mdv$ & $\le\eta\Tot$ & $\ge mbv-\eta\Tot$\\
Second & $mdv$ & $hbv$ & $\le\eta\Tot$ & $\ge mbv-\eta\Tot$\\
\bottomrule
\end{tabular}
\end{center}
Lemma~\ref{lem:outer} applies to the combined transcript with
$r_{\rm pad}=2\eta\Tot$ pad symbols and
$L_{\rm dec}=2mbv-2\eta\Tot$ decoded symbols.
We lose $2\eta hbv$ symbols in the recovery guarantee and reserve
another $2\eta hbv$ to hide the visible forms on rejection.
The true secret has $L_{\rm dec}-r_{\rm pad}=2mbv-4\eta hbv$ symbols.
Both senders compute the same encoded signal from the pad and secret.
They use one public matrix of size $2hbv\times L_{\rm dec}$ for all
input pairs. Neither sends the pad separately. The database stays with Alice
throughout. It is the assignment of the two column lists, with the
second implemented using \eqref{eq:B8}--\eqref{eq:B10}, that reverses
the costs.

\subhead{Exact communication}
Define
\[
 u=\frac bd=\frac{\kappa-1}{\kappa+s-1},\qquad
 z=\frac bh=\frac{\kappa (\kappa-1)}{(\kappa+s)(\kappa+s-1)}.
\]
Both senders transmit $hbv+mdv$ field symbols. The ratio is
\[
 \boxed{\displaystyle
  \rho=\frac{hbv+mdv}{2mbv-4\eta hbv}
      =\frac{1+(1-z)/u}{2(1-z-2\eta)} .}                    \tag{B11}\label{eq:B11}
\]

\paragraph{Length and optimization.}
Besides the pads we use $2hdv$ masks, all independent and uniform. Each
orientation uses a fixed number of registers at fixed parameters, so
$\log v=O_{\kappa,s,\eta}(\log N\log\log N)$. The coefficient field for
the evaluation points and minors on the subset spaces is fixed. Extending
for the grid and Lemma~\ref{lem:outer} costs $f=O_{\kappa,s,\eta}(N+\log v)$
bits per symbol. The length is $f(2mbv-4\eta hbv)$.

Fix $0<x<1$ and let $s=\lceil(\kappa-1)(1-x)/x\rceil$. As $\kappa $ tends to
infinity, $u\to x$ and $z\to x^2$. Taking $\eta$ sufficiently small in
\eqref{eq:B11} gives ratios arbitrarily close to
\[
              \frac12\left(\frac1x+\frac1{1-x^2}\right).
\]
The derivative vanishes at $(1-x^2)^2=2x^3$, which has a unique solution
in $(0,1)$ since the two sides are strictly decreasing and increasing,
respectively. The expression diverges at both ends. Its minimum is
$1.6143524755\ldots$ at $x=0.5939047915\ldots$.
For each fixed $\eps>0$ choose finite $\kappa,s,\eta$ first and use those
same choices for all $N$.

This proves Theorem~\ref{th:affine}.

\subsection{Polynomial evaluations and the cubic}\label{sec:block}

We next replace the affine matrix by a univariate polynomial matrix
of higher degree. There will again be two lists. One uses evaluations
of the same polynomial at all nodes. The other is free to use a separate
matrix at each node. We describe first what the lists should look like
\emph{after} the referee aligns the coordinates. In particular, the
labels in this calculation may involve the bit $D_i$. The messages
implementing these lists will use only local inputs.

\paragraph{Dimensions.}
From now on the subscript on $\PP$ denotes a length.
Thus $\poly{m}{d}$ consists of columns of $d$ polynomials in $T$ of
degree less than $m$. In Section~\ref{sec:affine} the subscript was
an inclusive total degree bound. Write $\ev$ for
componentwise evaluation at $\nodes$ distinct nodes $\xi_j$. The number
$\nodes$ is a local parameter, distinct from the database size $N$.
We work in characteristic two.

At each node use $d$ uniform masks and $r$ signal positions, and put
$e=d+r$. Let the polynomial coefficients come from $\poly{\kappa}{e}$.
Suppose the projected mask coefficients range over all evaluations
of $\poly{m}{d}$, where $\kappa<m<\nodes$. To have a bijection
we need $\kappa e=md$. If the local list has $b$ columns at each node,
we shall use $mb$ cancellations on acceptance to recover $\nodes r$
signals. Thus we also want $mb=\nodes r$. Up to a common scale on
$d,e,r,b$ these choices give
\[
        h=m-\kappa,\quad d=\kappa m,\quad e=m^2,\quad
              r=mh,\quad b=\nodes h.
\]
We require $d>b$. The individual ratios for the two lists, assuming
recovery of all signals, are $d/b$ and $\nodes/m$.

\paragraph{Projection onto masks.}
Let $G(T)$ be a $d\times e$ matrix polynomial of degree at most $h$
and write $G_j=G(\xi_j)$. Require a bijection
\[
 \Phi:\poly{\kappa}{e}\longrightarrow\poly{m}{d},\qquad f\longmapsto Gf .
 \tag{G1}\label{eq:G1}
\]
Every $G_j$ is onto, by evaluating constant targets. Complete it to
an invertible $e\times e$ matrix $W_j$ whose mask rows are $G_j$.
For masks $\mu_j$ and signals $z_j$ put
$v_j=W_j^{\mathsf T}\left(\begin{smallmatrix}\mu_j\\z_j\end{smallmatrix}\right)$.
The polynomial list sends
$\sum_j f(\xi_j)^{\mathsf T}v_j$ on a basis of $\poly{\kappa}{e}$.
The local list sends $X_j^{\mathsf T}v_j$ at each node, with a label
$X_j\in K^{e\times b}$.

\paragraph{The two arrangements.}
On a zero, the labels $X_j$ will agree before projection. On a one,
we only ask that their projections $G_jX_j$ agree. In the first case
we want all relations among the projected columns to lift to full
relations. In the second we want many relations that do not lift.
The following interpolation fact uses only the degree bounds and a
surjectivity condition. In particular, it does not assume \eqref{eq:G1}
or the dimension equalities. This will allow us to use it again with
different dimensions in Section~\ref{sec:many}.

\begin{lemma}[Lifting a relation]\label{lem:lift}
Let $0<\kappa<m<\nodes$, let $\deg G\le m-\kappa$ and fix an
$e\times b$ matrix $X$. Suppose
\[
 \Psi_X:\poly{\nodes-m}{d}\longrightarrow\poly{\nodes-\kappa}{b},
 \qquad p\longmapsto(GX)^{\mathsf T}p
                   \quad\text{is onto}. \tag{G2}\label{eq:G2}
\]
If $p_0\in\poly m d$ and $p_0(\xi_j)=G_j X y_j$ for every $j$, then
$y_j=y(\xi_j)$ for some $y\in\poly\kappa b$ and $p_0=GXy$.
\end{lemma}
\begin{proof}
Put $\omega_j=1/\prod_{l\ne j}(\xi_j-\xi_l)$. Length-$a$ evaluations
have as their orthogonal complement the weighted evaluations
$(\omega_j p(\xi_j))_j$ of length $\nodes-a$.
Indeed the dot product vanishes by taking the coefficient of
$T^{\nodes-1}$ in Lagrange interpolation of a product of degree at most
$\nodes-2$. The dimensions add to $\nodes$ in each coordinate.
Pairing $p_0$ with the weighted checks of length $\nodes-m$ gives
\[
            \sum_j\omega_j(\Psi_X p)(\xi_j)^{\mathsf T} y_j=0 .
\]
By \eqref{eq:G2} these are all the checks for length $\kappa$. Hence
$y_j=y(\xi_j)$ as claimed. Now $p_0$ and $GXy$ have degree below $m$
and agree at every node. The degree bound uses
$(m-\kappa)+(\kappa-1)=m-1$ and hence needs no hypotheses on
dimensions beyond those stated.
\end{proof}

\lead{Rejection.}
Take $X_j=X$. A mask cancellation gives $G_j f(\xi_j)=G_j X y_j$.
By Lemma~\ref{lem:lift} and \eqref{eq:G1}, $f=Xy$. This cancels the full
columns. The same reasoning applies coordinate by coordinate with
an extra tensor factor. Also \eqref{eq:G2} implies $\rk(G_jX)=b$ at every
node by evaluating constant targets. Deleting equations preserves
privacy.
\lead{Acceptance.}
Use $G_jX_j=Y$ independent of $j$, with rank $b$. For each
$y\in\poly{m}{b}$ take $f=\Phi^{-1}(Yy)$ and cancel masks using
the local sender's coefficients $y(\xi_j)$. The resulting $mb=\nodes r$ signal
equations are independent exactly when
\[
     Gf=Yy,\quad f(\xi_j)=X_jy(\xi_j)\ \text{for all }j
              \quad\Longrightarrow\quad y=0.                  \tag{G3}\label{eq:G3}
\]
Indeed, the signal combination vanishes if and only if the
full columns cancel, which by invertibility of $W_j$ is precisely the
second equality in \eqref{eq:G3}.

\lead{Omitting equations.}
Suppose we keep only the polynomial columns indexed by a basis of
those $f$ for which the first $R$ components of $Gf$ vanish.
By \eqref{eq:G1} this leaves $m(d-R)$ columns. If the first $R$ rows
of $Y$ vanish, every $f=\Phi^{-1}(Yy)$ used above is still available.
Otherwise the restriction imposes at most $mR$ linear conditions on
$y$, so it costs at most $mR$ independent signal equations. We use
this observation in Section~\ref{sec:strict}.
\paragraph{Choosing the dimensions.}
Surjectivity in \eqref{eq:G2} requires $(\nodes-m)d\ge(\nodes-\kappa)b$.
To equalize the two message lengths take positive integers $v>u$ and put
\[
 d=v^2,\qquad r=u^2,\qquad b=uv,\qquad e=d+r,\qquad
 \nodes=ve,\quad m=ue,\quad\kappa=ud .
\]
The two ratios become $x=v/u$. Substitution gives
\[
     (\nodes-m)d-(\nodes-\kappa)b
               =v^2u^3(x^3-2x^2+2x-2).
\]
Thus the smallest possible limiting value in this dimension calculation
is the unique real zero $\alpha$ of the cubic. Its derivative is
everywhere positive. We next make the cancellation calculation work
close to this value using two changes of basis. Later we will see how
grouping the nodes allows a small saving for finite $N$.

\subsection{Approaching the cubic with two interpolation stages}\label{sec:two}
\begin{theorem}\label{th:two}
For $u\ge8192$ integral, $\INDEX_N$ and every predicate on $[n]^2$ have
binary multilinear CDS with
\[
 \rho\le\alpha+15/u,\qquad
 \log L=O\big(u^7(\log u)^2\log(2N)\log^2(u\log(2N))\big).
\]
In particular $\rho\le\alpha+\eps$ is possible at length
$N^{O_\eps((\log\log N)^2)}$.
\end{theorem}
There are two requirements on the matrices completing $G_j$.
They must give the rank gap just described, and the index holder
must be able to implement their action on a short address space. We
take them block lower triangular, with signals first. The diagonal
blocks are built from shifts, and the lower left block is allowed to
depend on the node. A first change of basis will handle the shifts.
After this change, one more application of the additive lemma will
supply the lower left block. This second step accounts for the extra
factor $\log\log N$ in the exponent.

We first choose the local matrices and verify the ranks. On rejection
we shall use the same argument as in Lemma~\ref{lem:lift}. On acceptance
a long Jordan block will leave only one missing pivot per chain. This
small loss can be included in the common encoding. The case $N=1$ is
immediate by sending $R+D_1s,R$ for one independent uniform bit $R$.
In the rest of the proof take $N\ge2$.

\subsubsection{A mask matrix of order four}
Fix $u\ge8192$ and take $v=\lfloor\alpha u\rfloor+1$. Then $1.54368<\alpha<x=v/u<1.544$. Set
\[
 \begin{array}{llll}
 r=u^2,& d=v^2,& e=d+r,& b=uv,\\
 \nodes =ve,& m=ue,& \kappa=ud,& h=m-\kappa,\\
 q=\nodes -m,& a=b-r,& g_0=d-4a,& t=\kappa-2h,\\
 l=\kappa-q,& w=h-t.&&
 \end{array}
\]
Here $q$ counts excess evaluation nodes. It is unrelated to the field size. We use
\[
 \kappa e=md=\nodes b,\qquad \nodes r=mb,\qquad ma=qr,\qquad dh=\kappa r,\qquad qd\ge(q+h)b. \tag{C1}\label{eq:C1}
\]
The difference between the last two sides is $v^2u^3 (x^3-2x^2+2x-2)$. We also need
\[
 0<t<h,\quad 0<l<w<h<q<m,\quad 0<a<r,\quad
 g_0>0,\quad d-2a\ge r,\quad d\ge r+a. \tag{C2}\label{eq:C2}
\]
For verification, $d/r=x^2$, $a/r=x-1$, $h=u^3$, $q/h=(x-1)(1+x^2)$, $t/h=x^2-2$, $l/h=x^2-q/h$.
Substitution gives \eqref{eq:C2} throughout $1.54368<x<1.544$. Another identity is
\[
                       aw+g_0h=rl, \tag{C3}\label{eq:C3}
\]
since $w=4h-m$ and $dh-ma=\kappa r-qr$.

\sub{The polynomial matrix}
Work over a sufficiently large finite extension $\K$ of $\F_2$. Fix $\nodes$ distinct nodes $\xi_j$.
We keep the notation $\poly f c$ of Section~\ref{sec:block}.
Here we order the $e$ coordinates with the $r$ signals first and
the $d$ masks last. Let $P$ project onto the masks. Order
the masks in four successive groups of width $a$ and one of width $g_0$. Let $J_*$ send the first
three groups to the next by the identity, killing the fourth and fifth. Thus $J_*^4=0$.
\[
 G(T)=[C(T)\ A(T)],\qquad A(T)=I_d+T^h J_*.
\]
Here $C$ is a free $d\times r$ matrix of degree at most $h$. All the $A(\xi_j)$ commute and their
fourth powers equal the identity. Let
\[
 X=\begin{pmatrix}\lambda\,\pi\\ X_M\end{pmatrix},\qquad
 \pi=[0_{r\times a}\ I_r],\qquad X_M=[Y\ Z]\in\K^{d\times b}.
\]
Take $Y$ to be the inclusion into the first mask group, and $Z$ to be free. The scalar $\lambda$ is
initially indeterminate. We next prove that the required choices of $C,Z,\lambda$ exist.
The first $a$ columns of $X_M$ are fixed to make the first group of masks
available. The remaining $r$ columns and the factor $\lambda$ will give
independent pivots for the signal equations.

\subsubsection{Simultaneous interpolation requirements}
The first two requirements specialize \eqref{eq:G1} and \eqref{eq:G2}, since
$q=\nodes-m$ and $q+h=\nodes-\kappa$. The third concerns
acceptance. On a certain $a$-column subspace, evaluating the signal
part at $q$ designated nodes already determines the solution. This
supplies the pivots that cannot come from $\lambda$.
We require $X_M$ to have column rank $b$ and the following three properties.
\begin{align}
 &\Phi:\PP_\kappa^e\longrightarrow\PP_m^d,\qquad f\longmapsto G f
                   &&\text{is bijective},\tag{C4}\label{eq:C4}\\
 &\Psi:\PP_q^d\longrightarrow\PP_{q+h}^b,\qquad z\longmapsto(GX)^\top z
                   &&\text{is onto over }\K(\lambda).\tag{C5}\label{eq:C5}
\end{align}
For \eqref{eq:C6}, fix $J=\{1,\dots,q\}$ and $M_J=\prod_{j\in J}(T-\xi_j)$. For $f=(f_R,f_M)$ we require
\[
  G f=Y y,\quad f\in\PP_\kappa^e,\quad y\in\PP_m^a,\quad M_J\mid f_R
                       \quad\Longrightarrow\quad f=0,\ y=0. \tag{C6}\label{eq:C6}
\]
Divisibility is entrywise. Condition \eqref{eq:C6} asks for full column rank after substituting $f_R=M_J z$
with $z\in\PP_l^r$. A nonzero minor for \eqref{eq:C5} over $\K(\lambda)$ can be imposed by retaining one
nonzero coefficient in $\lambda$. Thus there are finitely many polynomial conditions.

\sub{A convolution lemma}
We will verify two injectivity conditions by reading coefficients
in reverse order. After the mask coordinates are eliminated we need
several truncated products, possibly of different lengths, to determine
a common input. The following elementary fact gives this property.
Suppose $L$ is a positive integer and $H_1,\ldots,H_c$ are positive integers satisfying
\[
       \sum_j H_j=rL,\qquad
       \sum_j(H_j-s)_+\ \ge\ r(L-s)\quad (0\le s<L).
\]
There are polynomial rows $U_j$ of width $r$ such that the map
\[
          z\in\PP_L^r\longmapsto (U_j z\bmod T^{H_j})_{j=1}^c
\]
is injective. Each row can have degree below $H_j$.

\textit{Proof.} Pick each allowed coefficient independently uniformly over a field of size $Q$. For
a nonzero input column let $s$ be the minimum order of its entries at zero. There are at most
$Q^{r(L-s)}/(Q-1)$ input lines at this order. A row value is uniform on the ideal generated by $T^s$
in its respective truncated ring, since one entry has order exactly $s$. Thus the probability that
all row values vanish is $Q^{-\sum_j(H_j-s)_+}$. The union bound gives failure probability at most
$L/(Q-1)$. \hfill$\square$

When $c\le r$, the second inequality follows from the first, since subtracting $s$ per row loses at
most $rs$. In particular this applies if all $H_j\ge L$, since then $c\le r$ follows from the first
equality.

\subsubsection{The chain of four masks}
For a polynomial column of length $f$ (degree less than $f$), write $\rev_f z=T^{f-1}z(1/T)$. Write
$C_j$ for block row $j$ of $C$ and $U_j=\rev_{h+1}C_j$. For signal $f_R$ and masks $f_i$ of length
$\kappa $, put $z=\rev_\kappa  f_R$ and $u_i=\rev_\kappa  f_i$. On the first four groups, the
reversal in length $m$ of $Gf$ has rows
\[
     U_j z + T^h u_j+u_{j-1}\quad (1\le j\le4),\qquad u_0=0.
\]
The last row group is $U_5 z+T^h u_5$. Put $U=U_1+T^h U_2+T^{2h}U_3+T^{3h}U_4$. The entries of
$U\bmod T^{4h}$ are free, independently of $U_5$.

\sub{Witness for \eqref{eq:C4}}
If $Gf=0$, multiply the first four equations by $1,T^h,T^{2h},T^{3h}$ respectively and sum. The mask
terms telescope, giving
\[
                         Uz=0\bmod T^{4h},\qquad U_5 z=0\bmod T^h.
\]
Apply the convolution lemma with $L=\kappa $ and $a$ rows of length $4h$ plus $g_0$ rows of length
$h$. Their total length is $dh=r\kappa $, and $a+g_0=d-3a<r$ by $x^2-3(x-1)<1$ in our interval. This
forces $z=0$ for suitable $C$. Then $A$ invertible gives $f_M=0$. The dimensions in \eqref{eq:C4} agree.

\sub{Witness for \eqref{eq:C6}}
If $Gf=Yy$ with $f_R=M_J z_0$, put $z'=\rev_l z_0$. Then $z=\widetilde M z'$, where $\widetilde
M=\rev_{q+1}M_J$ is a unit modulo $T^{4h}$ because $M_J$ is monic. The same computation gives
\[
             U\widetilde M z'=\rev_m y\bmod T^{4h},\qquad
             U_5\widetilde M z'=0\bmod T^h.
\]
Choose $U\widetilde M=T^m V\bmod T^{4h}$ and $U_5\widetilde M=V_5\bmod T^h$ with arbitrary rows of
lengths $w$ and $h$ respectively. Since $m+w=4h$, the low coefficients force $y=0$. What remains is
$Vz'=0\bmod T^w$ and $V_5z'=0\bmod T^h$. Their total length is $rl$ by \eqref{eq:C3} and both row lengths
exceed $l$. The convolution lemma forces $z'=0$ for a suitable choice. All masks vanish as before.

The witnesses for \eqref{eq:C4} and \eqref{eq:C6} may differ.
Each suffices to show that its own minor is a nonzero polynomial
in the free coefficients of $C$. Indeed the reversal permits arbitrary
coefficients in $U\bmod T^{4h}$ by taking the bottom $h$ coefficients
of each $U_j$ for $1\le j\le4$ and setting the top ones to zero.

\subsubsection{Surjectivity and rejection}
For the surjectivity witness \eqref{eq:C5} take $\lambda=1$, $Z=0$, and recall that $A Y$ copies each input
into one row of block one and its $T^h$ multiple into the corresponding row of block two. In $\Psi$
the first $a$ outputs are therefore $z_i+T^h z'_i$ for independent length-$q$ columns. These fill
length $q+h$ since $q\ge h$. Their kernel has $a$ free inputs of length $q-h$, together with the
$d-2a$ untouched inputs of length $q$.

On this kernel, the last $r$ outputs are controlled by $C^\top$. The short inputs have arbitrary
polynomial columns of degree at most $2h$, obtained by combining two degree-$h$ columns with
coefficients $1,T^h$. The untouched inputs have arbitrary columns of degree at most $h$. This map
can be onto. In fact, select $r$ untouched columns and place a degree-$h$ diagonal there, using $rh$
distinct roots, $h$ per row. The total input length left over is
\[
                       qd-a(q+h)-rq\ \ge\ rh.
\]
Assign each root to a remaining input, never using one input more often than its length. Interpolate
the remaining entries row by row so that at each root its row selects the assigned input. Given a
desired output, interpolate those inputs at the assigned points. The residual in each row is
divisible by its diagonal polynomial, with quotient of length $q$.
Only $h$ values per row were prescribed for each remaining column,
within either degree allowance. This proves \eqref{eq:C5}.

The choice $Z=0$ was only a witness for \eqref{eq:C5}. For full rank
of $X_M$ extend the columns of $Y$ to $b$ independent columns
using $d\ge b$. Multiply this minor, the two preceding injectivity
minors and one nonzero coefficient in $\lambda$ of the surjectivity
minor. Choose $C,Z$ off the zero set of this product. We have thus
fixed $G,X_M$, leaving $\lambda$ free for the acceptance test.

\sub{The mask projection on rejection}
Let $A_0=\ev(\PP_\kappa^e)$, $B_0=\bigoplus_{j=1}^\nodes \col X$ and $H_0=A_0+B_0$. Write
$G_j=G(\xi_j)$. The map $\diag_j G_j$ is injective on $H_0$ whenever \eqref{eq:C4}--\eqref{eq:C5} hold for the chosen
$\lambda$.

In fact a vector in this kernel gives $G_j f(\xi_j)=G_j Xy_j$ at each
node. Lemma~\ref{lem:lift} with $q=\nodes-m$ gives $Gf=GXy$ with
$y$ of length $\kappa$, and \eqref{eq:C4} gives $f=Xy$. Thus the vector was
zero. The argument remains valid after tensoring with an identity.

\subsubsection{One long Jordan block}
On acceptance we would like the full lists to have zero intersection,
as in \eqref{eq:G3}. We can afford a small intersection if this makes the
change of basis easier to implement. Replace each coordinate by $B$
copies. A shift of rank $B-1$ on the copies will recover all but a
$1/B$ fraction of the pivots that use the designated nodes.
Put $B=u$. Let $E$ on $\K^B$ send the first $B-1$ basis vectors to the next one and the last to
zero. Put $E_j=E$ for $j\in J$ and $E_j=0$ otherwise. Use
\[
 \WW_j=\begin{pmatrix}
 I_r\otimes(I_B+E_j)&0\\ C(\xi_j)\otimes I_B&A(\xi_j)\otimes I_B
 \end{pmatrix},\qquad
 \XX=X\otimes I_B,\qquad \WW=\diag_j\WW_j .
\]
Each $\WW_j$ is invertible. We claim that after specializing $\lambda$,
\[
       \dim\big(\WW(A_0\otimes\K^B)\cap(B_0\otimes\K^B)\big)\le qr .
\]
In a relation $\WW_j f(\xi_j)=\XX y_j$, the mask rows give $G_j f(\xi_j)=X_M y_j$, with identity
factors understood. Since $Gf$ has length $m$ and $X_M$ has full column rank, a left inverse shows
$y_j=y(\xi_j)$ for $y=(y_A,y_R)\in\PP_m^b\otimes\K^B$. By interpolation and \eqref{eq:C4}, $f=\Phi^{-1}X_M
y$. Thus it suffices to bound the solution space of the signal equations
\[
                 (I_r\otimes(I_B+E_j))f_R(\xi_j)=\lambda y_R(\xi_j).
\]

\sub{Two independent sets of pivots}
Split the output of these equations into the length-$m$ evaluation subspace and the quotient by it.
Only the former contains $\lambda$. Its coefficient is an isomorphism from the $y_R$ columns onto
that subspace. Thus the rank over $\K(\lambda)$ is at least $mrB$ plus the quotient rank on $y_A$
alone. Indeed use all these pivots and a quotient minor on $y_A$. The leading coefficient in
$\lambda$ is the product of their determinants. All terms
of degree $mrB$ in this minor must use the evaluation rows for the
$y_R$ pivots. The quotient rows have no $\lambda$-terms.

Set $f=\Phi^{-1}Y y_A$ and $L_j y_A=f_R(\xi_j)$ before tensoring. The stacked $L_j$ for $j\in J$
give an isomorphism by \eqref{eq:C6} and $ma=qr$. Represent the quotient using the weighted checks
$v_j=\omega_j(1,\xi_j,\ldots,\xi_j^{q-1})^\top$ from Lemma~\ref{lem:lift}. The $q$ columns
$v_j$ for $j\in J$ are independent. Since $f_R$ itself has length below $m$, the quotient map on $y_A$ is
\[
          \left(\sum_{j\in J} v_j\otimes L_j\right)\otimes E .
\]
The parenthesis is an isomorphism as the composition of the stacked $L_j$ with the invertible
weighted Vandermonde matrix on the node index. Therefore the rank is $qr(B-1)$. There are
$mbB=mrB+qrB$ unknowns. This proves the intersection claim. In particular the loss is
$qr$, one dimension per Jordan chain, independent of $B$. Fix $\lambda\ne0$ satisfying this minor
and \eqref{eq:C5} over a finite binary extension.

\subsubsection{The two ideal lists}
Write $\vis(H)=\dim(H\cap\ker P)$ for a joint column span $H$.
Use Bob's base list spanning $\WW(A_0\otimes\K^B)$ and, for an $eB\times bB$ label $\ZZ$, Alice's
ideal list $\bigoplus_j\col(\WW_j^{1-D_i}\ZZ)$. Each list costs $\nodes bB$ symbols. At $\ZZ=\XX$
the rejection visibility is zero by injectivity of the mask projection above. Indeed the total span
is $\WW(H_0\otimes\K^B)$ of dimension $(\kappa e+(\nodes -\kappa)b)B$. Before applying $\WW$
the intersection consists of the evaluations of polynomials with coefficients in $\col \XX$, by
interpolating in the quotient by that space. For general $\ZZ$ the total dimension is at most this
much, since before applying $\WW$ the intersection contains all length-$\kappa $ evaluations with
coefficients in $\col\ZZ$, and the local list has rank $\nodes\rk\ZZ$.
Thus the upper bound on the sum is $\kappa eB+(\nodes-\kappa)\rk\ZZ
\le(\kappa e+(\nodes-\kappa)b)B$.

On acceptance the total dimension at $\XX$ is at least $(\kappa e+\nodes b)B-qr$ by the intersection
bound. For any $\ZZ$ its projected dimension is at most $mdB+(\nodes -m)bB$. The first projected
list spans the length-$m$ evaluations by \eqref{eq:C4}, and the second adds at most $(\nodes -m)\rk(P\ZZ)$
dimensions. Thus for a polynomial $Q$ given by two witness minors with $Q(\XX)\ne0$,
\[
       Q(\ZZ)\ne0\ \Longrightarrow\
       \vis_0=0,\qquad \vis_1\ge mbB-qr . \tag{C7}\label{eq:C7}
\]
Take the projected rejection minor of order
$(\kappa e+(\nodes-\kappa)b)B$ and the full acceptance minor of
order $(\kappa e+\nodes b)B-qr$. On rejection the first meets the
upper bound on the full span. On acceptance subtracting the projection
bound from the second gives $mbB-qr$ by $\kappa e=md$.

\subsubsection{Inserting a product of shifts}\label{sec:product}
We now implement the two arrangements. In the affine construction a
change of basis added a selected table entry. To implement the diagonal
blocks of $\WW_j$ we need to insert a selected \emph{factor}. If $K^2=0$
then $(I+xK)(I+yK)=I+(x+y)K$, so Lemma~\ref{lem:add} already gives
the required change. For $K^{R+1}=0$ we keep the coefficients of the
first $R$ powers of $K$ simultaneously.

\begin{lemma}[Multiplicative change]\label{lem:reg}
Let $R\ge1$, $0<\delta<1$ and let $K$ now denote an $a\times a$
matrix over a binary extension with $K^{R+1}=0$. For $M$ bits $c_l$
and a public nonzero scalar $\gamma$ there is an invertible operator
$L$ with $V$ diagonal blocks of size $a$, determined by the table and
public data. There is an address change $U$ determined by $i,\sigma$
and public data, independent of the bits, with
\[
 \rk\big((I_a\otimes U)L(I_a\otimes U^{-1})
       -((I_a+\sigma K)^{c_i}\otimes I_V)L\big)\le\delta aV,
 \qquad \log V=O_{R,\delta}(\log M\log\log M).
\]
Both $L$ and $L^{-1}$ have entries polynomial in $\gamma$ of degree
at most $R$, and $L$ specializes to the identity at $\gamma=0$.
\end{lemma}
\begin{proof}
Use the words, indicators $e_l$, selectors $g_l$ and parameters $s,t,D$
in the proof of Lemma~\ref{lem:add}, now with
$C=\lceil4R(1+\ln R)/\delta\rceil$ and $B=\lceil4R^2/\delta\rceil$.
The single polynomial $Y$ used there is replaced by elementary symmetric
polynomials. Multiplying a product by one more linear factor updates
each elementary symmetric polynomial by a multiple of the previous one.
\sect{Addresses and a polynomial basis}
Take $R$ arrays $z_p\in H^{t\times6C}$ over a binary field of size $D<|H|\le2(D+1)$ and an extra
point $\tau$ in a set of $\binom{D+R}R$ points of $H^R$ interpolating total degree $\le D$. Such a
set exists by full column rank on the entire grid. Counting addresses gives the claimed bound. Work
in a common extension. At each address set
\[
 L=\prod_{l:c_l=1}\prod_{p=1}^R (I_a+\gamma g_l(z_p) K).
\]
For fixed $i$ partition by the arrays $z_p^0=z_p-\tau_p e_i$. Within a part write $z_p=z_p^0+T_p
e_i$ and view functions as polynomials evaluated at $T=\tau$. The $g_i(z_p)$ are monic of degree $t$
in $T_p$ and the other selectors have degree $\le s$. Let $Y_j$ be the elementary symmetric
functions of the $R$ selected polynomials and $Y_0=1$. Use the basis
\[
 T^\nu Y^\beta,\qquad 0\le\nu_p<pt,\qquad
                 |\nu|+t\sum_{j=1}^R j\beta_j\le D .
\]
For the highest forms, split powers of $T_p$ modulo $t$. In $x_p=T_p^t$, powers of $x_p$ reduce
below $p$ by the monic polynomial with roots $x_1,\ldots,x_p$, processing $p$ in increasing order.
Its coefficients are polynomials in the full elementary symmetric
functions and $x_{p+1},\ldots,x_R$. Indeed divide
$\prod_{j=1}^R(W-x_j)$ by the monic $\prod_{j>p}(W-x_j)$.
Consequently reduction at $p$ preserves the bounds already achieved
at the earlier indices. The generating function $\prod_{p=1}^R\frac{1+\cdots+z^{p-1}}{1-z^p}=(1-z)^{-R}$ proves
independence by degree counts. Triangularity gives the stated basis.
Here the generating function counts the $x$-degrees with elementary
symmetric functions assigned their usual degrees. Restoring the residues
of the $T_p$ exponents modulo $t$ gives exactly the dimension in each
$T$-degree. Passing to the actual monic selectors adds only lower terms.
Define $U$ by substitution $Y_j\mapsto Y_j+\sigma\gamma^{-1}Y_{j-1}$ in the basis. This invertible
triangular rule and its inverse preserve $\nu$ and do not increase weight. Ignore vectors with
weight $>D-Rt-Rs$ or any $\nu_p\ge pt-Rs$. Their fraction is at most
\[
      R(Rt+Rs)/(D+1)+\sum_{p=1}^R Rs/(pt)\le\delta
\]
by the binomial dimension ratio and nonincreasing counts in each $\nu_p$. Indeed lowering the degree
cutoff by $l$ removes a fraction at most $Rl/(D+1)$ by telescoping the binomial dimensions, and
fixing a larger $\nu_p$ leaves weakly fewer choices. The displayed choices of $C,B$ suffice. In $ULU^{-1}$
on the retained vectors the factors other than $i$ have combined degree $\le Rs$ by nilpotence, so
multiplying by them crosses no $\nu$ cutoff. The selected factor when present is
$\sum_{j=0}^R\gamma^j Y_j K^j$. Multiplying crosses no weight cutoff. Substitution therefore inserts
$I_a+\sigma K$ exactly on those vectors. Indeed the added sum
is $\sigma K\sum_{j=0}^R\gamma^j Y_j K^j$ since $K^{R+1}=0$.
When $c_i=0$ only the unchanged low-degree factors occur. This proves the first assertion.

Expanding any product or its inverse kills every term containing
more than $R$ copies of $K$, proving the degree assertion.
\end{proof}

\subsubsection{Two successive changes}\label{sec:double}
The first change inserts the block diagonal part. To insert the
remaining lower left block we make a new table indexed by the old
address as well as the database position and the node. Since the
off-diagonal block maps into the second coordinate group and kills
that group, there will be no further correction.
We record the precise implementation needed twice below. Let $X_*$ be
an $a\times b$ matrix. For each of $\nodes$ nodes suppose
$F_j=\mathsf{D}_j+N_j$ where $\mathsf{D}_j$ is invertible block diagonal on two blocks and
$N_j$ has only a lower left block. Suppose $\mathsf{D}_j$ is a product of $h_0$
factors $I+\sigma_{j,l}K_l$ for commuting nilpotents $K_l$ respecting the
two blocks. For $c=\boldsymbol1-D$ formed from the database,
apply Lemma~\ref{lem:reg} to each factor on its own address space, and
multiply the diagonal labels to obtain $L(z)$ on their product of size $V_1$.
Let $U_{1,j}$ be the product change on the first address, for index
$i$ and node $j$. Write $U^{[q]}=I_q\otimes U$ for the action of an
address map on $q$ copies. Telescoping the $h_0$ factors gives
\[
 \rk\left(U_{1,j}^{[a]}L(U_{1,j}^{[a]})^{-1}
                   -\mathsf D_j^{c_i}L\right)\le h_0\delta a V_1 ,
\]
where constant coefficient matrices are tensored with the identity
on the address space. Each single-register error is tensored with
the other address identities, multiplying its rank by their dimensions.
Surrounding factors do not increase rank. Commutativity lets us move
the inserted factors to the left. We now add a second address of size $V_2$,
so that $V=V_1V_2$. The maps $L$ and $U_{1,j}$ act as the identity
on this new factor.

\lead{The table for the second change.}
The database holder forms all $N\nodes V_1$ entries
\[
 v(i',j',z')=c_{i'}L(z')^{-1}\mathsf D_{j'}^{-1}N_{j'}L(z')X_* .
\]
Apply Lemma~\ref{lem:add} on the new address to this table of
$a\times b$ matrices. Let $Z'=X_*+\gamma H(v)$, extended by the
identity on the first address, and put $Z=LZ'$. Both $Z'$ and $Z$
map $\K^b\otimes\K^{V_1}\otimes\K^{V_2}$ to
$\K^a\otimes\K^{V_1}\otimes\K^{V_2}$.

In this calculation the first register is held fixed. Write
$g_{i',j',z'}(w)$ for the selectors of the new address $w$ in
Lemma~\ref{lem:add}. At a pair of addresses $(z,w)$ the diagonal block is
\[
 Z'(z,w)=X_*+\gamma\sum_{i',j',z'}
                 g_{i',j',z'}(w)\,v(i',j',z').
\]
Here $z'$ is a summation index over the entire first register.
The displayed matrix is independent of the current $z$. Hence
$U_{1,j}^{[a]}Z'=Z'U_{1,j}^{[b]}$. After the first change, the error
in replacing the transformed $Z$ by $\mathsf D_j^{c_i}LZ'$ thus
has rank at most $h_0\delta aV$.

\lead{Using the old address to select a term.}
For each $z$ use the change of Lemma~\ref{lem:add} at index $(i,j,z)$
with $\sigma=1$. Their direct sum $U_{2,j}$ preserves the first
address, so its action on $a$ copies commutes with $\mathsf D_j^{c_i}L$.
Explicitly $U_{2,j}=\bigoplus_z U_{(i,j,z)}$ acts on $w$ in the
summand at $z$, whereas $\mathsf D_j^{c_i}L(z)$ acts on the coefficient
coordinate there. There is no need to commute the two address changes
with each other.
It adds $v(i,j,z)$ to the block of $Z'$ at $z$ up to rank
$\delta bV_2$ there. Both changes depend only on the index and
public parameters. Put $U_j=U_{2,j}U_{1,j}$. If $c_i=0$ the added
term is zero. If $c_i=1$, the ideal result is
\[
 \mathsf D_j L\big(Z'+L^{-1}\mathsf D_j^{-1}N_jLX_*\big)
       = F_j L Z',
\]
since $Z'-X_*$ has image in the second group, which $L$ preserves
and $N_j$ annihilates. Adding the two error bounds gives
\[
 \rk\left(U_j^{[a]} Z (U_j^{[b]})^{-1}-F_j^{c_i}Z\right)
       \le (h_0 a+b)\delta V . \tag{A}\label{eq:A}
\]
First fix the matrices, words and grids. For a fixed polynomial
$Q$ with $Q(X_*)\ne0$ take the product
\[
      \prod_{D\in\{0,1\}^N}\prod_{z,w} Q\big(L_D(z)Z'_D(z,w)\big).
\]
It is a polynomial in $\gamma$, even for the inverse factors used in
$v$, by Lemma~\ref{lem:reg}. At zero every label equals $X_*$.
Choose one nonzero $\gamma$ avoiding all roots of the product.
Zero is used only to test the polynomial. The changes themselves
require $\gamma^{-1}$. At fixed local dimensions this
requires $O(N+\log V)$ extension bits, allowing for the grid fields by
taking a common multiple of their degrees. Those degrees are
$O(\log\log(4N))$ for a fixed number of registers, including the last.
At fixed error and fixed local matrices the logarithms of $V_1,V$ are respectively
$O(\log N\log\log N)$ and $O(\log N(\log\log N)^2)$.

\paragraph{How the senders use \eqref{eq:A}.}
At each node the table sender sends the columns of the diagonal label $Z$.
The index sender repeats its fixed list over the addresses, applying
$U_j^{-1}$ on the address coordinate of every row belonging to node $j$.
Rows outside the nodes are left alone. To analyze the two messages, apply
$U_j^{[a]}$ to the coefficient rows at node $j$ in both lists, then
$(U_j^{[b]})^{-1}$ on the right to the table sender's generators there. The fixed
list has been restored and the label is as in \eqref{eq:A}. Thus one may analyze
$V$ separate ideal lists and subtract the sum of the error ranks from the
accepting bound, adding it on rejection. Lemma~\ref{lem:outer} gives the
actual secret, coins and exact joint guarantees.

\subsubsection{Messages and secret dimension}
Apply \eqref{eq:A} to $F_j=\WW_j$ with $X_*=\XX$. On the signal block the
nilpotent generator is $I_r\otimes E$ and on masks it is $J_*\otimes I_B$,
extended by zero on the opposite blocks. Their scalar coefficients are
$\mathbf 1[j\in J]$ and $\xi_j^h$. Use $R=B-1,3$ respectively and
$\delta=1/(3B)$ throughout, including the additive register.
Write $\vu=V_1V_2$. The error per node in \eqref{eq:A} is bounded by
$(2eB+bB)\delta\vu\le e\vu$. Choose $\gamma$ for the polynomial in \eqref{eq:C7}.

Alice uses the columns of $\ZZ$ separately at each position. Bob uses a basis of
$\WW(A_0\otimes\K^B)$ tensored with the address space and left-multiplied at position $j$ by
$I\otimes U_j^{-1}$. To check visibility apply $I\otimes U_j$ to both lists there, preserving pure
signals, and change Alice's generators on the right by $I\otimes U_j^{-1}$. The total error is at
most $\nodes e\vu$. The ideal lists split over addresses, giving rejection visibility $\le \nodes
e\vu$ and acceptance visibility $\ge(mbB-qr-\nodes e)\vu$ by \eqref{eq:C7}.

Put $P_0=\nodes e\vu$, $Q_0=(mbB-qr-\nodes e)\vu$. The formal signals number $\nodes rB\vu=mbB\vu$.
With secret $s$ of $Q_0-P_0$ symbols and $P_0$ independent uniform pads $z_0$, use
\[
                    S=\Omega\begin{pmatrix}z_0\\s\end{pmatrix},\qquad
         \Omega\in\K^{mbB\vu\times Q_0}.
\]
Transmit one scalar product per column of these lists, pairing its mask part with the same vector of
$\nodes dB\vu$ fresh uniform symbols and its signal part with $S$.

This is exactly Lemma~\ref{lem:outer}, so decoding consists of mask
elimination and solving for $(z_0,s)$. For field degree $f$ the lengths in
bits are $f(mbB-qr-2\nodes e)\vu$ for the secret, $f\nodes bB\vu$ per message and
$f(\nodes dB+\nodes e)\vu$ for the common coins.

\subsubsection{The length near the limiting ratio}
The exact ratio is
\[
  \rho=\frac{v/u}{1-(q/\nodes +2e/r)/u}
       \ \le\ \frac{\alpha+1/u}{1-8/u}\ \le\ \alpha+15/u.
\]
Here $B=u$, $q/\nodes <1$, $e/r<3.39$ and $u\ge8192$. Thus the secret length is positive and for
fixed $\eps>0$ we can take $u=\max(8192,\lceil15/\eps\rceil)$.

\sub{Address sizes}
One register in Lemma~\ref{lem:reg} (or Lemma~\ref{lem:add} with $R=1$) for a table of size $M$ uses $R$ arrays, each with
$6C^2\lceil2\log M\rceil$ entries, and at most $R$ interpolation coordinates. Its binary field
degree is $O(\log(u\log M))$ since $R\le u$, $\delta=1/(3u)$. Put $A_*=\log(u\log N)$. In stage one
we have $C=O(u^2\log u)$ and $M=N$, so
\[
             \log V_1=O(u^5(\log u)^2 \log N\, A_*).
\]
The second stage has $R=1$, $C=O(u)$, $M=N\nodes V_1$, and thus $\log(u\log M)=O(A_*)$. Consequently
\[
              \log \vu=O(u^7(\log u)^2\log N\, A_*^2).
\]

\sub{Fields}
One can take the base field degree $O(\log u)$. For \eqref{eq:C4}--\eqref{eq:C6} and the rank of $X_M$, the sizes of
the matrices are polynomial in $u$ and their entries have bounded degree in the free coefficients.
Each separate witness is valid over a sufficiently large field. For the choice of $\lambda$ the
minor for the intersection bound has size polynomial in $u$, as does \eqref{eq:C5}. Each choice just avoids
the roots of a nonzero polynomial of degree polynomial in $u$. The node count is also polynomial.

The degree in $\gamma$ of a label is $O(u)$. Indeed each one-register product, including an inverse
product, truncates at degree $R$ by nilpotence. The rest uses a fixed number of matrix products and
sums. The two minors defining $Q$ have size polynomial in $u$. The scalar choice therefore needs a
field larger than $2^N\vu\,u^{O(1)}$. The choice of $\Omega$ also fits in a field of this order with
a suitable exponent.

Take the least multiple of the product of the base degree and three address field degrees exceeding
the required bit threshold. This allows $f=O(N+\log\vu+(\log u)A_*^3)$. Thus the bit count above
proves Theorem~\ref{th:two}.

\subsection{Exact evaluations and a strict saving for finite databases}\label{sec:strict}
The preceding construction limited the address size by imposing a special
form on the local matrices. We now allow larger addresses. This permits
exact changes by arbitrary invertible matrices. We first give a simpler
exponential-length implementation of the cubic bound. We then exploit
the freedom to correlate labels at different nodes.

\begin{theorem}\label{th:strict}
For every $N=n\ge1$, both $\INDEX_N$ and every predicate on $[n]^2$
have perfect binary multilinear protocols with the following parameters.
\begin{align*}
 \rho&\le\alpha+\eps &&\text{and } L\le2^{O_\eps(N)}
                     &&\text{for each fixed }\eps>0,\\
 \rho&\le\alpha-c_\gamma\gamma^{-N} &&\text{and } L\le2^{2^{O_\gamma(N)}}
                     &&\text{for each fixed }\gamma>2.851497405 ,
\end{align*}
where one $c_\gamma>0$ works for all $N\ge1$. In particular we may take $\gamma=2.852$.
\end{theorem}

\paragraph{A multiplication lemma.}
We will use the following way of proving that a polynomial matrix has
the desired rank. First obtain the correct values at the roots of some
diagonal entries. Polynomial division then gives the remaining coordinates.
A generic $u\times v$ matrix of degree $\le h$, $v>u$, maps
$\poly{l}{v}$ onto $\poly{l+h}{u}$ by multiplication if
$vl\ge u(l+h)$. Use a diagonal of monic degree-$h$ polynomials
with simple roots. Assign each of the $uh$ root occurrences to an
extra column, with at most $l$ occurrences per extra column and
distinct roots within each extra column. For distinct roots overall
this is immediate. In the presence of repeats of multiplicity
$\le v-u$, sort equal roots together and cycle through the columns.
Prescribe each row of the extra columns at its $h$ roots to select
the assigned column, using interpolation. Interpolate the extra input
polynomials at the assigned roots to match the targets. Subtracting
leaves a polynomial divisible by each diagonal entry in its row.
Division gives the remaining inputs of degree $<l$.

\subsubsection{An exponential-length construction}
Choose positive integers $v>u$ with $\alpha<v/u<\alpha+\eps$.
Return to the balanced dimensions of Section~\ref{sec:block} and take
the mask rows of $W_j$ first. The cubic inequality for \eqref{eq:G2} holds.
Choose $G$ satisfying \eqref{eq:G1} and \eqref{eq:G2}
for $X_*$ consisting of the first $b$ coordinate columns. Each is a generic
condition by the multiplication lemma, applied to $G$ and $(GX_*)^{\mathsf T}$
separately. For the former, $e\kappa=dm$, and for the latter,
$d(\nodes-m)\ge b(\nodes-\kappa)$ and the first $b$ columns of $G$
are free. Fix the nodes and a common $G$ off the zeros of both
minors, then complete the $G_j$ to $W_j$ as above.

Write $P_0=[I_d\mid0]$. Divide $m$ concatenated copies of $1,\ldots,b$
into $\nodes$ successive lists of size $r$. Let $D_j$ select those $r$ coordinates
and append $d-b$ zero columns to obtain $\widehat D_j$. Put
\[
 T_j=W_j^{-1}\begin{pmatrix} I_d&0\\
          \lambda\widehat D_j&I_r\end{pmatrix}.
\]
Then $G_jT_j=P_0$. For $X_j=T_jX_*$ the last $r$ rows of the equations
in \eqref{eq:G3}, after application of $W_j$, have the form
$L_j f_y(\xi_j)-\lambda D_j y(\xi_j)=0$, where $L_j$ contains the last
$r$ rows of $W_j$ and $f_y=\Phi^{-1}(P_0X_*y)$. The coefficient of $\lambda$
in this square system is invertible, since each component of $y$ is evaluated
at $m$ different nodes. Indeed $r<b$ prevents repetitions within
one list and $mb=\nodes r$ accounts for every occurrence. Thus the
leading determinant coefficient is a product of Vandermonde
determinants up to sign. Choose $\lambda$ avoiding the determinant roots.

All data so far lie in a fixed finite field. In particular
$\lambda$ has been fixed before forming the group. Take the finite matrix group
$\Gamma$ generated by the $T_j$. The three conditions \eqref{eq:G2} for $X$,
$\rk P_0X=b$, and \eqref{eq:G3} for $X_j=T_jX$, $Y=P_0X$, follow from nonvanishing
of a product $Q(X)$ of minors with $Q(X_*)\ne0$. Choose $Z$ in a fixed
extension with $\prod_{\gamma\in\Gamma} Q(\gamma Z)\ne0$, possible since
each factor is nonzero as a polynomial.

Alice sends the polynomial list of Section~\ref{sec:block} and Bob
the local list. Index independent cells by $(j,w)\in[\nodes]\times\Gamma^N$.
Bob uses $X_j=w_i Z$ there. For each $a\in\Gamma^N$, Alice uses the
block of cells $(j,(T_j^{D_l}a_l)_{l=1}^N)$ for $j\in[\nodes ]$. These blocks
partition the cells and present exactly the labels $a_i Z$ or $T_j a_i Z$.
Use all signals as independent secret coordinates in the order of
these cells.
The local arguments give joint privacy and reconstruction.
More explicitly, each group multiplication permutes the physical
addresses at a fixed node. On a zero the common label satisfies
\eqref{eq:G2}, so every mask cancellation lifts in every block. On a
one the projected label is $P_0a_i Z$ at each node and
\eqref{eq:G3} supplies $mb$ independent equations per block. The
referee knows the permutations and solves for the signals in physical
order. All permutations and coefficients are fixed at local inputs. The number of shared uniform masks is
$\nodes d|\Gamma|^N$. Both ratios
equal $v/u$ and $L=mb|\Gamma|^N\log|\K|$.

\subsubsection{Grouping evaluation nodes}
Here we return to the unscaled dimensions $d=\kappa m$, $e=m^2$,
$r=mh$, $b=\nodes h$ of Section~\ref{sec:block}. We will slightly
unbalance the two lists and then save equations on the longer side.
The preceding protocol sends all $md$ equations in each block. We will
occasionally remove $mR$ equations at once. This is useful if their absence
usually leaves the whole signal recoverable on a one. To ensure this property
we correlate the labels at different nodes while keeping each individual
label distribution exactly the same on the two bit values. A distribution
here specifies a finite list for deterministic enumeration.

The useful case of \eqref{eq:G3} is when the first $R$ rows of $Y$ vanish.
Then the polynomial sender can omit $mR$ equations without any loss.
Alice must decide which blocks to shorten without knowing $i$. We
will mark positions in a block and shorten only when many are marked.
For a fixed accepting index, symmetry will make the fraction of shortened
blocks in which that position is unmarked small enough to pay for by
a common encoding.

\subsubsection{Many nodes share a constraint}
Choose fixed integers $1\le s<\Lambda <g$, with $\Lambda $ odd. Take $h=\Lambda t$
with $t$ odd and $g\le \nodes \le gt$. Choose distinct nonzero
$\lambda_1,\ldots,\lambda_g$. Use $\nodes$ distinct roots of the equations
$\xi^t=\lambda_l$, at least one from each group. These exist over a
finite extension since $t$ is odd. Write $a(j)$ for the group of $j$.

Let $P$ select the first $R$ output rows. Require
\[
                  PG(T)=F(T^t),\qquad \deg F\le \Lambda.             \tag{G4}\label{eq:G4}
\]
Only these rows have restricted coefficients. For a set
$D'\subset[g]$ of size $s$ put
\[
 U_{D'}=\{v\in\K^e:F(\lambda_l)v=0\text{ for all }l\in D'\},
 \quad H_0=\K^d,\quad H_1=\ker P.
\]
We will impose \eqref{eq:G1} and simultaneously
\[
 \dim U_{D'}=e-sR,\qquad G_j U_{D'}=H_{\mathbf 1\{a(j)\in D'\}},
                                                               \tag{G5}\label{eq:G5}
\]
with \eqref{eq:G2} holding for almost all $X$ whose columns lie in $U_{D'}$.
Here ``almost all'' means probability tending to one for uniform draws
as we enlarge the finite field at fixed dimensions.

\lead{Rejecting list.}
Choose a uniform $s$-subset $D'$ of $[g]$ and a uniform matrix $X$
with columns in $U_{D'}$. Use it at every node.

\lead{Accepting list.}
Draw a bit $c$ with $\Pr(c=1)=p=s/g$. Choose a uniform $\Lambda $-subset
$Z$ of $[g]$ independently. For each node $j$, independently given
$c,Z$, draw a uniform $(s-c)$-subset $E_j$ of $Z\setminus\{a(j)\}$.
Set $D_j=E_j$ for $c=0$ and $D_j=E_j\cup\{a(j)\}$ for $c=1$.
Take a common uniform $Y$ with columns in $H_c$. Independently at
each $j$ given these choices, lift its columns uniformly to $U_{D_j}$
under $G_j$ to obtain $X_j$. This is possible by \eqref{eq:G5}.

\panel{\textbf{Identical labels at one node.}
Given $c$, symmetry under permutations fixing $a(j)$ makes $E_j$
uniform among all $(s-c)$-subsets avoiding $a(j)$. With the stated
bias, $D_j$ is therefore uniform among all $s$-subsets. Conditional
on $D_j$, the common $Y$ is uniform in its prescribed image. Equal
fiber sizes in \eqref{eq:G5} give exactly the rejecting marginal of $X_j$.}

\lead{Controlling the number of constraints.}
Fix $\zeta>0$ with
$s/(\Lambda-1)<\kappa/\nodes -t/\nodes -\zeta$ by a fixed margin. Given $Z,c$, for any
$l\in Z$ the count $|\{j:l\in E_j\}|$ is a sum of independent
indicators with mean at most $\nodes s/(\Lambda-1)$ and variance at most $\nodes$.
Call a pattern \emph{good} if every count is at most
$\kappa-t-\zeta\nodes$. If the load inequality has margin $\Delta>0$,
Chebyshev's inequality and a union bound give
$\Pr[\text{bad pattern}\mid Z,c]\le\Lambda/(\Delta^2\nodes)$.
We form the lists without conditioning on goodness.

\subsubsection{Building the polynomial matrix}
Work over the algebraic closure of $\FF_2$. We impose the required
conditions by products of minors as in Section~\ref{sec:pre}. Once
the dimensions are fixed, the probability that a nonzero minor
vanishes at a uniform point tends to zero as the field grows.

\lead{The map $\Phi$.}
Require $h\le \kappa $ and $R\le r=e-d$. For the first $R$ rows choose
diagonals $T^h-\nu_i$ with distinct nonzero $\nu_i$ and give each
row one different extra column with entry $1$ throughout. This obeys
\eqref{eq:G4}, and each such column still has capacity $\kappa-h$. All roots are
simple as $h$ is odd. Use fresh distinct roots on the other rows
and assign them in the remaining capacities. There is room since
$r\kappa=dh$. The lemma proves \eqref{eq:G1} is possible under \eqref{eq:G4}.

\lead{The map $\Psi_X$ for a fixed $D'$.}
Assume $R\le\min(b,d-b)$ and $sR<r$. Start with $X$ the first $b$
standard columns. In $(GX)^{\mathsf T}$ make each of the first $R$
columns a diagonal column with diagonal polynomial
$\prod_{l\in D'}(T^t-\lambda_l)$ times $\Lambda-s$ more factors
$T^t-\nu$ using fresh distinct nonzero values. The designated roots
have multiplicity $R\le d-b$ across the rows. The remaining columns
are unrestricted. Apply the lemma with $(u,v,l)=(b,d,\nodes -m)$.
This realizes \eqref{eq:G2} and all the constraints on $X$.

\lead{Free entries and lifts.}
Keep $GX$ from this witness. At $j$, stack $G_j$ with $F(\lambda_l)$
for $l\in D'\setminus\{a(j)\}$. On the first $b$ columns this stack
has rank $b$ by \eqref{eq:G2}. On the other $e-b$ columns all entries of the
stack can be assigned freely, since each restricted row uses at most
$s+1$ distinct evaluations in degree $\le \Lambda $. Thus full row rank
is possible since $d+sR<e$. The stack has
$d+(s-\mathbf 1\{a(j)\in D'\})R$ rows. Complete the independent
first $b$ columns to this rank. If $a(j)\in D'$, the tests from
that group are already the top $R$ rows of $G_j$. Impose it for all $j$ simultaneously.
The $sR$ constraints alone then have full rank as well, and projection
onto the first $d$ outputs gives \eqref{eq:G5}. Indeed prescribe
any output in $H_{\mathbf 1\{a(j)\in D'\}}$ and set the extra
stacked outputs to zero. Full row rank supplies a preimage, and the
incorporated group tests, if present, vanish on the prescribed output.

\lead{One matrix for all constraint sets.}
The preceding witness may depend on $D'$. To obtain a single $G$,
write $C_{D'}(G)$ for the matrix formed by stacking the $s$ matrices
$F(\lambda_l)$ for $l\in D'$. Choose $sR$ columns forming a nonsingular
minor at this witness. In the corresponding order write
$C_{D'}(G)=[C_1\ C_2]$. On the set $\det C_1\ne0$ all admissible
matrices $X$ are uniquely parametrized by
\[
 X=\begin{pmatrix}-C_1^{-1}C_2 A\\ A\end{pmatrix},
       \qquad A\in\K^{(e-sR)\times b}.
\]
Choose a full row minor of $\Psi_X$ nonzero at the witness.
Substitute this expression for $X$ and clear denominators by
multiplying by a power of $\det C_1$. The resulting polynomial
in $A$ is nonzero at the witnessing $G$, so at least one of its
coefficients is a nonzero polynomial in the free entries of $G$.
Retain this coefficient, $\det C_1$ and the node minors proving
\eqref{eq:G5}. Take their product over all $D'$ together with the
minor for~\eqref{eq:G1}. Each factor is nonzero as a polynomial
on the same coefficient space~\eqref{eq:G4}, so the product is
nonzero. We will add further factors before fixing $G$.
For a choice avoiding the zeros of the product, uniform $A$ gives
exactly uniform columns in $U_{D'}$, and~\eqref{eq:G2} fails with
probability tending to zero over enlarging fields.
\subsubsection{Why the constrained lifts decode}
The lifts in the accepting list are constrained, so a genericity
argument for unrestricted labels would not suffice. We count the
possible witnesses to failure of \eqref{eq:G3} according to the zero set
of $y$. A small zero set leaves many independent tests at the other
nodes. A large zero set already reduces the number of possible $y$'s.
Fix a good pattern and a set $J$ of $z\le\zeta \nodes$ nodes. Put
$\kappa '=\kappa-z$, $m'=m-z$. For $f'\in\poly{\kappa '}{e}$, $y'\in\poly{m'}{b}$,
consider the following equations for generic $G,Y$ subject
to \eqref{eq:G4} and the column constraint $Y\in H_c^b$.
\[
 G f'=Yy',\qquad F(\lambda_l) f'(\xi_j)=0
                 \quad(j\notin J,\ l\in E_j).                 \tag{G6}\label{eq:G6}
\]

\lead{Independent equations.}
We prove full row rank. Take $Y$ to consist of $b$ standard columns outside
the first $R$ rows. The corresponding equations solve for $y'$.
In each restricted row reserve $\Lambda+1$ separate input coordinates and
put $(1,T^t,\ldots,T^{\Lambda t})$ there and zeros elsewhere on that row.
Write the resulting polynomial in two variables as
$Q(U,V)=\sum_{a=0}^\Lambda  U^a f'_a(V)$.
The equation $Q(T^t,T)=0$ gives $m'$ independent constraints
because $\kappa '>t$ and the intervals of monomial degrees cover $[0,m'-1]$.
Its kernel is exactly
\[
 Q(U,V)=(U-V^t)B(U,V),\qquad \deg_U B<\Lambda,\quad\deg_V B<\kappa '-t .
\]
This follows by division and the leading degree in $V$. More
explicitly, the kernel of substitution $U=V^t$ is the ideal
$(U-V^t)$, and for $B\ne0$ the product has $V$-degree
$t+\deg_V B$.
Each further test evaluates $B(\lambda_l,\xi_j)$ times a nonzero
factor since $l\ne a(j)$. All $l$ belong to the same $\Lambda $-set $Z$.
For each $l$ there are at most $\kappa '-t$ distinct nodes by goodness.
Interpolate in $V$ for each $l$, then in $U$ across $Z$.
Thus these tests are independent.

On the remaining $d-b-R$ rows use the multiplication lemma on the
unreserved inputs. We require
\[
           (e-(\Lambda+1)R)(\kappa-z)\ge(d-b-R)(m-z).                   \tag{G7}\label{eq:G7}
\]
This proves full row rank in~\eqref{eq:G6} for a witness which
may depend on the good pattern and $J$. Here the rows selected by
$Y$ are solved last using the free $y'$ variables. The reserved
coordinates for the restricted rows and the unreserved coordinates
for the other rows can be used independently. We will have
$\kappa-z>t$ and $d-b-R>0$ throughout.

\lead{Order of choices.}
For each good pattern $(c,Z,(E_j)_j)$ and each $J$ of size at most
$\zeta\nodes$, take a witnessing minor of~\eqref{eq:G6}. Expand it
in the free coordinates of $Y$ in $H_c^b$ and select one coefficient
which is a nonzero polynomial in $G$. Multiply all these coefficients
into the preceding product. Fix one $G$ at which the product is
nonzero, before drawing any labels. Now for each good pattern the
minors for all its $J$ are nonzero polynomials in the same $Y$.
A rank-$b$ minor of $Y$ is possible since $d-R\ge b$. The product
bound of Section~\ref{par:field} shows that a uniform $Y$ passes all
these tests simultaneously with probability tending to one, uniformly
over the finitely many good patterns at fixed dimensions. We then draw
the lifts independently conditional on this $Y$ and the pattern.
This order describes the probability calculation. In forming the
lists no draw of $Y$ is removed, whether or not it passes the tests.

\lead{Failure count.}
Fix a good pattern and a full-rank $Y$ passing the tests above.
Suppose a nonzero $y$ witnesses failure in~\eqref{eq:G3}. Let
$J=\{j:y(\xi_j)=0\}$ and $z=|J|$. Then $f$ also vanishes at these
nodes. If $z\ge\kappa$, then $f=0$ by its degree bound, whence
$Yy=0$ and $y=0$, a contradiction. Divide $f,y$ by
$\prod_{j\in J}(T-\xi_j)$. The resulting pair satisfies~\eqref{eq:G6}
because $X_j$ has columns in $U_{D_j}$ for all $j\notin J$.
For $c=1$ the tests at $a(j)$ already follow from $Gf'=Yy'$
and $PY=0$. The additional tests are precisely those indexed by
$E_j$. We need the full row rank assertion only for the small sets $J$.

Each lifted column at a node has $w=r-(s-c)R$ free coordinates by
\eqref{eq:G5}. If $z\le\zeta\nodes$, full row rank in~\eqref{eq:G6}
bounds the candidate pairs by a space of dimension
\[
 e(\kappa-z)-(d-b)(m-z)-(\nodes-z)(s-c)R=(\nodes-z)w-bz .
\]
If $z>\zeta\nodes$, there are at most $b(m-z)$ dimensions for $y$,
and $f$ is determined by~\eqref{eq:G1}. Indeed, using $mb=\nodes r$
and $sR<\zeta(b-r)$,
\[
  (\nodes-z)w-b(m-z)=z(b-r)-(\nodes-z)(s-c)R>0 .
\]

For each $J$ count only lines of candidates with \emph{exactly}
this zero set. There are fewer than $|\K|^{(\nodes-z)w}/(|\K|-1)$
such lines, since scalar multiples of a nonzero pair give the same
test and the zero vector is excluded. At $j\notin J$ a nonzero combination with coefficients
$y(\xi_j)$ of the independent lifted columns is uniform on an
affine fiber of dimension $w$. To see this, condition on all
but one column with a nonzero coefficient. The remaining column is
uniform on a translate of $\ker(G_j|_{U_{D_j}})$, of dimension
$e-sR-(d-cR)=w$. It equals $f(\xi_j)$ with probability
at most $|\K|^{-w}$. Independence between nodes gives a bound of
$|\K|^{-(\nodes-z)w}$ for each line. Summing over the possible $J$
bounds the conditional failure probability by
$2^{\nodes}/(|\K|-1)$.
\subsubsection{From the lists to perfect disclosure}
At a single node the two lists have the same empirical distribution
once the probabilities are realized as multiplicities. Consequently
a permutation implements the change of list at that node.
We enumerate the \emph{entire} laws, including every unsuccessful
entry. Conditioning either list on passing its rank tests could change
a marginal and destroy this permutation. The only deletion will be
a local message rule after the lists are matched. We use a
product of these permutations so that Alice can act on every database
bit simultaneously.
Take $N$ fixed. First make $\nodes$ large enough for bad patterns to
have arbitrarily small probability, then choose a large enough
field. Call a rejection list entry failed if \eqref{eq:G2} fails. Call an
acceptance entry failed if the pattern is bad, $Y$ has deficient
rank, or \eqref{eq:G3} fails. Make each list's failure fraction at most
$\delta/N$ for any prescribed $\delta>0$.

\lead{Physical address space.}
Both distributions are rational, so use equal length lists indexed
by $[M]$ with repetitions. Let $X_j^0(a),X_j^1(a)$ be the labels
of entry $a$ at $j$ and $c(a)$ the acceptance entry's bit. By the
marginal identity there are permutations $\sigma_{j,1}$ with
$X_j^0(\sigma_{j,1}(a))=X_j^1(a)$. Set $\sigma_{j,0}$ to the identity.
At each $(j,w)\in[\nodes ]\times[M]^N$ allocate separate masks and signal
positions as in the block construction. Write $B=M^N$ for the number of blocks.

We again use the two lists of Section~\ref{sec:block}. Bob sends the
local list with label $X_j^0(w_i)$ at that address. If its mask
projection has rank below $b$, he sends $b$ zeros there instead.
Alice at $D$ forms for every $a\in[M]^N$ the block
\[
          \big(j,(\sigma_{j,D_l}(a_l))_{l=1}^N\big)_{j=1}^\nodes  .
\]
These blocks partition the addresses. In block $a$, the label of
Bob at $i$ is $X_j^{D_i}(a_i)$. Alice sends the polynomial list for
this block, subject to the following two rules. If any of the $N$
entries of the corresponding kinds fails, Alice discards the block. She
consults entry $a_l$ of list $D_l$ for every $l$. These failure flags
are public. Bob's suppression rule uses just the physical node and
$w_i$, independently of $D$ and Alice's decisions. The referee knows
both rules.
The fraction of discarded blocks
is at most $N(\delta/N)=\delta$ for every $D$, by a union bound.
On each surviving block, $G_jX_j$ has rank $b$ by~\eqref{eq:G2}
on a zero and by the rank of $Y$ on a one. Thus Bob has suppressed
no columns needed in a surviving block. On a discarded block Alice
is silent. Every unsuppressed message of Bob there has full mask
rank and uses its own masks. Their joint law is therefore independent
of all signals, even if different cells use correlated signals. In
particular, conditioning on the entire signal vector, those messages
are independent of all transcripts of surviving blocks. The latter
have zero visibility on rejection even after any column omissions.

\lead{Omission.}
Let $\theta\in(0,1)$ and $\eps_N=\Pr[\bin(N,p)\ge\theta N]$.
Use the bits $c(a_l)$ even at positions where $D_l=0$. Alice
shortens the block as in the block construction whenever at least $\theta N$
bits are one. The frequency of this event over the full address space
is exactly $\eps_N$. For each $i$ the fraction of addresses both
selected by this rule and having $c(a_i)=0$ is at most
$(1-\theta)\eps_N$, by exchangeability. Indeed summing the
indicators of this joint event over $i$ counts at most
$(1-\theta)N$ unmarked positions on each selected address. The
calculation is over the original product, before discards. A discarded block contributes
no symbols. Put $S=\eps_N R/b$. In units of $Bmb$, the two message
lengths are bounded by
\[
                   d/b-S,\qquad \nodes /m.
\]
For the first bound charge the $mR$ omitted columns on every
selected block, including discarded ones, which send even less.
Use a public order and pad to fixed lengths.

On a one a discarded block loses at most $mb$ independent signal
equations. A surviving shortened block loses none when $c(a_i)=1$,
since $PY=0$. Otherwise it loses at most $mR$ by the omission
argument in Section~\ref{sec:block}. The blocks occupy disjoint signal
coordinates, so the accepting rank is at least
\[
 Bmb-\delta Bmb-(1-\theta)\eps_N BmR
               =Bmb\big[1-\delta-(1-\theta)S\big].
\]

\lead{One outer code.}
Apply Lemma~\ref{lem:outer} with zero pads and secret dimension the
floor of the preceding rank bound. This gives a single linear map into
all signal positions. The fixed lists and ranks persist over the extension.
The referee solves the resulting equations. In detail the referee
undoes the public grouping, eliminates the masks using the actual
retained columns, and applies the left inverse for this input. The
encoding was fixed for all $N2^N$ input pairs after fixing the lists. There are $\nodes dB$ independent uniform mask symbols, including
the cells of discarded blocks. At a zero, privacy for every fixed
signal vector follows block by block with independent masks.
Binary expansion gives a finite uniform bit tape and binary secret.
There is no runtime failure or random choice of lists.

\subsubsection{A first parameter choice}
The two costs before omission are $d/b$ and $\nodes/m$. We perturb
the balanced point so that the second decreases by about half the
saving from omission, while the first increases by the same amount.
We must verify that \eqref{eq:G2} is still dimensionally possible and that
the loss in the number of disclosed symbols is smaller than the saving.
Take
\[
 (\Lambda,g,s)=(101,528,44),\quad p=1/12,\quad
 \theta=17/25,\quad\zeta=1/100,\quad R=\lfloor10^{-6}b\rfloor .
\]
Write $u=1/\alpha$, $v=2-\alpha$, $\tau=2-2u$. The cubic gives
$v=u\tau$ and $\tau/(1-\tau)=1/u^2$. With $N$ fixed put
\[
 \omega=10^{-6}\eps_N,\qquad x=u+u^2\omega/2,\qquad
                           y=\tau x+\omega^2 .
\]
Take $\nodes$ arbitrarily large, $t$ the nearest odd positive integer to
$(x-y)\nodes /\Lambda $, $h=\Lambda t$, $\kappa $ nearest to $\nodes y$ and $m=\kappa+h$.
Then $m/\nodes \to x$, $\kappa/\nodes \to y$ and $S\to\omega$.

\lead{The privacy inequality.}
The limit of $[(\nodes -m)d-(\nodes -\kappa)b]/\nodes ^3$ is
$xy(1-x)-(1-y)(x-y)$. Dividing by $x$ and putting $\chi=y/x$ gives
\[
 f(\chi)-\chi (x-1+\chi/2)^2,\qquad f(\chi)=2\chi -1-\chi^2+\chi^3/4 .
\]
Here $f(\tau)=0$, $\chi=\tau+\omega^2/x$ and $f'>0.9$ on
$[.704,.705]$. Also $|x-1+\chi/2|<.22\omega$. Thus this
limit is bounded below by a positive constant times $\omega^2$.
In particular the required inequality survives rounding once
$\nodes$ is sufficiently large at fixed $N$.

\lead{Other dimension checks.}
The bracket $1.54368901269<\alpha<1.54368901270$ follows by
substitution. For all sufficiently large $\nodes$,
\[
\begin{aligned}
 .6477<m/\nodes <.648,&\qquad .4562<\kappa/\nodes <.4564,\\
 .19148<h/\nodes <.19150,&\qquad .00189<t/\nodes <.00190 .
\end{aligned}
\]
In particular $gt>\nodes$, $h<\kappa $, $\kappa/\nodes -t/\nodes -\zeta>.444>s/(\Lambda-1)$.
We have $.295<d/\nodes ^2<.296$, $.419<e/\nodes ^2<.421$, $r/b=m/\nodes$.
Thus $0<R\le\min(b,d-b,r)$, $sR<\min(r,\zeta(b-r))$,
and in \eqref{eq:G7} the left side exceeds $.418\nodes ^2\cdot .446\nodes$ while
the right side is below $.105\nodes ^2\cdot .648\nodes$.

\lead{The strict saving.}
As $\delta\to0$ and $\nodes \to\infty$ with fields chosen as above,
the ratio bounds just proved tend to
\[
 \frac{\max\{x\chi/(1-\chi)-\omega,\ 1/x\}}{1-.32\omega}.
\]
Indeed $d/b\to xy/(x-y)$. Now $1/x\le\alpha-\omega/2+\omega^2$,
and
\[
 \frac{x\chi}{1-\chi}=\alpha+\frac{\omega}{2}
          +\frac{\omega^2}{(1-\chi)(1-\tau)}
       <\alpha+\frac{\omega}{2}+12\omega^2 .
\]
Since $.5-.32\alpha>.006$ and $0<\omega\le10^{-6}$, the limit is
below $\alpha-.005\omega$. Choose finite parameters to obtain
$\rho\le\alpha-.004\omega$, including the floor in the secret length.
This already gives a strict improvement. We next choose the constants
to improve the rate of this saving and bound the finite resources.

\subsubsection{The exponential rate of the saving}
It remains to estimate how often the omission rule applies.
The marked positions are independent over the uniform product of
addresses, so this is a binomial upper tail. We can improve the
exponential base by moving its two parameters towards the limits
permitted by the rank calculation.
For $0<p<\theta<1$, put
\[
  B(\theta,p)=
        (\theta/p)^\theta
        \left((1-\theta)/(1-p)\right)^{1-\theta}.
\]
Keeping the term at $\lceil\theta N\rceil$ in the binomial sum
and applying Stirling's formula gives
$\eps_N=\Omega(N^{-1/2}B(\theta,p)^{-N})$.
Indeed for $a_N=\lceil\theta N\rceil/N$ we have
$\log B(a_N,p)-\log B(\theta,p)=O_{\theta,p}(1/N)$ for large $N$
by differentiation on a closed interval inside $(0,1)$.
Rounding thus changes the estimate by at most a constant factor. For the choice above,
$B(17/25,1/12)<3$, as is checked by raising to the 25th power.

\panel{\textbf{Refinement.} Put
$p_*=(u-v)v$ and $\theta_*=1-u/2$. For every fixed
$\gamma>B(\theta_*,p_*)=2.8514974047\ldots$ there is a
$c_\gamma>0$ such that for every $N$ the construction gives
$\rho\le\alpha-c_\gamma\gamma^{-N}$.}

\lead{Parameter choices.}
Choose $\theta>\theta_*$ close to $\theta_*$. Take large odd $\Lambda $,
$g=\lfloor \Lambda/(u-v)\rfloor+1$ and
$s=\lfloor(\Lambda-1)(v-(u-v)/\Lambda-2/\sqrt \Lambda)\rfloor$.
Then $p=s/g\to p_*$, and for $\zeta=1/\sqrt \Lambda $ the limiting
load condition holds strictly at $x=u,y=v$. Also $g(u-v)/\Lambda >1$.
Fix these parameters with $B(\theta,p)<\gamma$.

Put $R=\lfloor\eta b\rfloor$ and $\omega=\eta\eps_N$. First consider
the normalized dimensions at $\eta=0$. The load inequality, the
bounds $gt>\nodes$, $h<\kappa$ and the strict upper bounds on $R$
and $sR$ have slack in the limit. For~\eqref{eq:G7}, write
$\lambda=z/\nodes$. At $\eta=0$ the normalized difference between
the two sides at $\lambda=0$ is
\[
       u^2v-\big(uv-(u-v)\big)u=u(u-v)>0.
\]
It remains positive uniformly for $0\le\lambda\le\zeta$ when
$\Lambda$ is large. Thus these inequalities persist for all sufficiently
small fixed $\eta>0$, since $0<\omega\le\eta$.

Three points require separate arguments. First, $R\ge1$ for large
enough $\nodes$ once $\eta>0$ is fixed. Second, the calculation with
$\chi=y/x$ gives slack $\Omega(\omega^2)$ in the dimension condition
for~\eqref{eq:G2}. Third, putting $\mu=1/2-\alpha(1-\theta)>0$,
the limiting ratio is at most
\[
 \frac{\alpha-\omega/2+O(\omega^2)}{1-(1-\theta)\omega}
       =\alpha-\mu\omega+O(\omega^2).
\]
Choose $\eta$ small enough that the error is bounded by $\mu\omega/4$
for $0<\omega\le\eta$. The finite choices below retain a saving of
at least $\mu\omega/2$.

\lead{A constant independent of $N$.}
For fixed $\theta,p$, Stirling's estimate above holds with one
positive constant for all $N\ge1$, decreasing it if necessary for
the finitely many small $N$. Since $B(\theta,p)<\gamma$,
\[
 \inf_{N\ge1}\frac{(\gamma/B(\theta,p))^N}{\sqrt N}>0.
\]
Thus $\mu\eta\eps_N/2\ge c_\gamma\gamma^{-N}$ with a single positive
$c_\gamma$. This proves the asserted uniformity.
\lead{The numerical cutoff.}
To certify the decimal cutoff, bracket $\alpha$ between
$1.54368901269207$ and $1.54368901269208$ by substitution. For $\theta>p$, $B$ increases in $\theta$ and decreases in $p$.
The two derivatives
of $\ln B$ are $\ln(\theta(1-p)/(p(1-\theta)))$ and
$(p-\theta)/(p(1-p))$, respectively. Bound $\theta_*,p_*$ by interval arithmetic and compare $\ln B$
at the two extreme corners with the logarithms of the decimal
endpoints below. Use
$\ln x=2\sum_{j\ge0}y^{2j+1}/(2j+1)$, $y=(x-1)/(x+1)$.
All arguments have $|y|<.78$. After terms $j=0,\ldots,79$ the
absolute error is below $2(.78)^{161}/(161(1-.78^2))$. This gives
$2.8514974047<B(\theta_*,p_*)<2.8514974048$.

\paragraph{Size of the finite construction.}
We make explicit the order of the choices, since allowing parameters to
depend on $N$ affects the length. Fix the constants for $\gamma$ above.
We have $\omega=\eta\eps_N\ge\eta p^N$. Choose $\delta$ a sufficiently
small constant multiple of $\omega$, so its contribution to the
ratio is at most $\mu\omega/8$. Nearest odd rounding changes $t$
by at most one. Thus
\[
 \left|\frac m{\nodes}-x\right|\le\frac{\Lambda+1}{\nodes},
 \qquad \left|\frac\kappa{\nodes}-y\right|\le\frac1{\nodes},
 \qquad |S-\omega|\le\frac1b .
\]
The rank floor costs less than $1/(Bmb)$ in the normalized secret
dimension. The denominators of the ratio estimates stay bounded
away from zero, and the normalized dimension expressions are
polynomials in the scaled parameters. These rounding errors therefore
affect the ratios and the feasibility inequalities by $O_\gamma(1/\nodes)$.
Take
\[
           \nodes=\left\lceil C_\gamma (N+1)/\omega^2\right\rceil
\]
for a sufficiently large constant $C_\gamma$. This preserves the
quadratic slack for~\eqref{eq:G2}, keeps the rounding loss below
$\mu\omega/8$ and bounds the bad-pattern probability by
$\delta/(2N)$. In particular $\nodes\le 2^{O_\gamma(N)}$.

Since $t$ is odd, some $a\le t$ satisfies $t\mid 2^a-1$ (use $a=1$
when $t=1$). Over a binary field of degree divisible by $a$ and size
greater than $gt+1$, take $g$ distinct nonzero $t$th powers as the
$\lambda_l$'s. Each then has $t$ distinct roots. The number of patterns,
subsets and minor tests is at most $2^{\mathrm{poly}(\nodes)}$.
Individual matrix orders and degrees are polynomial in $\nodes$,
including after clearing a constraint determinant by the adjugate
formula. Thus a field of bit size $\mathrm{poly}(\nodes)$, rounded
up to the required multiple of $a$, suffices to choose $G$, to bound
the failure probabilities of the minors in $X,Y$ and to make
$2^{\nodes}/(|\K|-1)$ small enough. Indeed the combined degree and
$2^{\nodes}$ need only be multiplied by $O(N/\delta)$ to make the
additional failure fraction in either list at most $\delta/(2N)$.

For the list length $M$ take a common denominator of the two laws.
The discrete choices have a fixed finite set of denominator factors
depending on $\Lambda,g,s$, each used $O(\nodes)$ times. Every
uniform matrix or lift contributes a power of $|\K|$ with total
exponent polynomial in $\nodes$. Taking the maximum exponent of
each factor and multiplying these powers gives an integer divisible
by every outcome denominator of both laws, without a factor for
the number of outcomes. Thus $\log M\le\mathrm{poly}(\nodes)$, and
$\log(Bmb)=N\log M+\log(mb)\le\mathrm{poly}(\nodes)$.
Lemma~\ref{lem:outer} needs only $O(\log|\K|+N+\log(Bmb))$ bits per
extension symbol, with at most $Bmb$ secret symbols. This proves
$L\le2^{2^{O_\gamma(N)}}$ and finishes Theorem~\ref{th:strict}.
\section{Information-ratio lower bounds and asymptotic optimality}\label{sec:opt}

In Section~\ref{sec:block} the cubic appeared as a condition on the
dimensions of a particular interpolation map. In this section we derive
the same cubic for arbitrary input-dependent message maps. We will use
only the two message spaces at each input and the space of secret forms.

\begin{theorem}\label{th:opt}
Let $C_0=2\cdot10^{14}$. Over every finite field, every perfect
multilinear $\INDEX_N$ protocol of message dimensions $a,b$ and secret
dimension $\ell>0$ satisfies
\[
     \bar\rho=\frac{a+b}{2\ell}\ge\alpha-\frac{C_0}{N}
                       \quad (N\ge1).
\]
For $N\ge2$ the bound can be replaced by
$\max\{1,\alpha-C_0/N\}$. For $N\ge4$ we can further take the
maximum with $9/7$. These inequalities also hold for arbitrary
encoders with linear reconstruction over the field, where the
reconstruction map may depend on the inputs. Furthermore,
\[
        \lim_{N\to\infty}\rho_{\rm ML}^*(N)
          =\lim_{n\to\infty}R_2(n)=\alpha .
\]
\end{theorem}

\paragraph{Proof strategy.}
For a given input, the dimension of the intersection of the two
message spaces can grow upon forgetting the secret coefficients.
The growth is exactly $\ell$ on a one and zero on a zero. We will
condition on successive bits and look for subspaces meeting both
random message spaces in large dimension. A step fixing a one turns
a useful test in the full space into a test after projection. A step
fixing a zero allows us to go back. If the average ratio is too small,
alternating these steps forces an unbounded increase in a quantity
bounded by the message dimensions. The main difficulty is that the
two spaces become dependent when a bit is fixed. We isolate the cost
of this dependence in a lemma before applying it to CDS.

\subsection{An intersection inequality and the converse}\label{sec:low}

\subsubsection{Message spaces and conditioning}
Couple all local inputs by using one common secret and coins. Use the
vector space of field-valued random variables generated by the message
coordinates at all inputs and the secret coordinates, identifying
variables equal almost surely. Write $S$ for the span of the $\ell$
independent uniform secret coordinates, $A_D,B_i$ for the local spans
and $\pi$ for the quotient by $S$. Normalize dimensions by $\ell$,
writing $\dn H=\dim(H)/\ell$. Let $U_D=\pi A_D$ and $V_i=\pi B_i$.

For the rest of the proof assume $N\ge2$. We use databases with at least one zero. Each local message then has a
rejecting partner. Privacy implies $\pi$ is injective on each individual
space, since no nonzero linear form of the secret is constant.
Linear reconstruction and privacy give
\[
    \dn((A_D+B_i)\cap S)=D_i.                       \tag{L1}\label{eq:L1}
\]
This argument allows arbitrary encoding. For linear encoders,
exact reconstruction already implies linear reconstruction by
Section~\ref{sec:pre}.
On a mixed row and an accepting index, \eqref{eq:L1} and individual injectivity
force $a,b\ge\ell$. Indeed the dimension gained by the intersection
after projection is $\ell$ by the dimension formula. This gives the
bound of one. For binary secrets the individual bound also follows
without linearity from~\cite[Theorem~4]{GKW}, since there are both
a nonconstant row and a nonconstant column.

\subsubsection{A four-by-four restriction}\label{sec:graph}
Li and Sun~\cite[Figure~6, Theorem~3 and Section~6]{LS2} determine
the linear capacity of a particular partial predicate to be $7/18$.
We impose privacy also on the missing edges. In the order of their
vertices this gives
\[
 F=\begin{pmatrix}1&0&0&0\\1&1&0&0\\1&1&1&0\\0&0&1&1\end{pmatrix}.
\]
A protocol for $F$ obeys every constraint of their graph. For $N\ge4$,
on inputs $(x,y)$ use row $F(x,\cdot)$, padded with zeros, as
Alice's database and $y$ as Bob's index. In a second execution Bob
uses column $F(\cdot,y)$ as his database and Alice uses index $x$.
The inputs of $F$ permit both local computations. Use independent
secret blocks and coins. On a one both blocks are recovered. On a
zero the product transcript is independent of both. Each party sends
$a+b$ symbols for a secret of dimension $2\ell$. Thus the graph
converse for equal lengths gives
\[
       \frac{2\ell}{2(a+b)}\le\frac7{18},
                  \qquad \rr=\frac{a+b}{2\ell}\ge\frac97 .
\]
Expansion over the prime field, including the uniform coins, preserves
this rate. If full row ranks are required, replace redundant rows
after local row reduction by fresh independent noise known to the
sender. The referee can ignore it. This argument uses linear encoding.

\paragraph{Linear reconstruction alone.}
We give the overlap calculation also for arbitrary encoders, adapting
the path argument of~\cite[Section~2.2, (8)--(9), and Section~6, (51)--(62)]{LS2}.
Use the function spaces above for $F$, with unnormalized dimensions.
For row and column vertices $A_i,B_j$ let $U_v$ be the projected
space of vertex $v$. Its lift to the original message span is unique,
since every vertex has a rejecting neighbor. Write $h(v_1\cdots v_t)$
for the dimension of the common intersection of the $U_v$'s,
$h_{ij}=h(A_iB_j)$ and $T=h(A_2A_3)$.
On an overlap, the difference of the two lifts maps into $S$ and
its image is precisely the intersection of the sum of the two spans
with $S$. Indeed a secret form in the sum is a difference of two
forms with equal projection. By~\eqref{eq:L1} the lifts agree on
a zero and the difference is onto $S$ on a one. Thus $h_{ij}\ge\ell$
on every one. If a zero path joins the endpoints of that one, the
overlap common to the entire path lies in the kernel of the difference,
of dimension $h_{ij}-\ell$.

Apply this observation to the path $A_3,B_4,A_2,B_3$.
Intersect $A_2A_3$, $A_3B_3$, $A_4B_3$, $A_4B_4$ successively,
charging the dimensions of $A_3,B_3,A_4$. This gives
\[
 h_{33}-\ell\ge h(A_2A_3B_3A_4B_4)
              \ge T+h_{33}+h_{43}+h_{44}-2a-b .
\]
For the path $A_2,B_3,A_1,B_2$, first intersect the three accepting
overlaps in $B_1$ and the two in $B_2$. These intersections have
dimensions at least $h_{11}+h_{21}+h_{31}-2b$ and $h_{22}+h_{32}-b$.
Both lie in $U_{A_2}\cap U_{A_3}$. Intersect them there and then
intersect with $U_{A_3}\cap U_{B_3}$ inside $U_{A_3}$. We obtain
\[
 h_{22}-\ell\ge h_{11}+h_{21}+h_{31}+h_{22}+h_{32}+h_{33}-3b-T-a .
\]
Adding the two inequalities cancels $T$ and gives
\[
 3a+4b\ge 2\ell+h_{11}+h_{21}+h_{31}+h_{32}+h_{33}+h_{43}+h_{44}
           \ge9\ell .
\]
 Applying this also to the restriction using the
columns as databases gives $4a+3b\ge9\ell$. Addition proves the same
average bound for INDEX. A single square block $F$ forces the maximum
bound for $n\ge4$, and two disjoint blocks $F,F^{\mathsf T}$ force
the average bound for a worst-case predicate when $n\ge8$.

For $4\le N\le C_0/(\alpha-9/7)\simeq7.75\cdot10^{14}$ the bound
$9/7$ is at least $\alpha-C_0/N$.

\subsubsection{The conditioning experiment}
To obtain the limiting constant we now replace the fixed paths by averages
over many restrictions. We return to dimensions normalized by $\ell$.
The symbol $\beta$ below denotes a slope unrelated to Table~\ref{tab:two}.

Initially the database is uniform among strings with $\lfloor N/2\rfloor$
ones. A state fixes some coordinates and leaves the others uniform at
the remaining weight. Its index is uniform on the set of free coordinates. At a state
this describes two marginal laws. We will specify their coupling
separately for each step.
Both bit values will remain available throughout the argument.

For a chosen bit $v\in\{0,1\}$ take a step by picking a uniform free
coordinate $i$ and making the child state that fixes $D_i=v$.
The remaining index set in that child omits $i$. Two different
statements about averages will be useful.
\begin{itemize}[label=\(\bullet\)]
 \item The average of the child database laws is exactly the parent law.
       Each string has the same number of free coordinates of value $v$.
       The average of the child index laws is also the parent index law,
       since a uniformly chosen coordinate was removed.
 \item To analyze a step, use the \emph{removed} index $i$ and draw $D$
       from its child law. This pair has the original marginals and
       satisfies $D_i=v$ with certainty. Dependence within this pair
       matters for intersections of the two message spaces. The next
       free index, drawn uniformly after removing $i$, is a different
       variable. It is used for the child marginal, never as the
       index of the bit just fixed.
\end{itemize}
\result{In particular, for every fixed subspace $H$ the expected value
of $\dn(A_D\cap H)$ in the children averages to its parent value.
The analogous statement holds for $B_i$ using the child index laws.
These identities persist over any fixed number of steps of one type.}

\subsubsection{A potential for correlated intersections}
A fixed subspace tests whether the two random spaces tend to concentrate
on the same directions. We penalize a test by its dimension, since
otherwise the entire ambient space would always be optimal. Conditioning
on the index lets us choose the test after seeing one space. Our
potential will measure the advantage of this extra choice.
Let $X,Y$ be possibly dependent random subspaces of a finite-dimensional
space over a finite field. Normalize dimensions by the same factor
everywhere. Put $m=\E[\dn X+\dn Y]$. Let $I$ denote a finite
random index such that $Y$ is determined by $I$, and let $X_i$ have
the conditional law of $X$ given $I=i$. Write
\[
 x(W)=\E\dn(X\cap W),\quad y(W)=\E\dn(Y\cap W),\qquad
 \D_\lambda=\max_W\{\lambda(x(W)+y(W))-\dn W\}.
\]
The last quantity is nonnegative and depends only on the marginals.

\begin{lemma}[Intersections under conditioning]\label{lem:potential}
Fix $\lambda>1/2$. Set
$z_0=1/(2\lambda)$ and $c_\lambda=(1+z_0)/2<1$.
For each $0<\eta\le1$ there is a real-valued potential $\Pot(X)$
defined on every marginal law of $X$. If $m\le4$ then
\[
 \begin{aligned}
 |\Pot(X)|&\le C_\lambda/\sqrt\eta,\\
 \E\dn(X\cap Y)&\le \frac{m}{4\lambda}+c_\lambda\D_\lambda+4\eta
            -k_\lambda\eta\Pot(X)^2\\
    &\hspace{32mm}+\E_I\Pot(X_I)-\Pot(X).
 \end{aligned} \tag{L2}\label{eq:L2}
\]
Here $C_\lambda,k_\lambda>0$ depend only on $\lambda$.
The size bound on $\Pot(X)$ alone holds whenever $\E\dn X\le4$.
No size bound on a conditional law is needed to define the increment.
\end{lemma}
\noindent\emph{Proof.}

\subhead{Choosing a finite set of slopes}
The intersection estimate will be tightest at density $z_0$. We take
a finer grid there and charge the coarser intervals farther away to
the quadratic slack in \eqref{eq:L7}.
Set $\kappa=\min\{\lambda,(\lambda-1/2)(c_\lambda-z_0)\}>0$.
Choose a decreasing grid $1=s_0>s_1>\cdots>s_K=0$ with
$K=O_\lambda(\eta^{-1/2})$ such that for each $z\in[s_j,s_{j-1}]$,
\[
            s_{j-1}-s_j\le\eta+\tfrac12\kappa(z-z_0)^2 .       \tag{L3}\label{eq:L3}
\]
One construction divides the region $|z-z_0|\le\sqrt\eta$ into
intervals of length at most $\eta$. In the bands
$2^l\sqrt\eta\le |z-z_0|\le 2^{l+1}\sqrt\eta$, $l\ge0$, use
length at most $\kappa 4^l\eta/2$. Use the minimum number of equal
intervals in each component after clipping to $[0,1]$.
The bound on $K$ follows by summing $O_\lambda(1+2^{-l}/\sqrt\eta)$
over the nonempty bands.

\subhead{Definition of the potential}
For any law of $X$, without a dimension bound, define $D_X(s)=\max_W\{x(W)-s\dn W\}$ and put
\[
   \Pot(X)=\sum_{j=0}^{K-1}
       \left[D_X(s_j)-(1-s_j/z_0)_+\,\E\dn X\right],           \tag{L4}\label{eq:L4}
\]
where $q_+=\max(q,0)$. The subtracted term is linear in the law, so
it cancels in $\E_I\Pot(X_I)-\Pot(X)$.

\subsubsection{Bounding the cost of dependence}
For two subspaces $H,W$ one has
\[
 x(H)+x(W)\le x(H+W)+x(H\cap W).
\]
This follows by taking expectations of the dimension identity and using
$(X\cap H)+(X\cap W)\subseteq X\cap(H+W)$. If $H$ maximizes at
slope $s$ and $W$ at slope $s'<s$, comparison with $H\cap W$ and
$H+W$, respectively, gives
$(s-s')(\dn H-\dn(H\cap W))\le0$. Thus $H\subseteq W$.

Let $W_j$ maximize $x(W)-s_j\dn W$, taking $W_0=0$ and $W_K$ equal
to the ambient space. These are valid choices at the endpoints.
Write $d_j,a_j,b_j$ for the increments of $\dn W,x(W),y(W)$
from $W_{j-1}$ to $W_j$. Each of $a_j,b_j$ belongs to $[0,d_j]$.
When $d_j>0$, optimality at the two endpoints gives
\[
         s_j\le z_j:=a_j/d_j\le s_{j-1}.
\]
For a zero increment put $z_j=s_j$. In particular the sequence $z_j$
is nonincreasing. At every grid point $s$ we have
\[
           D_X(s)=\sum_j d_j(z_j-s)_+ .                         \tag{L5}\label{eq:L5}
\]
Indeed the increments up to a maximizing $W_l$ at $s_l=s$ are
nonnegative in this objective and subsequent increments are nonpositive.

\subhead{The conditional inequality on one interval}
Fix $I=i$ and write $Y_i$ for its subspace and $x_i$ for the conditional
intersection function. Put $L=W_{j-1}$ and $J=L+(Y_i\cap W_j)$.
The increment of $\dn(X_i\cap Y_i\cap W_j)$ from the previous step
is at most $\dn(X_i\cap J)-\dn(X_i\cap L)$, by mapping into the
quotient by $L$. Its conditional expectation is therefore at most
\[
  s_{j-1}(\dn J-\dn L)+
  D_{X_i}(s_{j-1})-\big[x_i(L)-s_{j-1}\dn L\big].
\]
Averaging makes the first dimension difference $b_j$. Since $L$ maximizes
the parent objective, the expectation of the bracket is $D_X(s_{j-1})$.
Summing telescopes the intersections and gives
\[
 \E\dn(X\cap Y)\le
       \sum_j s_{j-1} b_j +\E_I\Pot(X_I)-\Pot(X).              \tag{L6}\label{eq:L6}
\]
\result{The last two terms record the change in the potential when
the index is revealed. This is the step that allows a dependent pair
whose predicate value is fixed in advance.}

\subsubsection{Retaining the quadratic term}
Set $w_j=a_j+b_j$, $c_j=\min\{z_j^2,c_\lambda\}$. The scalar estimate
needed in \eqref{eq:L6} is
\[
 z_j b_j\le \frac{w_j}{4\lambda}
        +c_j(\lambda w_j-d_j)-\kappa w_j(z_j-z_0)^2 .           \tag{L7}\label{eq:L7}
\]
When $c_j=z_j^2$, use $z_j b_j=z_j w_j-z_j^2d_j$. The slack before
subtracting the last term is exactly $\lambda w_j(z_j-z_0)^2$.
When $z_j^2>c_\lambda$ and $w_j>0$, that slack divided by $w_j$ is
at least
\[
 \begin{aligned}
  \frac{1}{4\lambda}+\lambda c_\lambda-z_j
                     +\tfrac12(z_j^2-c_\lambda)
   &=\tfrac12(1-z_j)^2+(\lambda-1/2)(c_\lambda-z_0)\\
   &\ge\kappa(z_j-z_0)^2 .
 \end{aligned}
\]
Here $d_j\ge w_j/2$ and $|z_j-z_0|\le1$. Zero increments give \eqref{eq:L7} directly.

\subhead{Combining the intervals}
The partial sums of $\lambda w_j-d_j$ are at most $\D_\lambda$ by
definition. Since $c_j$ is nonincreasing and nonnegative, summation by
parts bounds $\sum_j c_j(\lambda w_j-d_j)$ by $c_\lambda\D_\lambda$.
Using the mesh condition \eqref{eq:L3} to replace $z_j b_j$ by $s_{j-1}b_j$
costs at most $\eta b_j+\tfrac12\kappa b_j(z_j-z_0)^2$ per interval.
Set $\Var=\sum_j w_j(z_j-z_0)^2$. Since $\sum_j w_j=m\le4$,
\[
 \sum_j s_{j-1} b_j\le
       \frac{m}{4\lambda}+c_\lambda\D_\lambda+4\eta
             -\tfrac12\kappa\Var .                              \tag{L8}\label{eq:L8}
\]

\subhead{Controlling the potential by this same term}
At a grid point $s$, \eqref{eq:L5} expresses each summand in \eqref{eq:L4} as a sum
over $j$ of $d_j$ times
$h_s(z_j)=(z_j-s)_+-(1-s/z_0)_+z_j$.
For $z\ge z_0/2$, $|h_s(z)|\le 2|z-z_0|$ by Lipschitz continuity
and $h_s(z_0)=0$. For $z<z_0/2$, $|h_s(z)|\le z$.
Consequently $|h_s(z)|\le C'_{\lambda} z |z-z_0|$ throughout $[0,1]$.
By Cauchy--Schwarz,
\[
 \sum_j d_j |h_s(z_j)|\le C'_{\lambda}
     \sqrt{\sum_j a_j}\sqrt{\sum_j a_j(z_j-z_0)^2}
       \le 2 C'_{\lambda}\sqrt{\Var}.
\]
Thus $|\Pot(X)|\le C''_{\lambda}\sqrt{\Var/\eta}$.
Since $\Var\le4$, this proves the size assertion in \eqref{eq:L2}.
For the size assertion alone one may take $Y=0$ and use the same
calculation whenever $\E\dn X\le4$. In contrast the second inequality
in~\eqref{eq:L2} uses the joint bound $m\le4$.
Substitute $\Var\ge\eta\Pot(X)^2/(C''_{\lambda})^2$ into \eqref{eq:L8}
and apply \eqref{eq:L6} to finish the proof. \hfill$\square$

\subsubsection{A step that fixes a one}
At any state of the process, write $A,B,U,V$ for the message spaces under
the two marginals. Assume $\rr\le\alpha$, so
$M=(a+b)/\ell=2\rr<4$. Define
\[
 r=\alpha/2,\qquad \beta=r+1/(4r),\qquad
 \delta=1-M/(4r)=1-\rr/\alpha .
\]
The two coefficients are chosen to remove the auxiliary intersection
terms in the one and zero steps, respectively. Substituting
$\beta=(4r^2+1)/(4r)$ into $r=1-1/(4\beta)$ gives
$4r^3-4r^2+2r-1=0$, exactly half the cubic at $2r$. Thus both
identities hold, with $r>1/2$ and $\beta>1$. Write
\[
 \Full=\D_\beta(A,B),\qquad \Noise=\D_r(U,V).
\]
These are maxima of functions of the two marginals. Use $\Full(H)$
and $\Noise(W)$ for the objectives at fixed tests $H,W$.
In both applications of Lemma~\ref{lem:potential}, $X$ is obtained
from $A_D$ by taking images or subspaces and $Y$ likewise from $B_i$.
Hence at every state their dimensions sum to at most $M<4$
pointwise. In particular every child law satisfies the hypothesis
for the uniform potential bound, even after a test has been fixed.

\subhead{The quotient determined by a fixed test}
Fix $H$ in the full space and set $W=\pi H$. Use the coupling from
the conditioning experiment with $D_i=1$. Put $h=\dn H$, $d=\dn W$,
\[
 v=\E[\dn(A\cap H)+\dn(B\cap H)],\qquad
 u=\E[\dn(U\cap W)+\dn(V\cap W)] .
\]
Injectivity on individual spaces gives $u\ge v$. Write $\bar U,\bar V$
for the images in the quotient by $W$. Then
\[
        1\le h-d+u-v+\E\dn(\bar U\cap\bar V).                  \tag{L9}\label{eq:L9}
\]
Indeed the image of the secret in the quotient by $H$ has dimension
$1-(h-d)$ and is in the kernel of the map from $(A+B+H)/H$ onto
$\bar U+\bar V$. If $m=\E[\dn A+\dn B]$, the expected domain dimension
is at most $m-v$ and the expected image dimension is
$m-u-\E\dn(\bar U\cap\bar V)$.

\subhead{Applying the intersection lemma}
Apply \eqref{eq:L2} with $X=\bar U$, $Y=\bar V$, $I=i$, $\lambda=r$.
Write $P$ for the potential of $\bar U$ and $P'$ for its value at
the random child, with $H$ held fixed. The sum of the expected
dimensions is at most $M-u$. Moreover
$\D_r(\bar U,\bar V)\le\Noise+d-ru$ since intersections in the
quotient count increments above $W$. This upper bound is nonnegative,
so we may replace $c_r$ by 1. Equation \eqref{eq:L9} now gives
\[
 1\le h-v+M/(4r)+\Noise-(\beta-1)u
                +4\eta-k_r\eta P^2+\E P'-P .
\]
Using $u\ge v$ and $\Full(H)=\beta v-h$ yields
\[
 \boxed{\displaystyle
 \E P'-P\ge\delta+\Full(H)-\Noise-4\eta+k_r\eta P^2.}           \tag{L10}\label{eq:L10}
\]
The test $H$ need not maximize $\Full$ in a child state.
It remains fixed in forming the quotient and the potential at all
children of this step. In particular each test in the quotient
corresponds to a subspace $W'\supseteq W$ and its objective is
$\Noise(W')-\Noise(W)$.

\subsubsection{A step that fixes a zero}
Now fix a test $W$ in the quotient by the secret. Use the coupling in
the conditioning experiment with $D_i=0$. Define
\[
 A'=A\cap\pi^{-1}W,\quad B'=B\cap\pi^{-1}W,\quad d=\dn W,\quad
 u=\E[\dn A'+\dn B'] .
\]
Both projected spaces are in $W$. Since $\pi$ is injective on $A+B$
on rejection, their intersection has dimension $\dn(A'\cap B')$.
It follows that
\[
                    u-d\le\E\dn(A'\cap B').
\]
Use \eqref{eq:L2} with $X=A'$, $Y=B'$, $I=i$, $\lambda=\beta$.
Here $\D_\beta(A',B')\le\Full$ by inclusion.
With $P$ now the potential of $A'$ and $P'$ its value after this step,
\[
 u-d\le \frac{u}{4\beta}+c_\beta\Full+4\eta-k_\beta\eta P^2+\E P'-P .
\]
Using $r=1-1/(4\beta)$ and $\Noise(W)=ru-d$ gives
\[
 \boxed{\displaystyle
 \E P'-P\ge\Noise(W)-c_\beta\Full-4\eta+k_\beta\eta P^2.}        \tag{L11}\label{eq:L11}
\]
We will use $c_\beta=(1+1/(2\beta))/2=(3-\alpha)/2<0.73$.

\paragraph{How long can the potential keep growing?}
Here is an elementary numerical fact used with both \eqref{eq:L10} and \eqref{eq:L11}.
Suppose that real numbers $p_j$ satisfy
\[
 |p_j|\le C_1/\sqrt{\eta},\qquad
 p_{j+1}-p_j\ge c_1\eta(1+p_j^2),\qquad 0<\eta\le1,
\]
with fixed positive $C_1,c_1$. There can be at most $O_{C_1,c_1}(1/\eta)$
such steps. To see this put $d_j=c_1\eta(1+p_j^2)$. On the interval
$[p_j,p_j+d_j]$ we have $|z|\le|p_j|+c_1(1+C_1^2)$, so
$1+z^2\le C_2(1+p_j^2)$ for a fixed $C_2$. Therefore
\[
   \arctan p_{j+1}-\arctan p_j
   \ge\int_{p_j}^{p_j+d_j}\frac{dz}{1+z^2}
   \ge c_1\eta/C_2 .
\]
The full range of the arctangent has length $\pi$.
This proves the claimed bound even when the starting value is negative.

\result{Keeping $-k_\lambda\eta P^2$ in the intersection lemma is
what limits a run of steps to order $1/\eta$. Merely bounding the
potential by its range would give a weaker rate.}

\subsubsection{Alternating the two types of steps}
We finish the proof of the ratio estimate. It suffices to treat $\delta>0$.
At every state $0\le\Full\le\beta M<5$. A round starts at a state with
$\Full=\phi$. Put
\[
               z=\delta+\phi,\qquad \eta=z/100.
\]
Thus $0<z\le6$. We claim that within $O(1/z)$ steps one can reach a
descendant with $\Full\ge1.1z$, provided enough zeros and ones remain.

\subhead{First choose a state with large $\mathcal R$}
Fix a maximizing test $H$ for $\Full$ at the start. Consider the
random sequence of steps fixing ones. At depth $j$, the average
of $\Full_j(H)$ over all the choices up to this point is $\phi$,
by the marginal identities in the conditioning experiment. Let $p_j=\E P_j$ with $P_j$
the potential in \eqref{eq:L10} for this same $H$ and $\eta$.

Suppose that at all reachable states up to a prescribed depth we have
$\Noise<0.9z$. Average \eqref{eq:L10} at each preceding depth and use
$\E P_j^2\ge p_j^2$. This gives
\[
       p_{j+1}-p_j\ge 0.06z+k_r\eta p_j^2.
\]
The numerical bound in the preceding paragraph and \eqref{eq:L2} limit this to $O(1/z)$ steps.
Thus within that many steps some reachable state has $\Noise\ge0.9z$.
Choose one such state. It may be the starting state.

\subhead{Then choose a state with larger $\mathcal F$}
At the chosen state fix a maximizing test $W$ for $\Noise$. Restart
the random process from here, now fixing zeros. The expected value of
$\Noise_j(W)$ stays at least $0.9z$. Use $p_j$ for the expectation of
the new potential in \eqref{eq:L11}. If $\Full<1.1z$ throughout these descendants,
then averaging \eqref{eq:L11} gives
\[
     p_{j+1}-p_j\ge (0.9-0.73\cdot1.1-0.04)z+k_\beta\eta p_j^2.
\]
The coefficient of $z$ is $0.057>0$. Again, some reachable state has
$\Full\ge1.1z$ within $O(1/z)$ steps. This completes a round. The averages in
each search are taken over its entire tree at a fixed depth. We select
a descendant only after this averaging argument. We never condition a
parent average on having found a favorable path.

\subhead{Counting the available steps}
Let $C_3/z$ bound both searches together, including integer rounding.
The next value of $z$ is at least $1.1$ times the previous one. The
total number of steps needed, including the maximum search depth of the
last round, is bounded by
\[
         \sum_{j\ge0}\frac{C_3}{\delta\,(1.1)^j}
              =\frac{11C_3}{\delta}.
\]
If $\lfloor N/2\rfloor>11C_3/\delta$, both bit values remain available
throughout every search. We could then make $z$ exceed 6, a contradiction.
Hence $\delta=O(1/N)$, giving $\rr\ge\alpha-C_0/N$. The case $N=1$ is immediate for $C_0\ge\alpha$.

\paragraph{An explicit constant.}
For both slopes we have $.45<z_0<.65$ and $\kappa>.04$. The grid has
$K\le210/\sqrt\eta$ intervals. Indeed each nonempty band on each side
uses at most $51\cdot 2^{-l}/\sqrt\eta$ intervals, and the center uses
at most $3/\sqrt\eta$. The two bounds on $h_s$ allow $C'_\lambda=10$,
so $C''_\lambda=4200$, $C_\lambda=8400$ and $k_\lambda=10^{-9}$ work.
In the arctangent estimate use $C_1=8400$, $c_1=10^{-9}$ and $C_2=3$,
since $d_j<.071$. Either search takes at most
$\lceil3\pi\,10^9/\eta\rceil$ steps. Thus $C_3=3\cdot10^{12}$ suffices
and $\delta\le 11C_3/\lfloor N/2\rfloor$ for $N\ge2$. This gives the
stated $C_0$, since $\lfloor N/2\rfloor\ge N/3$ and
$33\alpha C_3<2\cdot10^{14}$. \hfill$\square$

\subsection{Taking the limit}\label{sec:limit}
Since $\rho\ge\bar\rho$, the bound just proved gives
$\liminf_N\rho_{\rm ML}^*(N)\ge\alpha$. For predicates on $[n]^2$,
let $m=\lfloor\log n\rfloor$ for $n\ge2$. Put all $2^m$ rows and
$m$ columns of $\INDEX_m$ in an $n$ by $n$ table and fill the other
entries with zeros. Restriction of any protocol to this submatrix
preserves its guarantees, so $R_2(n)\ge\alpha-C_0/m$. The denominator
here is $m$, even though the upper bound for this domain uses an
$n$-bit database.

For every fixed $\eps>0$, Theorem~\ref{th:two} bounds both upper limits
by $\alpha+\eps$. This proves Theorem~\ref{th:opt}. At each finite $N$
the upper bound of Theorem~\ref{th:strict} is strictly smaller than
$\alpha$. The converse leaves room for this saving.

\subsection{Two consequences for short secrets}\label{sec:shortlb}
We give bounds illustrating how a restriction on the length enters the
converse. The first counts field coordinates even if the field grows.
The second exploits the average in Theorem~\ref{th:opt}. For the first
we separate databases by polynomials in the entries of one message
matrix. For the second we fix the way some secret forms are recovered,
then remove these forms to obtain a protocol with a smaller average
ratio on a subproblem.

For comparison, the one-way bound of~\cite[Theorem~2 and Section~5]{GKW}
already gives a square-root bound in bits for binary linear
reconstruction at constant ratio. Its sampling argument over $K$
gives $N=O_c(\ell^2w)$ for $w=\log|K|$. Indeed publicly sample
$a+b+1$ independent uniform secrets and tapes. Alice sends her
messages on these samples. Bob computes his own and checks whether
one linear map gives all sampled secrets. On a one there is always
such a map. On a zero the probability for each fixed map is
$|K|^{-\ell(a+b+1)}$ by joint privacy. There are at most
$|K|^{\ell(a+b)}$ maps. This gives a one-sided protocol costing
$\lceil a(a+b+1)w\rceil$ bits, whereas one-way INDEX costs
$\Omega(N)$ bits.\footnote{For a uniform database the conditional
entropy of each bit given the message and public coins is at most
$H_2(1/4)$, since its average decoding error is at most $1/4$.
Subadditivity then bounds the message length below by
$N(1-H_2(1/4))$. Here $H_2$ is binary entropy.}
The first bound below removes $w$ even for growing fields.

\begin{proposition}\label{prop:shortlb}
For a perfect multilinear $\INDEX_N$ protocol over a finite field let $a,b\le c\ell$ for fixed $c$ and put
$\sigma=(\bar\rho-\alpha)_+$. Then
\[
    N=O_c(\ell^2),\qquad N=O_c\big((1+\sigma\ell)L\big).
\]
In particular $\bar\rho\le\alpha$ requires $L=\Omega(N)$.
\end{proposition}
\begin{proof}
The proof uses the triangular product argument for zero patterns
of R\'onyai, Babai and Ganapathy~\cite[proof of Theorem~1.1]{RBG01}.
For related counts in secret sharing, Beimel and
Farr\`as~\cite[proof of Theorem~3.10]{BF20} use representable matroids
and Nir~\cite[Section~7, Lemmas~7.8 and~7.9]{Nir26} uses simultaneous
rank tests for span programs. We count only the entries in Alice's matrix. To avoid a degree loss, we use the
\emph{order} of vanishing at a rank drop and attach a space of
low-degree multiples to each product.

For the first inequality restrict to $D_N=0$. In a complement of $S$
write each space as a graph over its projection. Project this complement
generically to dimension $a+b$, preserving each of the finitely many
pair sums of projected spaces injectively, and retain the secret components.
This is possible after scalar extension by one nonzero minor per sum. It
preserves the ranks of both the projected and full sums. With zero rows
allowed, an Alice matrix now has $d_0=a(a+b+\ell)$ entries.

Write $t=N-1$ and suppose $t\ge1$. Among the $t$ free coordinates choose
at least $2^{(1-H_2(1/4))t}$ strings of mutual distance at least $t/4$
by greedily deleting Hamming balls. Here $H_2$ is binary entropy and
$\sum_{j\le t/4}\binom tj\le2^{tH_2(1/4)}$ by the binomial theorem.
At each string record the two ranks, full and projected, at each free
address. Order the strings by decreasing sum of these ranks. At a point
take the polynomial $P$ in the $d_0$ entries given by the product of one
nonzero maximal rank minor for each rank, of degree at most $2at$ in total.
At a later point the sum of absolute rank changes is at least $t\ell/4$
by \eqref{eq:L1}. At least half comes from decreases. A size-$r$ minor has order
at least $(r-r')_+$ at a rank-$r'$ matrix by multilinearity of the
determinant. Thus $P$ vanishes to order at least $m=\lceil t\ell/8\rceil$
at each later point. In detail the two ranks at each position
differ by $\ell D_i$, so a differing bit contributes at least $\ell$
to the sum of absolute changes. In expanding an $r$-minor about a
rank-$r'$ point, any term using more than $r'$ unchanged rows is
zero. Each minor has degree at most $a$ since only Alice's rows vary.
These order statements use the translated polynomial, as in
\cite[Section~2]{DKSS13}, also in small characteristic.

Let $\mathcal U$ be the polynomials of degree $<m$. The spaces
$P\mathcal U$ are in direct sum. In a nonzero relation take the last
point with nonzero multiplier. Its term has order less than $m$ there
and every previous term has order at least $m$. Consequently the number
of points is at most
\[
 \binom{d_0+2at+m-1}{d_0}\bigg/\binom{d_0+m-1}{d_0}
 \le(1+2at/m)^{d_0}\le(1+16c)^{d_0},
\]
which proves the first assertion.

For the second, assume $N\ge2$, fix $D_1=1$ and omit the all-ones database. For $1\le j\le d$
decompose predetermined independent secret forms $s_j=u_j+v_j$ with
$u_j\in A_D$ and $v_j\in B_1$, where $1\le d\le\ell$. At least
$2^{N-2-bdw}$ rows have the same $v_j$'s. Their $u_j$'s span a fixed
$d$-space $H$ disjoint from $S$, by injectivity on $B_1$ and $A_D$.
Quotient by $H$. Since every retained pair sum contains $H$, its
intersection with the image of $S$ is exactly the image of its old
intersection. Alice's dimension has decreased by $d$. More precisely
$(A_D+B_i+H)\cap(S+H)=((A_D+B_i)\cap S)+H$ since
$H\subseteq A_D$. Thus projection through this quotient preserves
both types of input constraints without changing the secret dimension.

If all patterns on $m$ positions occur, choosing one row per pattern
realizes \eqref{eq:L1} with dimensions $\ell,a-d,b$ there, so
$m\le 2C_0\ell/(d-2\sigma\ell)$ when the denominator is positive.
Indeed every such free index has a rejecting partner in the selected
rows, and for $m\ge2$ the fixed-weight rows used in the converse do
as well. Thus the same subspace argument applies after the quotient.
Such a set of positions is said to be \emph{shattered}. Take $m$
maximal, with $m=0$ allowed. The Sauer--Shelah
lemma~\cite[Theorem~1]{Sau72} bounds the size of this family by
$\sum_{j\le m}\binom Nj$. Indeed split on the last bit. The union of the
two projected families shatters at most $m$ positions. Their
intersection shatters at most $m-1$, since we can restore the last
position with either value. Induct using Pascal's identity.
For $\sigma<1/4$ and $\ell\ge4$ take $d=\lceil2\sigma\ell\rceil+1$.
Either $2C_0\ell>N/4$ or
$N-2-bdw\le H_2(1/4)N$. In the first case $N=O(\ell)$.
In the second $d\le 2\sigma\ell+2$ and $b\le c\ell$ give
$N=O_c((1+\sigma\ell)L)$. For bounded $\ell$ or
$\sigma\ge1/4$ use the first bound. Finally $a+b\le2\alpha\ell$ already
implies the fixed cap $2\alpha$.
\end{proof}

\section{Multilinear \texorpdfstring{$k$}{k}-server CDS}\label{sec:many}
Let $k\ge3$, $d=k-1$ and $N=n^d$. A two-server protocol takes the
whole index as one input. In distributed INDEX no server has this input.
We explain first how to implement the index computation by a sequence
of shifts, one per address coordinate. The protocol is simultaneous.
The sequence describes the referee's calculation.

\paragraph{Earlier ways to split an index.}
For a single bit, the square-root bounds
of~\cite[Corollary~6.13]{BFMP17} and~\cite[Theorem~4.2]{BP18}
are of order $\sqrt N$ for fixed $k$. In particular the latter
theorem permits a first alphabet of size $2^N$. Other tradeoffs
are possible with low-degree reconstruction. Beimel, Othman and
Peter~\cite[Corollary~4.5 and Theorem~6.4]{BOP21} give a one-bit
lower bound of $\Omega(n^{(k-1)/(D+1)}/k)$ for almost all predicates
at degree $D$ and a quadratic construction of message size
$O(n^{(k-1)/3})$ for the array problem. Beimel, Farr\`as and
Lasri~\cite[Theorem~3.6 and Corollary~3.7]{BFL23} use sparse
matching vectors to bound the reconstruction degree for two servers.

Liu, Vaikuntanathan and Wee~\cite[Theorem~3.1, Figure~1 and
Theorem~6.1]{LVW18} use PSM to produce the shifted query and mask
pairing for a structured PIR encoding, obtaining
$2^{O(\sqrt{\log N\log\log N})}$ communication for one bit when
$1\le d\le\log N$ in their split-index formulation. The matching-vector protocol of~\cite[Theorem~7.8,
Protocol~7.9 and Theorem~7.10, April 2026]{ABL} uses decomposability
of the address vectors. Ragavan~\cite[Theorem~10.15 and
Corollary~10.19(a)]{Rag26} obtains total communication
$O(d^3)2^{O((\log m)^2)}$ for a secret bit and an $m$-bit address
partitioned among $d$ holders. For $n\ge2$ one can pad each axis
to take $m=d\lceil\log n\rceil$. See also Corollary~10.19(b)
there for the truth-table reduction to general predicates.
Our transformation applies to
arbitrary multilinear base messages. The parameter we will control
is the number of coordinates needed at both ends per secret symbol.

\subsection{What must pass between the two endpoints?}\label{sec:transfer}
Consider first $k=3$. Bob knows $x_1$ and the new server knows $x_2$.
Identify the addresses with $\mathbb Z_n$. Make $n$ copies of the
two-server protocol. In copy $g$, Bob uses $(x_1,g)$ as his index.
The new server can route copy $g$ to copy $g+x_2$ by supplying
differences between two arrays of random vectors. At position $b$
Alice uses the table $(u,v)\mapsto D(u,b-v)$. With $b=g+x_2$ the
paired copies therefore test $D(x_1,x_2)$, even though Alice cannot
tell which copies will be paired. The new server
must pay for every coordinate moved in this way. If some of the
secret or mask coordinates are used at only one end, they can stay
there. This distinction will determine the choice of the base protocol.

\begin{lemma}[State transfer]\label{lem:transfer}
Suppose a multilinear $\INDEX_N$ protocol has secret dimension $\ell_0$,
length $L_0$, table cost $a$ and index cost $b'$ in field symbols.
Write $A_D$ for Alice's table message and $B_i$ for Bob's index message.
Let $\mathsf X$ and $P$ be fixed linear functions of the secret and coins,
independent of the inputs, with $\mathsf X$ of dimension $h$. Suppose the
table and index messages have the forms
\[
      A_D(\mathsf X,P),\ B_i(\mathsf X) \qquad\text{or}\qquad
      A_D(\mathsf X),\ B_i(\mathsf X,P),
\]
with the indicated maps linear at fixed inputs. The maps act on
the full ambient spaces of their arguments. There is a protocol
for $\DIND_{n,k}$ with secret length $n^{k-2}L_0$ and costs
$n^{k-2}(a,b',h,\ldots,h)$. After balancing, the parameters are
\begin{equation}
\begin{array}{c|cc}
 & L &\rho\\ \hline
 \DIND_{n,k} & d n^{k-2} L_0 &
 \max\{a,(b'+(k-2)h)/d\}/\ell_0\\
 f:[n]^k\to\{0,1\} & k n^{k-2}L_0 &
 (a+b'+(k-2)h)/(k\ell_0).
\end{array}\tag{T}\label{eq:transfer}
\end{equation}
\end{lemma}
\begin{proof}
There is no independence assumption on $\mathsf X$ and $P$.
If a factorization initially specifies a map only on attainable
states, these form a linear subspace, since the state is a linear
image of the secret and coins. Fix a public linear extension by
setting the map to zero on a chosen complement. The same applies
to maps of the joint state $(\mathsf X,P)$. This lets the endpoint
maps act on fresh uniform states, while preserving their values on
every genuine base execution.

We start with the case in which only the table map uses $P$.
Let $d=k-1$. The address is $x=(x_1,\ldots,x_d)$, with $x_j\in\mathbb Z_n$, and $G=\mathbb
Z_n^{d-1}$ indexes the suffix. Split the secret into blocks indexed by
$b\in G$ and use independent coins for the base copies. At the table end put $(\mathsf X_d(b),P_b)$ equal to these copies. For $1\le
j<d$, take $\mathsf X_j(g)$ independent uniform $h$-vectors for all $g\in G$. The first address holder, the
other address holders and the table sender respectively send
\[
 \begin{aligned}
 &B_{(x_1,g)}(\mathsf X_1(g)) &&(g\in G),\\
 &K_j(g)=\mathsf X_j(g+\iota_j x_j)-\mathsf X_{j-1}(g)
                     &&(2\le j\le d,\ g\in G),\\
 &A_{D^b}(\mathsf X_d(b),P_b),\qquad D^b(u,v)=D(u,b-v)&& (b\in G).
 \end{aligned}
\]
Here $\iota_j$ inserts an element in the corresponding suffix coordinate.

For each $g$, sum the differences along its path, ending at $b=g+(x_2,\ldots,x_d)$. Apply the linear
index map to the sum and add the result to the first message at $g$. This gives exactly the base
messages at $b$ for bit $D^b(x_1,g)=D(x)$. If the index map is $B_i(\mathsf X,P)$ and the table map is
$A_D(\mathsf X)$, place the base copies at $\mathsf X_1(g)$ and use fresh uniform vectors at all other layers. Send
$B_{(x_1,g)}(\mathsf X_1(g),P_g)$ and $A_{D^b}(\mathsf X_d(b))$ at the ends, with the same intermediate differences.
Subtract the table map of the summed differences at $b$ to obtain the base messages at $g$. In both
directions the known path permutation specifies the order of the decoded secret blocks.

\lead{Exactness and balancing.}
Fix any secret and condition on all genuine base copies, including
their tapes, node signals and any extra signals determined by the
encoding. Even when $\mathsf X$ and $P$ are correlated, the remaining
states are independent uniform vectors in their full ambient spaces.
Given the differences
we recover the fresh states uniquely, solving backwards from the table
end in the first case and forwards from the index end in the second.
Every layer is a permutation of $G$. Thus the difference map is a
bijection, and all differences are jointly uniform independently of
the base copies. For either orientation a simulator on a zero
samples the joint base transcripts on the paired inputs, using
independent simulations for the blocks. It samples all differences
independently and undoes the stated endpoint correction. This is
a reversible transformation with the inputs known, so it produces
the entire transcript law. On a one the forward transformation
recovers every block for every tape. All operations are linear at
fixed inputs.

Every endpoint uses $n^{k-2}$ base messages, while every intermediate
server sends $n^{k-2}$ differences of length $h$. Applying
Lemma~\ref{lem:rotate} to these costs gives~\eqref{eq:transfer}.
Without rotation the cost per secret symbol is
$\max(a,b',h)/\ell_0$ for $k\ge3$. Before rotating there are
$n^{k-2}$ base tapes and $(k-2)hn^{k-2}$ additional independent uniform
field symbols. These counts include all intermediate messages and coins.

\end{proof}

\paragraph{A general bound.}
For any two-server multilinear protocol one may take $\mathsf X$ to be the secret and all
coins. If necessary, first restrict the coins to a generic linear image
of $a+b'$ fresh coins. For each input pair this preserves the full
joint mask image by a maximal minor. The product over $N2^N$ pairs
gives a common choice in a field of bit size $O(w+N+\log(a+b'+1))$.
The original rank criteria hold over the extension. Thus
$h\le\ell_0+a+b'$ always suffices, with $L_0$ computed over the resulting
field. We will obtain smaller values by distinguishing the coordinates
that only one endpoint uses.

\subsection{Applying state transfer to the packed constructions}\label{sec:manypoly}

We spell out the messages for the decoder and packed Reed--Muller
protocols. This also explains which tables must be transferred. Call
the database holder Alice and the first address holder Bob. As above
let $G=\mathbb Z_n^{d-1}$, and, for $a\ge2$, let
$\delta_a=\iota_a x_a$ have $x_a$ in position $a-1$ of the suffix and zeros
elsewhere. Alice can compute all the databases $D^b$ and Bob can
compute all the virtual indices $i_g$ given by
\[
 D^b(u,v)=D(u,b-v),\qquad i_g=(x_1,g)\qquad(b,g\in G).
\]
If $b=g+\sum_{a=2}^d\delta_a$, then $D^b(i_g)=D(x)$.
The referee knows how to pair the labels $g$ and $b$. No sender
needs to know the pairing.

Take either Protocol~\ref{prot:ldc} with $p=1$ or
Protocol~\ref{prot:packed} with its given $p$. Write $H=|\Omega|$.
For the latter use $q$ for the number of nodes, so the degree bound
is $q-p$ and $d$ continues to denote the number of address holders.
A pair of indices $(a,j)$ on $R$ or $U$ denotes layer $a$ and query
number $j$. Layer one has exactly the tables of the two-server
protocol for each $g$. Each additional layer has a fresh copy of
the entire state $(R,U)$.

\begin{cdsprotocol}{prot:distributed}{Distributed INDEX from local decoding or packed interpolation}{Distributed INDEX by state transfer}
\lead{Inputs and public data.}
Alice holds $D$. Address holder $a$ holds $x_a\in\mathbb Z_n$ for
$a\in[d]$, with Bob in role one. The referee knows $D,x$. Use the
public encoder and queries of the chosen two-server protocol.
\lead{Secret.} All servers know $S=(S_1,\ldots,S_p)\in(K^{G\times\Omega})^p$.
\lead{Common randomness.}
For $a\in[d]$, $j\in[q]$ take independent uniform tables
$R_{a,j},U_{a,j}\in K^{G\times\Omega}$, except that
$R_{1,j}=S_j$ for $j\le p$.
\lead{Alice's message.} Compute $c_b=\Enc(D^b)$ for each $b\in G$. Send
\[
 A_j(b,z)=c_b(z)R_{d,j}(b,z)+U_{d,j}(b,z)
 \qquad(j\in[q],\ b\in G,\ z\in\Omega).
\]
\lead{Bob's message.}
For $g\in G$, $r\in\Omega$, put $z_j=\pi_{i_g,j}(r)$ and
$u_j=U_{1,j}(g,z_j)$. Send $Z_j(g,r)$ for $j>p$ and $W(g,r)$.
For Protocol~\ref{prot:ldc} use
\[
 Z_j(g,r)=S_1(g,r)-R_{1,j}(g,z_j),\qquad
 W(g,r)=\sum_j\lambda_{i_g,j}(r)u_j .
\]
For Protocol~\ref{prot:packed} interpolate $G_{g,r}$ of degree below
$p$ with $G_{g,r}(t_j)=S_j(g,z_j)$ for $j\le p$, and use
\[
 Z_j(g,r)=G_{g,r}(t_j)-R_{1,j}(g,z_j),\qquad
 W(g,r)=\Jp\big((u_j)_{j=1}^q\big).
\]
In either case set $Z_j=0$ publicly for $j\le p$.
\lead{Message of address holder $a$, $2\le a\le d$.}
For every $b,z,j$ send
\[
 \begin{aligned}
 \Delta R_{a,j}(b,z)&=R_{a,j}(b+\delta_a,z)-R_{a-1,j}(b,z),\\
 \Delta U_{a,j}(b,z)&=U_{a,j}(b+\delta_a,z)-U_{a-1,j}(b,z).
 \end{aligned}
\]
\lead{Reconstruction.}
Return $\bot$ if $D(x)=0$. Otherwise, for each $g$, put $b_1=g$,
$b_a=b_{a-1}+\delta_a$ for $2\le a\le d$, and $b=b_d$. Form
\[
 A'_j(g,z)=A_j(b,z)-
   \sum_{a=2}^d\big(c_b(z)\Delta R_{a,j}(b_{a-1},z)
                        +\Delta U_{a,j}(b_{a-1},z)\big).
\]
Run the chosen two-server reconstruction with inputs $D^b,i_g$,
Alice's tables $A'_j(g,\cdot)$ and Bob's $Z,W$ at $g$. Return all
secret blocks in order of $g$.
\end{cdsprotocol}

\paragraph{Correctness.}
The summed differences telescope. Thus
$A'_j(g,z)=c_b(z)R_{1,j}(g,z)+U_{1,j}(g,z)$. In particular the
corrected answer at $z_j$ is $A'_j(g,z_j)+c_b(z_j)Z_j(g,r)$, just
as in the two-server protocol. Since $D^b(i_g)=D(x)$, on a one we
recover the entire block indexed by $g$.

\paragraph{Perfect joint privacy.}
Fix $D,x$ with $D(x)=0$. Given the first layer, the fresh layers
are in bijection with the transmitted differences, by solving
successively along each path. These differences are uniform and
independent of the first layer. We can simulate each block
$(A',Z,W)$ at $g$ by Proposition~\ref{prop:perm} or
Proposition~\ref{prop:line} with independent coins, sample the
differences independently and invert the displayed formula for $A'$.
The paths permute $G$ at each layer, so this determines all of Alice's
entries. The simulation proves privacy of the whole transcript.

\paragraph{Linearity and cost.}
All shifts, differences and two-server maps are linear in the secret
and coins at fixed inputs. Put $H'=|G|H=n^{k-2}H$. The secret has
$pH'$ symbols and the common randomness has $(2dq-p)H'$ symbols.
Alice and Bob each send $qH'$ symbols, and each remaining address
holder sends $2qH'$. For $d=1$ the group has one element and the
sums are empty, giving exactly the original two-server messages.

For the more general operators of Section~\ref{sec:short} we may
also use the first version of Lemma~\ref{lem:extract}. The state to
be transferred is again $(R,U)$ and Bob can keep the secret at
the first layer. We now give the balanced costs for both cases.

\begin{corollary}\label{cor:poly}
For fixed $k\ge3$, $\theta\in\{1/2,1\}$ as in Theorem~\ref{th:poly}, and
$C_0>\theta$, let $L_0\le N^{C_0}$ and
$\rho_0=O_{C_0}((\log N)^{\theta/(2(C_0-\theta))})$ be the parameters of
that theorem. Then
\[
\begin{array}{c|cc}
 &L&\rho\\ \hline
 \DIND_{n,k}&d N^{1-1/d}L_0&(2-1/d)\rho_0\\
 f:[n]^k\to\{0,1\}&k N^{1-1/d}L_0&(2-2/k)\rho_0 .
\end{array}
\]
The same multipliers hold for Proposition~\ref{prop:ldc}, the
line construction in Proposition~\ref{prop:line}, Theorem~\ref{th:packed}
and the ratio-three construction in Theorem~\ref{th:poly}.
\end{corollary}
\begin{proof}
For Protocol~\ref{prot:distributed} the preceding counts give
$a=b'=M=qH$ and state dimension $2M$. For the uneven queries of
Proposition~\ref{prop:ldc} and the general operators in~\eqref{eq:messages},
apply Lemma~\ref{lem:transfer} with state $(R,U)$ of $2M$ symbols
and $P=S$ at the index endpoint. Again $a=b'=M$. The mean address cost
is $(1+2(k-2))M/d$ and the mean over all roles is $(2+2(k-2))M/k$.
Divide by the base secret dimension to get the claimed bounds.
\end{proof}
In particular for any $C>\theta+1-1/d$ one may achieve $L\le N^C$
with exponent $\theta/(2(C-1+1/d-\theta))$ in the logarithm for fixed
$k$. Indeed in the dimension estimate of Section~\ref{sec:single} the
constant $B_0$ can leave a factor $k$ to spare at $C_0=C-1+1/d$.

\subsection{Reducing the state at constant information ratio}\label{sec:smallstate}
The cost in~\eqref{eq:transfer} has a term $(k-2)h$. It can therefore
be worthwhile to increase a two-server message if this lets us keep more
of the signals at one endpoint. We give two choices of parameters.
The first saves more on the sum of the endpoint costs. The second
saves more on the intermediate state per secret symbol.

\begin{theorem}\label{th:multi}
Fix $k\ge3$, put $d=k-1$, $N=n^d$. For every $f:[n]^k\to\{0,1\}$ there
are binary multilinear protocols with each of the following maximum ratios
at length $2^{O_k(N)}$. The two bounds are
\[
       r_{k,1}=\frac{88k-83}{28k},\qquad
       r_{k,2}=3-\frac{5}{2k}.
\]
For fixed $\eps>0$, ratio $r_{k,1}+\eps$ suffices at length
$N^{O_{k,\eps}((\log\log N)^2)}$, and $r_{k,2}+\eps$ suffices at length
$N^{O_{k,\eps}(\log\log N)}$.
For $\DIND_{n,k}$ with a fixed database holder the corresponding
bounds in the same order are
\[
 \frac{44+88(k-2)}{28(k-1)},\quad 3-\frac{3}{2(k-1)}
 \quad\text{and}\quad
 \frac{49+88(k-2)}{28(k-1)}+\eps,\quad
 3-\frac{1}{k-1}+\eps .
\]
\end{theorem}
Taking the better of the two protocols gives
\[
   \rho_k\le\min\left\{\frac{88k-83}{28k},\,3-\frac{5}{2k}\right\}
\]
for arbitrary predicates, where $\rho_k$ denotes the maximum ratio
of the chosen protocol. The first ratio is smaller for $k=3$ and the
second for $k\ge4$, since their difference is $(4k-13)/(28k)$. Both are smaller than
$4-2/k$ of Applebaum and Arkis~\cite[Corollary~3.10]{AA}.

\paragraph{Choosing the two blocks.}
Each row lists the dimensions $(s_0,a_0,b_0,h_0,m_0)$ before the
common address multiplicity is applied. For the exponential-length protocols the table
holder uses the polynomial message. In the shorter versions the table
holder uses the local message.
\begin{center}
\begin{tabular}{lrrrrr}
\toprule
Nodes&Secret&Polynomial&Local&State&Masks\\ \midrule
Eleven&28&49&44&88&77\\
Three&2&4&3&6&6\\ \bottomrule
\end{tabular}
\end{center}

For example, with three nodes we pay $(4+3)/2$ per secret symbol for
the two endpoints together and $6/2$ for each intermediate server.
With eleven nodes the corresponding costs are $93/28$ and $88/28$.
We start with the three-node block, in which every signal can stay
at one end.

\subsubsection{Three nodes and two extra signals}
Take three distinct nodes $\xi_j\in\F_4$. Each node uses two independent masks. The polynomial
sender transmits four columns indexed by a basis of pairs $p=(p_1,p_2)$ of degree $<2$. The masks
have coefficients $p(\xi_j)$, and the two extra secret symbols have coefficients
\[
                   ([T]p_1,\ [T]p_2-[1]p_1).
\]
Here $[1]$ means constant coefficient. The index sender transmits one local column $(1,w_i)^{\mathsf
T}$ per node $(j,w)$ with $w\in\F_4^N$. Group at the table sender by $w=u+\xi_j(\boldsymbol1-D)$,
with two secret symbols per $u$. Write $z=u_i$.

On rejection a mask cancellation implies $p_2=(z+T)p_1$ at three points, hence identically. Thus
$p_1$ is constant and the secret coefficients vanish. On acceptance cancellations include
$p=(a+bT,z(a+bT))$. The coefficient pairs $(b,zb-a)$ span both secret coordinates. The shared state
here consists of six masks only. In fact the local projection has
rank three and the polynomial mask projection has rank four. On
rejection they have a one-dimensional intersection, giving full and
mask ranks $(6,6)$. On acceptance the intersection of projections
has dimension two and $(a,b)\mapsto(b,zb-a)$ is invertible, giving
ranks $(7,5)$.

This is already a two-server CDS. At fixed local inputs the transmitted
columns are linear forms in the masks and secret. For each node, addition
of $\xi_j(\boldsymbol1-D)$ is a permutation of the addresses. Hence the
local cancellations recover all independent blocks when $D_i=1$, and
the joint mask image covers the signal image when $D_i=0$.

\paragraph{Why use more nodes?}
We would like to make the endpoint sum smaller, particularly when
there is just one intermediate server. We return to the polynomial
block of Section~\ref{sec:block}. This time the multiplication map $G$
will be injective with a nontrivial complement. We use one extra signal
per dimension of the complement. These signals will enforce independence
on acceptance without increasing the state passed between the endpoints.

\subsubsection{Separating 17 secret coordinates}
Work over a sufficiently large finite field $\K$ of characteristic two. A transmitted column
specifies a scalar product with the underlying variables. At each of eleven distinct nodes $\xi_j$
use seven independent mask symbols and one secret symbol. There are 17 further secret symbols used
only by the polynomial sender.

\sect{The matrices}
Order the eight coefficients as $(y_1,y_2,y_3,y_4,s,v_1,v_2,v_3)$ with $s$ the secret coordinate. At
$T=\xi_j$ let the invertible lower unitriangular matrix $F_j$ map these coefficients to
\[
 \left(\begin{array}{c}
 y_1\\ y_2+T y_1\\ y_3+T^2 y_1\\ y_4+T^3 y_1\\
 s+u_j y\\ v_1+T^3(y_2+s)\\ v_2+T^3(y_3+v_1)\\ v_3+T^3(y_4+v_2)
 \end{array}\right),\qquad y=(y_1,y_2,y_3,y_4)^{\mathsf T}.
\]
Take $u_j=0$ on the first four nodes, then $u_j=e_1^{\mathsf T}$ on four nodes, then $e_2^{\mathsf
T},e_3^{\mathsf T},e_4^{\mathsf T}$ in order. Dropping the fifth row gives a single polynomial
matrix $G(T)$. Write $\pi$ for this deletion on vectors. Multiplication by $G$ injects $\poly4{8}$
into $\poly7{7}$. Indeed $Gf=0$ forces $y=0$, then $v_i=T^{3i}s$, so the degree bounds force $s=v_i=0$.

\sect{The two lists of transmitted columns}
Choose a complement $C$ of $G\poly4{8}$ inside $\poly7{7}$ of dimension $49-32=17$ and an
isomorphism $c:C\to\K^{17}$. For a basis of $p=Gf+z$ in $\poly7{7}$, the polynomial sender uses at
node $j$ the column
\[
 F_j f(\xi_j)+\iota z(\xi_j),
\]
where $\iota$ inserts a zero in position five. The last 17 coefficients are $c(z)$. This list has 49
columns. Its mask projection is precisely evaluation of $p$.

Given an $8\times4$ matrix $X$ the local sender uses four columns at each node, supported on that
node alone. The desired lists are $F_jX$ on rejection and $X$ on acceptance. They have 44 columns in
total. Neither sender needs to know the predicate value. The group construction below implements the
two arrangements using only local inputs.

\subsubsection{Privacy and reconstruction at eleven nodes}
Let $X_*$ insert four entries in the first four coordinates. We give conditions on $X$ defined by
nonzero minors and realize them simultaneously at $X_*$. All intersections and ranks refer to column spaces.

\sect{Rejection}
Require $(GX)^{\mathsf T}:\poly4{7}\to\poly7{4}$ to be onto. At $X_*$ both spaces have dimension 28.
In its kernel, the last three equations give $z_{i+1}=T^3 z_{4+i}$ for $i=1,2,3$, so $z_5,z_6,z_7$
are constants. The first equation becomes
\[
       z_1+T^4 z_5+T^5 z_6+T^6 z_7=0 .
\]
Hence all entries vanish. A cancellation of masks has $p(\xi_j)=G(\xi_j)X a_j$ with $p\in\poly7{7}$.

Lemma~\ref{lem:lift} with $(\nodes,m,\kappa)=(11,7,4)$ implies
$a_j=a(\xi_j)$ for $a\in\poly4{4}$ and $p=GXa$. In the decomposition
$p=Gf+z$ this gives $f=Xa$ and $z=0$. Thus the full polynomial
columns coincide with the local combination, including zero extra coefficients. Every mask
cancellation cancels all secret coefficients. At $X_*$
the space of mask cancellations has dimension $4\cdot4=16$, since $a$
can be chosen arbitrarily and determines $p$. The rank is $93-16=77$.

\sect{Acceptance}
Require $\pi X$ of rank four. The local mask span meets the polynomial mask span in dimension
$7\cdot4=28$. Indeed the projection of $p$ modulo $\col(\pi X)$
vanishes at all eleven nodes and hence identically. The seven coefficients
can therefore be chosen arbitrarily in a four-dimensional space. We require the two full lists
together to have rank $49+44=93$. At $X_*$ any common column has $z=0$ by the 17 extra coordinates.
Vanishing of the bottom three rows of $Gf$ at all nodes implies polynomial identities. Since each
$v_i$ has degree below four, for constants $a_1,a_2,a_3$ we get
\[
 v_i=T^3 a_i,\quad y_2=s+a_1,\quad y_3=T^3 a_1+a_2,\quad y_4=T^3 a_2+a_3 .
\]
The fifth coordinate vanishes on the first four nodes, giving $s=0$. The next four give $y_1=0$. The
last three give successively $a_1=a_2=a_3=0$. Thus $f=0$ and both lists are separately independent.
This proves the required rank.

The 28 independent mask cancellations give 28 independent secret forms. The
rank tests are simultaneous because $X_*$ witnesses all three.
For any $X$ passing them, surjectivity of $(GX)^{\mathsf T}$
gives rank four to $G(\xi_j)X$ at every node, by evaluating
constant targets. Thus the rejecting cancellation dimension is
again $16$. On acceptance the mask rank is $49+44-28=65$. On rejection the transcript
is uniform on the image of the masks for every secret, since the full and mask ranks coincide.
Denote by $Q(X)$ the product of the three witnessing minors. We have $Q(X_*)\ne0$.

\bx{\textbf{Dimension check at $X_*$.} The rejecting ranks on all columns and masks alone are
$(77,77)$. The accepting ranks are $(93,65)$. Their differences are $0$ and $28$. The state to be
transferred has $11\cdot8=88$ coordinates, since the other 17 appear only at the polynomial endpoint.}

\subsubsection{Implementing the lists with local inputs}
For the eleven-node block choose the nodes over $\F_{16}$ and let $\Gamma$ be the finite group
generated there by $F_1,\ldots,F_{11}$. Each polynomial $Q(g Z)$ in the entries of $Z$ is nonzero,
by taking $Z=g^{-1} X_*$. Their product over $g\in\Gamma$ is nonzero. Choose $Z$ over a sufficiently
large finite binary extension so every $gZ$ passes the tests. The field and group are fixed
independently of $N$.

Take physical nodes $(j,w)$ for $w\in\Gamma^N$, each with seven masks and one secret symbol. The
index sender at $(j,w)$ uses $w_i Z$. For each $u\in\Gamma^N$ the table sender uses one polynomial
block with its own 17 extra secret symbols, grouping the nodes
\[
          \big(j,(F_j^{1-D_1}u_1,\ldots,F_j^{1-D_N}u_N)\big),\quad j\in[11].
\]
For each $j$ the address map is bijective. The local matrices in this block are $F_j^{1-D_i}X$ with
$X=u_i Z$. These are exactly the two lists analyzed above. The blocks partition the variables, so
the rank tests apply jointly.

\paragraph{Exact lengths.}
Let $f_0$ be the binary field degree and $M=|\Gamma|^N$ or $4^N$,
respectively. For row $(s_0,a_0,b_0,h_0,m_0)$ of the table, the base
dimensions are $M$ times the entries, $L_0=f_0Ms_0$, and the state
consists of masks and any signal coordinates at the nodes. Extra signals
stay at the polynomial endpoint. Substitute in~\eqref{eq:transfer}. In particular the
fully rotated costs are
\[
 \frac{49+44+88(k-2)}{28k},\qquad
 \frac{4+3+6(k-2)}{2k}.
\]
All field and group choices are constant in $N$.
The maximum for the fixed table is the average address cost, since
$44+88(k-2)\ge49(k-1)$ and $3+6(k-2)\ge4(k-1)$.

\subsection{Reducing the address dimension}
To shorten the secret we replace the explicit enumeration of addresses
by the changes of basis from Section~\ref{sec:ratio}. This reverses
which party supplies the two lists. The table sender now supplies the
local columns and the index sender the polynomial columns. In
\eqref{eq:transfer} this leaves the fully rotated sum unchanged but
changes the address average when the database holder is fixed. Set
$c_i=1-D_i$. Split $F_j=\mathsf{D}_j+N_j$ into its block diagonal and strictly lower block parts with blocks
of size four. The first diagonal block is $I+\sum_{l=1}^3\xi_j^l E_{l+1,1}$, the second $I+\xi_j^3
J$ with $J$ the four-dimensional forward shift. Use three independent registers of
Lemma~\ref{lem:reg} for $E_{l+1,1}$ and one for $J$ with $R=3$. Multiply the first three labels on
the first block, using that all products of two such matrix units vanish. Use the fourth label on
the second block. This defines an invertible block diagonal $L$ at each joint address $z$ of size
$V_1$. The tensor product of the four changes with the indicated scalars inserts $\mathsf{D}_j^{c_i}$ on the
left, up to rank $O(\delta V_1)$ by subadditivity.

Use the second change of Section~\ref{sec:double} with $X_*$ and the
polynomial $Q$ of the eleven-node tests. Formula \eqref{eq:A} applies with
$(h_0,a,b)=(4,8,4)$. In particular the table endpoint uses the columns
of $Z$ at each node and the index endpoint uses the 49 polynomial
columns at each address, transformed by $U_j^{-1}$ on the eight rows
of node $j$ and unchanged on the extra 17 rows. The error sum is at most
$11(4\cdot8+4)\delta V=396\delta V$. All extra rows are fixed in
both the actual and the ideal comparison, so the same rank estimate
holds on the full list. The nonzero scalar is chosen for all
databases and addresses by Section~\ref{sec:double}.

For the three-node protocol use Lemma~\ref{lem:add} with table
$c_l=1-D_l$, $\gamma=1$, and use the column $(1,H(c))^{\mathsf T}$ at
each node, diagonally on the address. Apply the same inverse change to
the polynomial message, using shift $\sigma=\xi_j$ at node $j$.
The ideal comparison adds $\xi_j c_i$ to the second entry, which is the
three-node calculation for $z$ equal to the diagonal entry of $H(c)$.
The error sum is at most $3\delta V$.

Write $p$ for the ceiling of the respective error bound (use a larger
address by repetition if necessary). By Lemma~\ref{lem:outer} encode
$s_0 V-2p$ secret symbols and $p$ pads into $s_0 V$ signals, taking
$m_0V$ independent uniform masks. Indeed the ideal ranks differ by
zero on rejection and by $s_0V$ on acceptance. The actual visibilities
are at most $p$ and at least $s_0V-p$, respectively. On ones solve the visible system and
on zeros its image is covered by the pads. The resulting state of dimension
$h_0V$ consists of the node coordinates only. Although the extra and
node signals may now be correlated, the change of variables for~\eqref{eq:transfer}
holds conditioned on all base copies. Thus $L_0=f_0(s_0 V-2p)$,
$a=b_0V$, $b'=a_0V$, $h=h_0V$. The maximum for the fixed table is
again the address mean. Here that mean has numerator $49+88(k-2)$
or $4+6(k-2)$ per address before dividing by $d$. The table now costs
$44$ or $3$, respectively. By~\eqref{eq:transfer}, choosing $\delta$ small enough and $V$
large enough gives all four bounds with additive $\eps$ in
Theorem~\ref{th:multi}. In detail, $p/V\le c\delta+1/V$ for
$c=396$ or $3$. The factor on the unrounded ratio is
$(1-2p/(s_0V))^{-1}$. First take $\delta$ small, then repeat the
lists with independent formal coordinates if needed before encoding,
so $2p<s_0 V$ and the increase is at most $\eps$. This costs at most
a constant factor for fixed $k,\eps$. The field degree can be $O_\delta(N+\log V)$
by Section~\ref{sec:double} and Lemma~\ref{lem:outer}.
The three-node block uses one change with
$\log V=O_\delta(\log N\log\log N)$ and the eleven-node block uses
two stages with $\log V=O_\delta(\log N(\log\log N)^2)$.
Since $n^{k-2}=N^{1-1/d}$, the rotation and transfer factors in
\eqref{eq:transfer} preserve the claimed orders of length. This proves the theorem.

\paragraph{Reading the three-server tradeoff.}
For $k=3$ the two balanced bounds are $181/84$ and $13/6$.
The shorter versions add $\eps$ to these values. Passing from the first
to the second increases the ratio bound by $1/84$ and changes the
sufficient length from $N^{O_\eps((\log\log N)^2)}$ to
$N^{O_\eps(\log\log N)}$. When the database holder is fixed the two
shorter protocols instead give $137/56+\eps$ and $5/2+\eps$.
In general, subtracting the second fixed-holder bound from the first
gives $(4d-2)/(28d)$ for the exact constructions and $(4d-11)/(28d)$
for the shorter ones. This explains the different choices in
Tables~\ref{tab:many} and~\ref{tab:distributed}.

\subsection{What the two-server converse implies}
Fixing all but two inputs leaves the messages of the other servers
in the transcript. We cannot simply discard them, since together with
the two active messages they may help reconstruct the secret. Instead
we condition on their being zero. This works because the slice contains
a rejecting input.
\begin{proposition}\label{prop:manylower}
For $\DIND_{n,k}$ every database/address pair of message dimensions
$a_1,a_j$ satisfies $(a_1+a_j)/(2\ell)\ge\alpha-C_0/n$, with the
absolute constant of Theorem~\ref{th:opt}. For $n\ge 2k$ some predicate
on $[n]^k$ forces $\bar\rho\ge\alpha-C_0/\lfloor\log\lfloor n/k\rfloor\rfloor$.
In particular for fixed $k$, $\liminf_n R_k(n)\ge\alpha$.
\end{proposition}
\begin{proof}
Fix all address coordinates except $j$ and vary the database on the
resulting line of $n$ entries, setting other entries to zero. The position
on the line is the free coordinate, so the remaining predicate is
$\INDEX_n$. The fixed messages $Cs+BR$ are the same functions of
$s,R$ throughout the slice. They have a distribution independent of
$s$ by marginalizing the transcript on any rejecting input. Hence
$\im C\subseteq\im B$. Thus there is a linear $T$ with $BT=-C$.
Condition on these messages being zero by using $R=Ts+U$, with $U$
uniform on $\ker B$. This realizes the conditional law for each secret.
The event has probability
$|K|^{-\rk B}$ for each secret. On every zero, conditioning the
secret-independent joint law on this same positive-probability event
preserves privacy. On every one, the referee inserts the fixed zero
messages and uses the original decoder. The tape $U$ is obtained
from independent uniform coordinates in a fixed basis of $\ker B$. The two remaining messages are multilinear and
Theorem~\ref{th:opt} applies.

For equal domains partition a subset of each alphabet into $k$ parts of
size $\lfloor n/k\rfloor$. For each cyclically successive pair of servers
use a different part number in all $k$ alphabets. Inside this product
fix the other $k-2$ inputs and embed $\INDEX_m$ on the pair for
$m=\lfloor\log\lfloor n/k\rfloor\rfloor$. Fill all remaining inputs with
zeros. The same conditioning applies on every pair. Sum the $k$ bounds,
counting each server twice.
\end{proof}
The finite comparison in Section~\ref{sec:graph} also applies to every
database/address pair for $n\ge4$, giving $(a_1+a_j)/(2\ell)\ge9/7$.
For equal domains and $n\ge4k$ one may instead insert a copy of $F$
on each oriented pair of the cycle. Summing
$3a_j+4a_{j+1}\ge9\ell$ with cyclic indices gives $\bar\rho\ge9/7$
for this predicate. In distributed INDEX the database holder occurs
in every line restriction. The pairwise bounds imply $\rho\ge9/7$,
but averaging them gives extra weight to that holder.

\clearpage
\section{Open problems}\label{sec:open}
\paragraph{Polynomial secret length.}
Does a constant maximum ratio suffice for $\INDEX_N$ at length $N^{O(1)}$?
Even $N^{o(\log\log N)}$ at a fixed constant ratio would improve our
upper bounds. The field distinction in the polynomial regime also raises
the question of achieving the odd-characteristic exponent over binary
extensions.

\paragraph{Finite databases.}
What is the order of $\alpha-\rho_{\rm ML}^*(N)$? Our bounds leave an
exponential gap between a guaranteed saving of order $2.852^{-N}$ and the upper
bound $O(1/N)$ on the saving. Can the ratio be at most $\alpha$ at
subexponential length? These are worst-case or INDEX questions.
Individual predicates can have a smaller ratio. For equality on
$[n]^2$, for example, let Alice send $r_x$ and Bob send $r_y+s$
for independent uniform masks $(r_i)_{i\in[n]}$, giving ratio one.

\paragraph{Several servers.}
The upper and lower bounds leave a gap for every fixed $k\ge3$.
Determine the limiting worst-case ratio for each such $k$. Can a
converse use several coordinates at once? Can we reduce the intermediate
state or let the address holders communicate less than its dimension?
How do the answers change when the database holder is fixed?
\par\medskip
\begingroup
\small
\interlinepenalty=10000
\pdfbookmark[1]{References}{references}
\bibliographystyle{alpha}
\bibliography{multilinear}
\endgroup
\end{document}